\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[british]{babel}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{vmargin}
\usepackage{amsthm}
\usepackage{mathrsfs}
\usepackage{txfonts}
\usepackage{enumerate}
\usepackage{needspace}
\usepackage{cite}
\usepackage{xcolor}

\usepackage[
  hypertexnames=false,
  colorlinks=true,
  citecolor=blue,
  linkcolor=blue,
  urlcolor=blue,
  pdftitle={Logarithmic Weyl's Laws for Localised Classical Bi-Parameter Pseudodifferential Operators},
  pdfauthor={Xiao Xiong and Xinyu Zhang}
]{hyperref}
\usepackage{aliascnt}
\usepackage{cleveref}
\usepackage{autonum}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\numberwithin{equation}{section}

\crefname{theorem}{theorem}{theorems}
\Crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{proposition}{propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{corollary}{corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{definition}{definition}{definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{remark}{remark}{remarks}
\Crefname{remark}{Remark}{Remarks}

\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Sph}{\mathbb S}
\newcommand{\Op}{\operatorname{Op}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ideal}[1]{\mathcal L_{#1}}
\newcommand{\idealzero}[1]{(\mathcal L_{#1})_0}
\newcommand{\triplenorm}[1]{\mathopen{\vert\!\vert\!\vert}#1\mathclose{\vert\!\vert\!\vert}}
\newcommand{\floor}[1]{\lfloor #1\rfloor}

\ExplSyntaxOn
\clist_new:N \g_used_bib_keys_clist
\seq_new:N \l_bib_items_seq

\cs_set_protected:Npn  #1
  { \clist_gput_right:Nn \g_used_bib_keys_clist {#1} }

\cs_new_protected:Npn \print_used_bib_item:w #1#2\q_stop
  {
    \clist_if_in:NnT \g_used_bib_keys_clist {#1}
      { \bibitem{#1} #2 }
  }

\NewDocumentEnvironment{citedbibliography}{m +b}
  {
    \clist_if_empty:NF \g_used_bib_keys_clist
      {
        \seq_set_split:Nnn \l_bib_items_seq { \bibitem } {#2}
        \seq_pop_left:NN \l_bib_items_seq \l_tmpa_tl
        
      }
  }
  {}
\ExplSyntaxOff

\begin{document}

\title{Logarithmic Weyl's Laws for Localised Classical Bi-Parameter Pseudodifferential Operators}

\author{Xiao Xiong}
\address{Institute for Advanced Study in Mathematics, Harbin Institute of Technology, 150001 Harbin, China}
\email{xxiong@hit.edu.cn}

\author{Xinyu Zhang}
\address{Institute for Advanced Study in Mathematics, Harbin Institute of Technology, 150001 Harbin, China}
\email{xy.zhang@stu.hit.edu.cn}

\date{}
\keywords{Bi-parameter pseudodifferential operators; logarithmic Weyl's laws;
weak Lorentz ideals; Marcinkiewicz ideals; Connes' trace theorem.}
\subjclass[2020]{Primary 35P20, 47G30, 58B34; Secondary 47B10, 46E30}

\begin{abstract}
Let $X=\R^{d_1}\times\R^{d_2}$, where $d_i\geq1$, and let
$m_i>0$ satisfy $p=\frac{d_1}{m_1}=\frac{d_2}{m_2}$.
For a classical bi-parameter pseudodifferential operator $A$
of bi-order $(-m_1,-m_2)$ and a continuous rapidly decreasing function
$f$, we prove
$$
\begin{aligned}
&\lim_{j\to\infty}
 \left(\frac{j+1}{\log(j+2)}\right)^{\frac{1}{p}}
 \mu(j,AM_f)
\\
=&
 (2\pi)^{-\frac{d_1+d_2}{p}}(d_1d_2)^{-\frac{1}{p}}
 \biggl(
 \int_X\int_{\Sph^{d_1-1}\times\Sph^{d_2-1}}
 \bigl\lvert\sigma(A)_{-m_1,-m_2}(x,\omega_1,\omega_2)f(x)\bigr\rvert^p
 \,d\omega_1\,d\omega_2\,dx
 \biggr)^{\frac{1}{p}}.
\end{aligned}
$$
Here, $\sigma(A)_{-m_1,-m_2}$ is the joint bihomogeneous principal symbol of $A$ and
$M_f$ is multiplication by $f$.  

This spectral asymptotic limit implies that, $\lvert AM_f\rvert^p$
is spectrally measurable in $\mathcal L_g$ for $g(t)=\frac{\log(t+2)}{t+1}$. When $p=1$, for critical bi-order $(-d_1,-d_2)$, we see that $AM_f$ is spectrally measurable in
$\mathcal L_g$, which implies a localised bi-parameter form of
Connes' trace theorem: For every continuous trace $\varphi$
on $\mathcal L_g$ normalised by
$\varphi(\operatorname{diag}(g(j))_{j\geq0})=1$, we have
$$
 \varphi(AM_f)
 =(2\pi)^{-(d_1+d_2)}(d_1d_2)^{-1}
 \int_X\int_{\Sph^{d_1-1}\times\Sph^{d_2-1}}
 f(x)\,\sigma(A)_{-d_1,-d_2}(x,\omega_1,\omega_2)
 \,d\omega_1\,d\omega_2\,dx .
$$
The formula holds in particular for normalised Dixmier
traces.
\end{abstract}

\maketitle

\markboth{X. Xiong and X. Zhang}%
{Logarithmic Weyl's Laws for Localised Classical Bi-Parameter $\Psi$DOs}

\enlargethispage{2pt}
\begingroup
\small
\tableofcontents
\endgroup

\setcounter{section}{-1}
\section{Introduction}
\label{sec:introduction}

Pseudodifferential operators (henceforth: $\Psi$DOs) were first explicitly introduced by Kohn-Nirenberg \cite{KN65} and H\"{o}rmander \cite{H65} to bridge singular integrals and differential operators. These operators can be regarded as natural generalisations of Fourier multipliers and are central to modern analysis and the theory of partial differential equations.

Classical $\Psi$DOs have symbols that admit asymptotic expansions
in homogeneous components. Birman and Solomyak \cite{BS77,BS79}
link the asymptotic limit of the singular values of the $\Psi$DO with the leading homogeneous component, i.e. principal symbol of the $\Psi$DO. 
For $d\geq1$, let $P$ be a classical $\Psi$DO of
order $-s<0$ on $\R^d$ with compactly supported distribution
kernel, and denote its homogeneous principal symbol by $\sigma(P)_{-s}$
and set $q=\frac{d}{s}$.
Then $P$ extends to a compact operator on $L_2(\R^d)$, and
\begin{equation}\label{eq:weyl law on Rd}
 \lim_{j\to\infty}(j+1)^{\frac{1}{q}}\mu(j,P)
 =\biggl[
\frac{1}{d(2\pi)^{d}}
 \int_{\R^d}\int_{\Sph^{d-1}}
 \bigl\lvert\sigma(P)_{-s}(x,\omega)\bigr\rvert^q\,d\omega\,dx
 \biggr]^{\frac{1}{q}},
\end{equation}
where $d\omega$ is the surface measure
on $\Sph^{d-1}$. Here, $\mu(j,T)$ denotes the
$(j+1)$-st singular value of the compact operator $T$, arranged in decreasing order and
counted with multiplicity.

Weyl's law has a long history dating back to H. Weyl \cite{W11,W12}.
On a closed Riemannian
manifold $(M,g)$ of dimension $d$, let $N_g(\lambda)$ count the
eigenvalues of the nonnegative Laplace--Beltrami operator $-\Delta_g$
below $\lambda$, with multiplicity. Weyl's law gives
\[
 N_g(\lambda)=
 (2\pi)^{-d}\omega_d\operatorname{vol}_g(M)
 \lambda^{\frac{d}{2}}(1+o(1)),
 \qquad \lambda\to\infty,
\]
where $\omega_d$ is the volume of the unit ball in $\R^d$.
If $\lambda_0\leq\lambda_1\leq\cdots$ are the eigenvalues of
$-\Delta_g$, then the singular values of $(1-\Delta_g)^{-1}$ are
$\frac{1}{1+\lambda_j}$. Thus Weyl's law can also be written as
\begin{equation}\label{eq:weyl law laplace M}
  \lim_{j\to\infty}(j+1)^{\frac{2}{d}}\mu\bigl(j,(1-\Delta_g)^{-1}\bigr)
 =(2\pi)^{-2}\bigl(\omega_d\operatorname{vol}_g(M)\bigr)^{\frac{2}{d}}.
\end{equation}
In particular, $(1-\Delta_g)^{-1}\in\mathcal L_{\frac{d}{2},\infty}$ (weak Schatten ideal, see Section \ref{sec:ideal-preliminaries}).
Ponge \cite[Theorem~6.1]{P23} gives a soft proof of the
Birman--Solomyak Weyl's laws for classical $\Psi$DOs of arbitrary
negative order on closed manifolds. Since
$(1-\Delta_g)^{-1}$ is a classical $\Psi$DO of order $-2$, this
theorem also gives \eqref{eq:weyl law laplace M}.
Ponge \cite[Theorem~6.12]{P23} uses the result on closed
manifolds to derive the Euclidean formula \eqref{eq:weyl law on Rd}.

In \eqref{eq:weyl law on Rd}, the classical $\Psi$DO $P$ has a smooth
principal symbol. Frank, Sukochev, and Zanin proved a related Weyl's
law using a $C^*$-algebra of operators with continuous principal
symbols.
For $d\geq2$, let $\Pi$ be the $C^*$-algebra generated by the Riesz transforms on $\R^d$
and the multiplication operators $M_f$ with $f\in C_0(\R^d)+\mathbb C$.
Let $T\in\Pi$ be compactly supported from the right, meaning that
$T=TM_\chi$ for some $\chi\in C_c^\infty(\R^d)$. Frank, Sukochev,
and Zanin expressed the singular value asymptotics of
$T(1-\Delta)^{-\frac{d}{2p}}$ in terms of the principal symbol of $T$,
first for $p=d$ \cite[Theorem~1.5]{FSZ23} and then
for every $p>0$ \cite[Theorem~6.1]{FSZ24}. Sukochev, Yang, and Zanin \cite{SYZ26} proved the
corresponding formula on compact smooth Riemannian manifolds.

On a closed $d$-manifold, Connes' trace theorem identifies the
Dixmier trace of a classical $\Psi$DO of order $-d$ with
$d^{-1}$ times its noncommutative residue
\cite{C88,W87}. The same identity holds for every
positive normalised trace
\cite[Corollary~7.22]{KLPS13}.
See also \cite[Proposition~4.11]{P23}.
Here a trace $\varphi$ on $\mathcal L_{1,\infty}$ is normalised if
$\varphi(D)=1$, where
$D=\operatorname{diag}\bigl(\frac{1}{j+1}\bigr)_{j\geq0}$.
On $\R^d$, Ponge deduces Connes' trace theorem from the
Birman--Solomyak Weyl's laws \cite[Corollary~6.13]{P23}.
Let $P$ be a classical $\Psi$DO of order $-d$ on $\R^d$ with
compactly supported distribution kernel. Then every positive
normalised trace $\varphi$ on $\mathcal L_{1,\infty}(L_2(\R^d))$
satisfies
\[
 \varphi(P)
 =\frac{1}{d(2\pi)^d}
  \int_{\R^d}\int_{\Sph^{d-1}}
  \sigma(P)_{-d}(x,\omega)\,d\omega\,dx.
\]
Ponge's corollary also shows that both $P$ and $|P|$ are spectrally
measurable in the sense of Ponge and Tian
\cite[Definition~5.10]{PT26a}.

Let $\mathcal H$ be a separable infinite-dimensional Hilbert space.
For $0\leq T\in\mathcal L_{1,\infty}(\mathcal H)$ and a positive
normalised trace $\varphi$, the map $B\mapsto\varphi(BT)$ on
$\mathcal B(\mathcal H)$ is an integration functional, with $T$
as the volume element \cite{C94}. If the limit
$\lim_{j\to\infty}(j+1)\mu(j,T)$ exists, then it equals
$\varphi(T)$ \cite[Proposition~5.12]{P23}.
For $f\in C^\infty(M)$, set
\[
 Q_f=(1-\Delta_g)^{-\frac{d}{4}}M_f(1-\Delta_g)^{-\frac{d}{4}},
\]
where $M_f$ is multiplication by $f$ on $L_2(M,\operatorname{vol}_g)$.
The operator $Q_f$ is a classical $\Psi$DO of order $-d$ with
principal symbol $f(x)|\xi|_g^{-d}$. If $f\geq0$, then $Q_f\geq0$,
and the Birman--Solomyak Weyl's law \cite[Theorem~6.1]{P23} gives
\[
 \varphi(Q_f)
 =\lim_{j\to\infty}(j+1)\mu(j,Q_f)
 =\frac{|\Sph^{d-1}|}{d(2\pi)^d}\int_M f\,d\operatorname{vol}_g
\]
for every positive normalised trace $\varphi$. Here $|\Sph^{d-1}|$
is the surface area of the unit sphere in $\R^d$. By linearity,
the equality between the trace and the integral holds for every
$f\in C^\infty(M)$. This is Connes' integration formula.


\medskip

In this paper, we study Weyl's laws for localised classical
bi-parameter $\Psi$DOs on $X=\R^{d_1}\times\R^{d_2}$.
The theory of bi-parameter $\Psi$DOs can be viewed as an extension of product harmonic analysis.  In product harmonic analysis, R.~Fefferman and E.~M.~Stein
\cite{FS82} proved $L_p$ bounds, $1<p<\infty$, for
a class of singular convolution operators on product spaces.
Journ\'e \cite{J85} developed a product Calder\'on--Zygmund
theory that also covers nonconvolution operators.
For $L_p$ bounds for linear bi-parameter $\Psi$DOs with product-type
symbols, see Yamazaki \cite{Y86} and Nguyen
\cite[Theorem~3.2(ii)]{N12}. Xu and Huang \cite{XH19}
studied the boundedness of linear bi-parameter $\Psi$DOs on
bi-parameter $\alpha$-modulation spaces.  Chen, Ding, and Lu \cite{CDL20} studied the boundedness
of linear bi-parameter $\Psi$DOs on product local Hardy spaces.
Ding and Lu \cite{DL22} extended these estimates to the
weighted setting.

We focus on the Euclidean version of the classical bisingular calculus
described by Borsero and Seiler
\cite[Section~3.1.1]{BS16}. On products of compact
manifolds, the bisingular calculus was developed by Rodino
\cite{R75}, following work of Pilidi \cite{P71} on
bisingular operators and Simonenko \cite{S71} on bisingular
and polysingular equations.

The symbol of a bi-parameter $\Psi$DO $A$ of bi-order $(r_1,r_2)$
satisfies separate estimates of type $(1,0)$ and order $r_i$ in
$\xi_i$, $i=1,2$, uniformly in $x$
\cite[(3.4)--(3.5)]{N12}. A classical symbol
also has compatible homogeneous expansions in $\xi_1$ and $\xi_2$.
The leading term in $\xi_1$ gives a family of classical $\Psi$DOs
of order $r_2$ on $\R^{d_2}$, parametrised by $(x_1,\xi_1)$ with
$\xi_1\ne0$. Interchanging the two factors gives the second family.
Taking the principal symbol of either family in the remaining
frequency variable gives the same scalar function
\cite[Definition~2.1, condition~(3)]{R75}. We denote it by
$\sigma(A)_{r_1,r_2}$ and call it the joint principal symbol of $A$.

In our calculus, the symbol orders control frequency alone. In the
Shubin-type bisingular calculus, each order controls a pair
$(x_i,\xi_i)$
\cite{BGRP13,BS16}.
In the symbol of global type calculus \cite{NR10}, one order controls position and the other
controls frequency. The symbols considered
here need not decay as $|x|\to\infty$, and negative bi-order alone
does not imply compactness on $L_2(X)$. We therefore study $AM_f$,
where $M_f$ is multiplication by a continuous, rapidly decreasing
function $f$ on $X$.

In \eqref{eq:weyl law on Rd} 
the singular value scale is $(j+1)^{-\frac{1}{p}}$, where $p=\frac{d}{s}$. Our main result below shows that an additional logarithmic factor appears
in the bi-parameter case when $\frac{d_1}{m_1}=\frac{d_2}{m_2}=p$. For a classical
bi-parameter $\Psi$DO $A$ of order $(-m_1,-m_2)$, $AM_f$ is compact
and that
 $\left(\frac{j+1}{\log(j+2)}\right)^{\frac{1}{p}}\mu(j,AM_f)$
has a limit as $j\to\infty$. The limit is given in terms of
$\sigma(A)_{-m_1,-m_2}\,f$. No compact support assumption on $f$
is needed.

\subsection{Main results}
Our main result gives the singular value asymptotics of $AM_f$.
For $p>0$, put
\[
 g(t)=\frac{\log(t+2)}{t+1},
 \qquad g_p(t)=g(t)^{\frac{1}{p}},
 \qquad t\geq0.
\]
We write $\mathcal L_{g_p}$ for the weak Lorentz ideal of compact
operators $T$ such that $\mu(j,T)=O(g_p(j))$, and
$(\mathcal L_{g_p})_0$ for the subideal defined by
$\mu(j,T)=o(g_p(j))$ as $j\to\infty$.
See Section~\ref{sec:ideal-preliminaries} for the corresponding
quasi-norms.

\begin{theorem}\label{thm:main}
Let $d_1,d_2\geq1$, let $m_1,m_2>0$, and suppose that
$p=\frac{d_1}{m_1}=\frac{d_2}{m_2}$.
Let $A\in\Psi_{\mathrm{cl}}^{-m_1,-m_2}(X)$, and let
$f:X\to\mathbb C$ be continuous and rapidly decreasing, meaning that
$\sup_{x\in X}(1+|x|)^N|f(x)|<\infty$ for every $N\geq0$.
Then $AM_f\in\mathcal L_{g_p}$ and
\begin{equation}\label{eq:main-limit}
 \lim_{j\to\infty}
 \left(\frac{j+1}{\log(j+2)}\right)^{\frac{1}{p}}\mu(j,AM_f)
 =\mathcal C(A,f)^{\frac{1}{p}},
\end{equation}
where
\begin{equation}\label{eq:weyl-coefficient}
 \mathcal C(A,f):=
 \frac{1}{(2\pi)^{d_1+d_2}d_1d_2}
 \int_X\int_{\Sph^{d_1-1}\times\Sph^{d_2-1}}
 \bigl\lvert\sigma(A)_{-m_1,-m_2}(x,\omega_1,\omega_2)f(x)\bigr\rvert^p
 \,d\omega_1\,d\omega_2\,dx
\end{equation}
and $\sigma(A)_{-m_1,-m_2}$ is the joint bihomogeneous principal symbol of $A$.
\end{theorem}

The logarithmic factor in \Cref{thm:main} also occurs in Weyl's laws
on products of closed manifolds. Let $P$ be a positive self-adjoint bisingular operator of bi-order
$(m_1,m_2)$ satisfying Battisti's Assumptions~1, which include
$\Lambda$-ellipticity. When $\frac{d_1}{m_1}=\frac{d_2}{m_2}=p$,
its eigenvalue counting function satisfies
$N_P(\lambda)\sim C_P\lambda^p\log\lambda$ as $\lambda\to\infty$
\cite[Theorem~3.2 and formulas~(29)--(30)]{B12}.
In the same equal-ratio case, \Cref{cor:closed-product-weyl}
gives the singular value asymptotics for classical
bisingular operators of bi-order $(-m_1,-m_2)$ without assuming
ellipticity. 
Logarithmic terms also occur in other spectral asymptotics
\cite{S83,DR87,M08}.

For positive self-adjoint elliptic classical
$SG$ operators (symbol of global type) on $\R^n$ with spatial and frequency orders both
equal to $m>0$, the counting function satisfies
$N(\lambda)\sim C\lambda^{\frac{n}{m}}\log\lambda$ as
$\lambda\to\infty$ \cite[Theorem~4.5]{N03b}
(see also \cite[Theorem~4.6.6]{NR10}).
For classical $SG$ operators of bi-order $(-n,-n)$, Nicola
\cite[Theorem~4.7, formula~(4.18)]{N03b} showed that
the Dixmier trace with $(\log N)^2$ normalisation equals
$\frac{1}{2n^2}$ times the joint residue.
Nicola and Rodino \cite[Theorem~1.1]{NR08} gave a
sufficient condition for a H\"ormander--Weyl $\Psi$DO on $\R^n$
to belong to the Dixmier ideal. Gayral and Sukochev
\cite[Theorem~5.4]{GS14} extended this result to a
class of Marcinkiewicz ideals. This class includes the ideal used in
Nicola's $SG$ trace formula, with normalising function
$\psi(t)=[\log(1+\sqrt{t})]^2$
\cite[Example~1.6]{GS14}. Under the hypotheses of
\cite[Theorem~5.6]{GS14}, the Dixmier trace of
$\operatorname{Op}^W(a)$ equals the Dixmier integral of $a$ on
$\R^{2n}$ when both functionals are defined by the same
exponentiation-invariant state.
On a product $M_1\times M_2$ of closed manifolds, Nicola and Rodino
\cite[Theorem~3.3]{NR06} expressed the joint residue of
a classical bisingular operator as a normalised integral over
$S^*M_1\times S^*M_2$. The integrand is the homogeneous symbol
component of bi-order $(-\dim M_1,-\dim M_2)$. They also proved
a homological index formula for elliptic classical bisingular
operators \cite[Theorem~4.2]{NR06}.

At the critical bi-order $(-d_1,-d_2)$, we obtain a bi-parameter
form of Connes' trace theorem (\Cref{thm:bi-parameter-connes-trace}).
For $A\in\Psi_{\mathrm{cl}}^{-d_1,-d_2}(X)$ and continuous rapidly
decreasing $f$, $AM_f$ is spectrally measurable in $\mathcal L_g$, and
\[
 \varphi(AM_f)
 =\frac{1}{(2\pi)^{d_1+d_2}d_1d_2}
 \int_X\int_{\Sph^{d_1-1}\times\Sph^{d_2-1}}
 f(x)\sigma(A)_{-d_1,-d_2}(x,\omega_1,\omega_2)
 \,d\omega_1\,d\omega_2\,dx
\]
for every continuous trace $\varphi$ on $\mathcal L_g$ with
$\varphi(D_g)=1$, where $D_g=\operatorname{diag}(g(j))_{j\geq0}$.
In particular, if $T\in\Psi_{\mathrm{cl}}^{-d_1,-d_2}(X)$ is compactly
supported from the right, then
\[
 \varphi(T)=\frac{1}{(2\pi)^{d_1+d_2}d_1d_2}
 \int_X\int_{\Sph^{d_1-1}\times\Sph^{d_2-1}}
\sigma(T)_{-d_1,-d_2}(x,\omega_1,\omega_2)
 \,d\omega_1\,d\omega_2\,dx.
\]

\medskip

The proof of \Cref{thm:main} relies on the tensor-product formula
in \Cref{thm:tensor-weyl}. Specifically, let $p>0$, and let $S_1,S_2$
be compact operators such that
\[
 \lim_{j\to\infty}(j+1)^{\frac{1}{p}}\mu(j,S_i)=c_i,
 \qquad i=1,2.
\]
Then
\[
 \lim_{j\to\infty}\frac{\mu(j,S_1\otimes S_2)}{g_p(j)}
 =c_1c_2.
\]
For $c_1,c_2>0$, the corresponding counting formula is given in
\cite[Lemma~2.2]{GPRV15}.
The limit above also holds when $c_1c_2=0$.

For the tensor square of the harmonic sequence $\bigl(\frac{1}{n}\bigr)_{n\geq1}$,
the asymptotic $\frac{\log n}{n}$ is given in
\cite[Proposition~3.18, formula~(79)]{DFWW04}.
Dykema, Figiel, Weiss, and Wodzicki also compared tensoring with the harmonic sequence
to taking arithmetic means \cite[Proposition~3.14]{DFWW04}.
Jiao, Sukochev, Wu, and Zanin \cite[Lemma 6.12]{JSWZ23} proved the
corresponding comparison in the semifinite setting.

\medskip
Another crucial step in the proof of \Cref{thm:main} is the following construction of canonical quantisation for the
joint principal symbol by
\[
 \mathcal{Q}(b)
 =M_{\alpha_1\otimes\alpha_2}\Op\Biggl(
 \chi_1(\xi_1)\chi_2(\xi_2)
 \abs{\xi_1}^{-m_1}\abs{\xi_2}^{-m_2}
 \cdot b\biggl(x,
 \frac{\xi_1}{\abs{\xi_1}},
 \frac{\xi_2}{\abs{\xi_2}}\biggr)\Biggr)
 M_{\beta_1\otimes\beta_2},
\]
where $b\in C_c^\infty(Z_1\times Z_2)$ is the joint principal symbol of a classical bi-parameter $\Psi$DO $T$ of bi-order $(-m_1, -m_2)$ with compactly supported distribution kernel. Here $Z_i=\R^{d_i}\times\Sph^{d_i-1}$, and $\alpha_i, \chi_i, \beta_i$ are certain cutoff functions. 
Since $T$ and $\mathcal Q(b)$ have the same joint principal
symbol, \Cref{lem:zero-joint-classical} will show
\[
 T-\mathcal Q(b)\in\mathcal L_{p,\infty}\subset(\mathcal L_{g_p})_0,
 \qquad p=\frac{d_1}{m_1}=\frac{d_2}{m_2}.
\]
The spectral asymptotic limit of $T$ will turn out to be the same as that of $\mathcal{Q}(b)$, which is easier to handle. 
In the one-parameter case, McDonald, Sukochev, and Zanin
\cite[Theorem~3.3]{MSZ19} identify the principal
symbol of an operator in the order-zero algebra $\Pi$ with its class
modulo compact operators. At bi-order $(-m_1,-m_2)$, the map
$b\mapsto[\mathcal Q(b)]$ gives a bi-parameter realisation of this
quotient description, with
\[
 [\mathcal Q(b)]=[T]
 \quad\text{in }\mathcal L_{g_p}/(\mathcal L_{g_p})_0.
\]

\subsection*{Organisation}
Section~\ref{sec:preliminaries} introduces the symbol classes and
operator ideals. Section~\ref{sec:tensor} establishes singular value
asymptotics for tensor products, and Section~\ref{sec:one-parameter}
recalls the one-parameter Weyl's law. We combine these results in
Section~\ref{sec:product-theorem} to prove the logarithmic Weyl's law
for classical bi-parameter operators with compactly supported kernels.
Section~\ref{sec:main-proof} proves the formula for $AM_f$ with
continuous, rapidly decreasing $f$ and gives a Weyl's law on products
of closed manifolds. Section~\ref{sec:trace-consequences} gives the
trace and integration formulas, zeta limits, heat trace asymptotics,
and a Fubini formula for tensor products.

\section{Preliminaries}
\label{sec:preliminaries}

\subsection{Notation and conventions}
\label{sec:notation}

Unless stated otherwise, we fix $d_i\geq1$,
$m_i>0$, and
\[
 p=\frac{d_1}{m_1}=\frac{d_2}{m_2}.
\]

We write $X=\R^{d_1}\times\R^{d_2}$ and set
\[
 H_i=L_2(\R^{d_i})\quad (i=1,2),\qquad
 H=H_1\otimes H_2=L_2(X).
\]
For a bounded measurable function $h$ on a Euclidean space, $M_h$ denotes multiplication by $h$ on the corresponding
$L_2$-space.  Throughout, $d\omega_i$ denotes the
surface measure on $\Sph^{d_i-1}$, and
\[
 dz_i=dx_i\,d\omega_i
\]
denotes the product measure on
$Z_i=\R^{d_i}\times\Sph^{d_i-1}$.  
When $d_i=1$, we use counting measure on $\Sph^0=\{-1,1\}$.
We use the Fourier transform
\[
 \widehat u(\xi)=\int_{\R^{d_1+d_2}}e^{-ix\cdot\xi}u(x)\dd x
\]
and the corresponding left quantisation
\begin{equation}\label{eq:left-quantization}
 \Op(a)u(x)
 =(2\pi)^{-(d_1+d_2)}
 \int_{\R^{d_1+d_2}}e^{ix\cdot\xi}a(x,\xi)\widehat u(\xi)\dd\xi.
\end{equation}
For $A=\Op(a)$, we write $\sigma(A)=a$ for its full left symbol.

We call a continuous function $f:X\to\mathbb C$ \emph{rapidly decreasing}
if
\begin{equation}\label{eq:rapid-decay}
 \sup_{x\in X}\langle x\rangle^N|f(x)|<\infty
 \qquad\text{for every }N\in\mathbb N_0,
 \qquad \langle x\rangle=(1+|x|^2)^{\frac{1}{2}}.
\end{equation}
In particular, this condition holds for every $f\in C_c(X)$ and every
$f\in\mathscr S(X)$.  

\subsection{The Euclidean classical bi-parameter pseudodifferential operators}
\label{sec:calculus}

We use the same left quantisation \eqref{eq:left-quantization} as
Xu and Huang \cite[p.~21, formula~(1.1)]{XH19}. In their
notation, our symbol class $S^{r_1,r_2}$ is
$BS^{(r_1,r_2)}_{\rho,\delta}$ with $\rho=(1,1)$ and
$\delta=(0,0)$. The estimates are uniform in $x\in X$. For the
product estimates and the corresponding seminorms, see
\cite[(3.4)--(3.5)]{N12}. For the classical symbol class and
its two operator-valued principal symbols, see
\cite[Section~3.1.1]{BS16}. The principal symbols
satisfy the compatibility relation given in
\cite[pp.~46--47]{BS14}.

\begin{definition}\label{def:symbol-class}
For $r_1,r_2\in\R$, the class
$ S^{r_1,r_2}(X\times\R^{d_1}\times\R^{d_2})$
consists of all
$a\in C^\infty(X\times\R^{d_1}\times\R^{d_2})$ such that, for every
multi-index $\alpha_i,\beta_i$, there is a constant
$C_{\alpha_1,\alpha_2,\beta_1,\beta_2}$ satisfying
\begin{equation}\label{eq:product-symbol-estimate}
 \bigl\lvert
   \partial_{\xi_1}^{\alpha_1}\partial_{\xi_2}^{\alpha_2}
   \partial_{x_1}^{\beta_1}\partial_{x_2}^{\beta_2}
   a(x_1,x_2,\xi_1,\xi_2)\bigr\rvert
 \leq C_{\alpha_1,\alpha_2,\beta_1,\beta_2}
      \langle\xi_1\rangle^{r_1-\abs{\alpha_1}}
      \langle\xi_2\rangle^{r_2-\abs{\alpha_2}}.
\end{equation}
The Fr\'{e}chet topology is generated by the seminorms

\begin{equation}\label{eq:product-symbol-seminorm}
 \sup_{x,\xi_1,\xi_2}
 \langle\xi_1\rangle^{-r_1+\abs{\alpha_1}}
 \langle\xi_2\rangle^{-r_2+\abs{\alpha_2}}
 \bigl\lvert\partial_{\xi_1}^{\alpha_1}\partial_{\xi_2}^{\alpha_2}
 \partial_{x_1}^{\beta_1}\partial_{x_2}^{\beta_2}a(x,\xi_1,\xi_2)\bigr\rvert.
\end{equation}
For later estimates, we use the finite seminorms
\[
 |a|_{r_1,r_2;N}:=
 \max_{|\alpha_1|+|\alpha_2|+|\beta|\leq N}
 \sup_{x,\xi}
 \frac{|\partial_{\xi_1}^{\alpha_1}
          \partial_{\xi_2}^{\alpha_2}\partial_x^\beta a(x,\xi)|}
 {\langle\xi_1\rangle^{r_1-|\alpha_1|}
  \langle\xi_2\rangle^{r_2-|\alpha_2|}},
 \qquad N\in\N_0.
\]
We set
\[
 \Psi^{r_1,r_2}(X)
 :=\bigl\{\Op(a):a\in
 S^{r_1,r_2}(X\times\R^{d_1}\times\R^{d_2})\bigr\},
\]
where the quantisation is given by \eqref{eq:left-quantization}.
\end{definition}
We also write
\[
 S^{-\infty,r_2}:=\bigcap_{N\geq0}S^{-N,r_2},
 \qquad
 S^{r_1,-\infty}:=\bigcap_{N\geq0}S^{r_1,-N},
\]
and define the corresponding operator classes by left quantisation.  Thus, for
example,
$\Psi^{-\infty,r_2}(X)=\bigcap_{N\geq0}\Psi^{-N,r_2}(X)$.
Fix cutoff functions $\chi_i\in C^\infty(\R^{d_i})$ such that
$\chi_i=0$ near the origin and $\chi_i=1$ for $\abs{\xi_i}\geq2$.
\begin{definition}\label{def:principal-triple}
A symbol
$a\in S^{r_1,r_2}(X\times\R^{d_1}\times\R^{d_2})$
is \emph{classical} if there exist face components
\[
 a_{r_1-j,\bullet},
 \qquad a_{\bullet,r_2-k},
 \qquad j,k\in\mathbb N_0,
\]
and joint components
\[
 a_{r_1-j,r_2-k},
 \qquad j,k\in\mathbb N_0,
\]
with the following properties.
\begin{enumerate}[$\rm (i)$]
\item For every $j$, the component
$a_{r_1-j,\bullet}$ is smooth for $\xi_1\neq0$, positively
homogeneous of degree $r_1-j$ in $\xi_1$, and classical of order $r_2$
in $\xi_2$, uniformly for $\left(x,\frac{\xi_1}{\abs{\xi_1}}\right)$.  Thus, for every
$K\in\mathbb N_0$,
\[
 \chi_1\biggl(a_{r_1-j,\bullet}
 -\sum_{k=0}^{K-1}\chi_2a_{r_1-j,r_2-k}\biggr)
 \in S^{r_1-j,r_2-K}
 (X\times\R^{d_1}\times\R^{d_2}).
\]
Empty sums are understood to be zero.  Similarly,
$a_{\bullet,r_2-k}$ is smooth for $\xi_2\neq0$, positively
homogeneous of degree $r_2-k$ in $\xi_2$, and classical of order $r_1$
in $\xi_1$, uniformly for $\left(x,\frac{\xi_2}{\abs{\xi_2}}\right)$, with
\[
 \chi_2\biggl(a_{\bullet,r_2-k}
 -\sum_{j=0}^{J-1}\chi_1a_{r_1-j,r_2-k}\biggr)
 \in S^{r_1-J,r_2-k}
 (X\times\R^{d_1}\times\R^{d_2})
\]
for every $J\in\mathbb N_0$.
\item Each $a_{r_1-j,r_2-k}$ is smooth for $\xi_1\neq0$ and
$\xi_2\neq0$ and is separately positively homogeneous of degrees $r_1-j$
and $r_2-k$.  
Thus, for $t_1,t_2>0$,
\[
 a_{r_1-j,r_2-k}(x,t_1\xi_1,t_2\xi_2)
 =t_1^{r_1-j}t_2^{r_2-k}a_{r_1-j,r_2-k}(x,\xi_1,\xi_2).
\]
The two face expansions have the same coefficients:
\[
 \bigl(a_{r_1-j,\bullet}\bigr)_{r_2-k}
 =a_{r_1-j,r_2-k}
 =\bigl(a_{\bullet,r_2-k}\bigr)_{r_1-j}.
\]
Here the outer subscript denotes the homogeneous component in the
remaining frequency variable.
\item For all $N_1,N_2\in\mathbb N_0$, define
\[
R_{N_1,N_2}(a)
:=  a
-\sum_{j=0}^{N_1-1}\chi_1a_{r_1-j,\bullet}
-\sum_{k=0}^{N_2-1}\chi_2a_{\bullet,r_2-k} 
+\sum_{j=0}^{N_1-1}\sum_{k=0}^{N_2-1}
  \chi_1\chi_2a_{r_1-j,r_2-k}.
\]
Then
\[
 R_{N_1,N_2}(a)\in
 S^{r_1-N_1,r_2-N_2}
 (X\times\R^{d_1}\times\R^{d_2}).
\]
\end{enumerate}

The face components are determined successively by
\[
 a_{r_1-j,\bullet}(x,\omega_1,\xi_2)
 =\lim_{t\to\infty}t^{-r_1+j}
 \biggl(a(x,t\omega_1,\xi_2)
 -\sum_{\ell=0}^{j-1}t^{r_1-\ell}
        a_{r_1-\ell,\bullet}(x,\omega_1,\xi_2)\biggr),
\]
and by the same formula with the two frequency variables interchanged.
The joint components are obtained from the first face by
\[
 a_{r_1-j,r_2-k}(x,\omega_1,\omega_2)
 =\lim_{t\to\infty}t^{-r_2+k}
 \biggl(a_{r_1-j,\bullet}(x,\omega_1,t\omega_2)
 -\sum_{\ell=0}^{k-1}t^{r_2-\ell}
       a_{r_1-j,r_2-\ell}(x,\omega_1,\omega_2)\biggr).
\]
These formulas prove uniqueness. Taking $N_1=N_2=1$, we obtain
\begin{equation}\label{eq:first-layer}
 a-\chi_1a_{r_1,\bullet}
   -\chi_2a_{\bullet,r_2}
   +\chi_1\chi_2a_{r_1,r_2}
 \in S^{r_1-1,r_2-1}
 (X\times\R^{d_1}\times\R^{d_2}).
\end{equation}
We write
$S_{\mathrm{cl}}^{r_1,r_2}
 (X\times\R^{d_1}\times\R^{d_2})$
for the class of classical symbols. 
\par
We equip $S_{\mathrm{cl}}^{r_1,r_2}$ with the Fr\'echet topology
generated by
\[
 a\longmapsto
 |R_{N_1,N_2}(a)|_{r_1-N_1,r_2-N_2;L},
 \qquad N_1,N_2,L\in\N_0.
\]
  Finally, set
\[
 \Psi_{\mathrm{cl}}^{r_1,r_2}(X)
 :=\Op\bigl(S_{\mathrm{cl}}^{r_1,r_2}
 (X\times\R^{d_1}\times\R^{d_2})\bigr).
\]
\end{definition}
For $A\in\Psi_{\mathrm{cl}}^{r_1,r_2}(X)$, the principal face symbols are
\[
 \sigma_{r_1,\bullet}(A)
 :=\Op_{x_2}\bigl(\sigma(A)_{r_1,\bullet}\bigr),
 \qquad
 \sigma_{\bullet,r_2}(A)
 :=\Op_{x_1}\bigl(\sigma(A)_{\bullet,r_2}\bigr).
\]
In the first formula $(x_1,\xi_1)$ are parameters, and in the
second $(x_2,\xi_2)$ are parameters.
The two face symbols are operator-valued, and $\sigma(A)_{r_1,r_2}$
is their common scalar joint principal symbol.

Let $n=d_1+d_2$. For a smooth amplitude $q(x,y,\xi)$, put
\[
 |q|^{\mathrm{amp}}_{r_1,r_2;N}:=
 \max_{|\alpha_1|+|\alpha_2|+|\beta|+|\gamma|\leq N}
 \sup_{x,y,\xi}
 \frac{|\partial_{\xi_1}^{\alpha_1}\partial_{\xi_2}^{\alpha_2}
          \partial_x^\beta\partial_y^\gamma q(x,y,\xi)|}
 {\langle\xi_1\rangle^{r_1-|\alpha_1|}
  \langle\xi_2\rangle^{r_2-|\alpha_2|}}.
\]
Suppose that these seminorms are finite for every $N$. Choose
$\vartheta\in\mathscr S(\R^n)$ with $\vartheta(0)=1$, and define
\[
 K_q(x,y)=(2\pi)^{-n}\lim_{\varepsilon\downarrow0}
 \int_{\R^n}e^{i(x-y)\cdot\xi}\vartheta(\varepsilon\xi)
 q(x,y,\xi)\,d\xi
 \quad\text{in }\mathscr S'(\R^{2n}).
\]
The limit is independent of $\vartheta$; we write
$\operatorname{Os}\!\int$ for the corresponding distributional integral.
The operator $T_q$
with kernel $K_q$ has the form $T_q=\Op(a)$, where
$a\in S^{r_1,r_2}$. For every $N$, there are $N'$ and $C_N$
such that
\[
 |a|_{r_1,r_2;N}\leq C_N|q|^{\mathrm{amp}}_{r_1,r_2;N'}.
\]
See \cite[Lemma~15.3]{N11} and the paragraph following it.

Composition is continuous in the product symbol classes of
\Cref{def:symbol-class} by \cite[Theorem~3.2]{N12}. For the formal adjoint, the right symbol of
$\Op(a)^*$ is $\overline a$. The map from right to left symbols
is continuous on $S^{r_1,r_2}$ by \cite[Lemma~15.3]{N11}  and the
paragraph following it.

For classical operators, we use the two principal face symbols
described in \cite[Section~3.1.1]{BS16}. At each face,
composition and adjoints are taken in the remaining variable.
Borsero and Seiler give these formulas for the Shubin classes in
\cite[Sections~2.2.1--2.2.2]{BS16}. For the composition
formula in the Euclidean calculus, see also
\cite[Lemma~1.1]{B12}.

The next two lemmas use H\"ormander's asymptotic expansions
\cite[Theorems~18.5.4 and~18.5.10, formulas~(18.5.20)--(18.5.21)]{H85}.
In H\"ormander's notation, $S^{t_1,t_2}=S(m,\mathfrak g)$, where
\[
 m(\xi)=\langle\xi_1\rangle^{t_1}\langle\xi_2\rangle^{t_2},
 \qquad
 \mathfrak g_{(x,\xi)}(y,\eta)
 =|y|^2+\sum_{i=1}^2\frac{|\eta_i|^2}{\langle\xi_i\rangle^2}.
\]
The Planck function of this metric is
$\mathfrak h(\xi)=\max_{i=1,2}\langle\xi_i\rangle^{-1}$.

Write $\alpha=(\alpha_1,\alpha_2)$, with
$|\alpha|=|\alpha_1|+|\alpha_2|$ and $\alpha!=\alpha_1!\alpha_2!$.
For $c_\alpha\in S^{t_1-|\alpha_1|,t_2-|\alpha_2|}$, we write
$c\sim\sum_\alpha c_\alpha$ if
\[
 c-\sum_{\substack{|\alpha_1|<N_1\\|\alpha_2|<N_2}}c_\alpha
 \in S^{t_1-N_1,t_2}+S^{t_1,t_2-N_2}
 \qquad\text{for all integers }N_1,N_2\geq1.
\]
Fix $N_1,N_2\geq1$ and put $L=N_1+N_2-1$.
If $|\alpha_1|<N_1$ and $|\alpha_2|<N_2$, then $|\alpha|\leq L-1$.
For $|\alpha|<L$ with $|\alpha_i|\geq N_i$ for some $i$, the term
$c_\alpha$ belongs to $S^{t_1-N_1,t_2}$ or $S^{t_1,t_2-N_2}$.
By H\"ormander's expansion, the remainder
$r_L=c-\sum_{|\alpha|<L}c_\alpha$ belongs to
$S(m\mathfrak h^L,\mathfrak g)$.

For $i=1,2$ and every multi-index $\alpha$,
\[
 \bigl|\partial_\xi^\alpha\langle\xi_i\rangle^{-N_i}\bigr|
 \leq C_\alpha\langle\xi_i\rangle^{-N_i}
       \prod_{k=1}^2\langle\xi_k\rangle^{-|\alpha_k|}.
\]
Adding the two estimates gives the same bound for the sum
$\langle\xi_1\rangle^{-N_1}+\langle\xi_2\rangle^{-N_2}$,
with the sum on the right-hand side. For the fraction
$\frac{1}{\langle\xi_1\rangle^{-N_1}+\langle\xi_2\rangle^{-N_2}}$,
differentiate
\[
 \bigl(\langle\xi_1\rangle^{-N_1}+\langle\xi_2\rangle^{-N_2}\bigr)
 \frac{1}{\langle\xi_1\rangle^{-N_1}+\langle\xi_2\rangle^{-N_2}}
 =1
\]
and use induction on $|\alpha|$. The absolute value of the
$\alpha$-th derivative of the fraction is bounded by the fraction
itself times $C_\alpha\prod_{k=1}^2\langle\xi_k\rangle^{-|\alpha_k|}$.
Multiplying the fraction by $\langle\xi_i\rangle^{-N_i}$ and using
the product rule gives
\[
 \left|
 \partial_\xi^\alpha
 \left(
 \frac{\langle\xi_i\rangle^{-N_i}}
      {\langle\xi_1\rangle^{-N_1}+\langle\xi_2\rangle^{-N_2}}
 \right)
 \right|
 \leq C_\alpha'
 \frac{\langle\xi_i\rangle^{-N_i}}
      {\langle\xi_1\rangle^{-N_1}+\langle\xi_2\rangle^{-N_2}}
 \prod_{k=1}^2\langle\xi_k\rangle^{-|\alpha_k|}.
\]

Since $L\geq N_i$ for $i=1,2$, we have
\[
 \mathfrak h^L\leq
 \langle\xi_1\rangle^{-N_1}+\langle\xi_2\rangle^{-N_2}.
\]
For $i=1,2$, set
\[
 r_{L,i}=
 \frac{\langle\xi_i\rangle^{-N_i}}
      {\langle\xi_1\rangle^{-N_1}+\langle\xi_2\rangle^{-N_2}}\,r_L.
\]
The two coefficients of $r_L$ add up to $1$, so
$r_L=r_{L,1}+r_{L,2}$. Applying the product rule to $r_{L,i}$
and using the derivative bounds above gives
$r_{L,i}\in S(m\langle\xi_i\rangle^{-N_i},\mathfrak g)$.
Thus $r_{L,1}\in S^{t_1-N_1,t_2}$ and
$r_{L,2}\in S^{t_1,t_2-N_2}$.
\begin{lemma}\label{lem:calculus-rules}
Let $A\in\Psi^{r_1,r_2}(X)$ and $B\in\Psi^{s_1,s_2}(X)$.
Then $AB\in\Psi^{r_1+s_1,r_2+s_2}(X)$, and composition is a
continuous bilinear map on the corresponding symbol spaces.
The symbol of $AB$ satisfies
\begin{equation}\label{eq:composition-expansion}
 \sigma(AB)\sim\sum_\alpha\frac{i^{-|\alpha|}}{\alpha!}
 \bigl(\partial_\xi^\alpha\sigma(A)\bigr)\bigl(\partial_x^\alpha\sigma(B)\bigr).
\end{equation}
If $A$ and $B$ are classical, then
$AB\in\Psi_{\mathrm{cl}}^{r_1+s_1,r_2+s_2}(X)$, and
the principal face symbols satisfy
\[
 \begin{aligned}
 \sigma_{r_1+s_1,\bullet}(AB)
 &=\sigma_{r_1,\bullet}(A)\,\sigma_{s_1,\bullet}(B),\\
 \sigma_{\bullet,r_2+s_2}(AB)
 &=\sigma_{\bullet,r_2}(A)\,\sigma_{\bullet,s_2}(B).
 \end{aligned}
\]
The products on the right are operator compositions in the remaining
variable. The joint principal symbol is
\begin{equation}\label{eq:joint-product}
 \sigma(AB)_{r_1+s_1,r_2+s_2}=\sigma(A)_{r_1,r_2}\,\sigma(B)_{s_1,s_2}.
\end{equation}
\end{lemma}

\begin{lemma}\label{lem:adjoint-rules}
Let $A\in\Psi^{r_1,r_2}(X)$. Its formal adjoint $A^*$ belongs
to $\Psi^{r_1,r_2}(X)$, and its left symbol satisfies
\begin{equation}\label{eq:adjoint-expansion}
 \sigma(A^*)\sim
 \sum_\alpha \frac{i^{-|\alpha|}}{\alpha!}
 \partial_\xi^\alpha\partial_x^\alpha\overline{\sigma(A)}.
\end{equation}

The map $\sigma(A)\mapsto\sigma(A^*)$ is conjugate-linear and
continuous on $S^{r_1,r_2}$. If $A$ is classical, then
$A^*\in\Psi_{\mathrm{cl}}^{r_1,r_2}(X)$ and
\[
 \begin{aligned}
 \sigma_{r_1,\bullet}(A^*)
 &=\bigl(\sigma_{r_1,\bullet}(A)\bigr)^*,\\
 \sigma_{\bullet,r_2}(A^*)
 &=\bigl(\sigma_{\bullet,r_2}(A)\bigr)^*.
 \end{aligned}
\]
The adjoints on the right are taken in $x_2$ and $x_1$,
respectively. The joint principal symbol satisfies
\[
 \sigma(A^*)_{r_1,r_2}=\overline{\sigma(A)_{r_1,r_2}}.
\]
\end{lemma}

\begin{definition}\label{def:support}
A continuous linear operator $T:\mathscr S(X)\to\mathscr S'(X)$
is \emph{compactly supported from the right} if
$TM_\varphi=T$ for some real $\varphi\in C_c^\infty(X)$.
It is \emph{compactly supported from the left} if
$M_\varphi T=T$ for some such $\varphi$, and
\emph{compactly supported} if a single $\varphi$ satisfies
\[
 M_\varphi T=T=TM_\varphi.
\]
A cutoff of the form $\varphi(x)=\varphi_1(x_1)\varphi_2(x_2)$,
with real $\varphi_i\in C_c^\infty(\R^{d_i})$, is called a
\emph{product cutoff}. For bounded operators on $L_2(X)$, these
identities may equivalently be read on $L_2(X)$.
\end{definition}

\subsection{Weak Lorentz ideals, Marcinkiewicz ideals}
\label{sec:ideal-preliminaries}

All ideals in this subsection consist of compact operators. For a compact operator $T$ on a Hilbert space $K$, we write $\mu(t,T)$, $t\geq0$, for its
generalised singular value function with respect to the usual operator trace:
\[
 \mu(t,T):=
 \inf\bigl\{\norm{T(1-E)}_{\mathcal B(K)}:
 E=E^*=E^2,\ \Tr(E)\leq t\bigr\}.
\]
For $j\in\N_0$, $\mu(j,T)$ is the $(j+1)$-st singular value; thus
\[
 \mu(0,T)\geq\mu(1,T)\geq\cdots\geq0.
\]
Since every finite-rank projection has integer trace, we have
\begin{equation}\label{eq:continuous-singular value}
 \mu(t,T)=\mu(\floor{t},T),\qquad t\geq0.
\end{equation}
In particular, for $\alpha>0$,
\[
 \lim_{t\to\infty}t^\alpha\mu(t,T)=L
 \quad\Longleftrightarrow\quad
 \lim_{j\to\infty}(j+1)^\alpha\mu(j,T)=L.
\]

For $p>0$, the Schatten ideal $\mathcal L_p$ and the weak Schatten ideal
$\mathcal L_{p,\infty}$ consist of the operators for which
\[
 \norm{T}_p
 :=\Bigg(\sum_{j\geq0}\mu(j,T)^p\Bigg)^{\frac{1}{p}}
 \quad\text{and}\quad
 \norm{T}_{p,\infty}
 :=\sup_{j\geq0}(j+1)^{\frac{1}{p}}\mu(j,T),
\]
respectively, are finite. The functional $\norm{\cdot}_p$ is a norm
for $p\geq1$ and a quasi-norm for $0<p<1$. The functional
$\norm{\cdot}_{p,\infty}$ is a quasi-norm for every $p>0$.

Let $v$ be a positive decreasing function on $[0,\infty)$ that is
regularly varying with index $-\alpha<0$, that is,
\[
 \lim_{t\to\infty}\frac{v(\lambda t)}{v(t)}
 =\lambda^{-\alpha}
 \qquad\text{for every }\lambda>0.
\]
Following \cite[Definition~2.26]{PT26a}, we write
$\ideal{v}$ for the weak Lorentz ideal of operators $T$ such that
\[
 \norm{T}_v:=\sup_{j\geq0}\frac{\mu(j,T)}{v(j)}<\infty.
\]
In the terminology of \cite[Sections~1.2 and~1.4]{FGHS26},
$\mathcal L_v$ is a quasi-Banach Marcinkiewicz operator ideal.

Let $\idealzero{v}$ denote the closure of the finite-rank operators in
this quasi-norm. By
\cite[Propositions~2.27 and 2.34]{PT26a},
$\ideal{v}$ is complete and
\[
 \idealzero{v}=\{T:\mu(j,T)=o(v(j))\text{ as }j\to\infty\}.
\]
For a general completeness theorem based on the Calkin correspondence,
see \cite{S14}.
The quotient quasi-norm of the class of $T$ in
$\ideal{v}/\idealzero{v}$ is
\[
 q_v(T):=\limsup_{j\to\infty}\frac{\mu(j,T)}{v(j)}
\]
by \cite[Lemma~2.32 and formula~(4.3)]{PT26a}.
If $v$ is discontinuous, we may use a continuous regularly varying
function with the same values at the nonnegative integers
\cite[Remark~2.23]{PT26a}.

Recall that $g(t)=\frac{\log(t+2)}{t+1}$. For $p>0$, set
\[
 h_p(t):=(t+1)^{-\frac{1}{p}},
 \qquad
 g_p(t):=g(t)^{\frac{1}{p}},
 \qquad t\geq0.
\]
Both functions are decreasing and regularly varying with index $-\frac{1}{p}$.
We have
\[
 \ideal{h_p}=\mathcal L_{p,\infty},
 \qquad
 \idealzero{h_p}=(\mathcal L_{p,\infty})_0,
\]
where $(\mathcal L_{p,\infty})_0$ is the quasi-norm closure of the
finite-rank operators in $\mathcal L_{p,\infty}$. For the weight $g_p$,
the quasi-norm is
\begin{equation}\label{eq:gp-quasinorm}
 \norm{T}_{g_p}:=\sup_{j\geq0}\frac{\mu(j,T)}{g_p(j)}.
\end{equation}
Note that $g_{\frac{p}{2}}=g_p^2$.

Let $\psi:[0,\infty)\to[0,\infty)$ be increasing and concave, with
$\psi(0)=0$, $\psi(t)\to\infty$ and $\psi(t)=o(t)$ as $t\to\infty$.
Put $F_T(t)=\int_0^t\mu(s,T)\,ds$. Following
\cite[Section~1.2]{GS14}, we define the Marcinkiewicz
ideal $\mathcal M_\psi$ by the condition
\[
 \norm{T}_{\mathcal M_\psi}
 :=\sup_{t>0}\frac{F_T(t)}{\psi(t)}
 =\sup_{N\geq1}\frac{1}{\psi(N)}\sum_{j=0}^{N-1}\mu(j,T)<\infty.
\]
Indeed, $F_T$ is affine on each interval $[N,N+1]$ and $\psi$
is concave. Hence a bound $F_T\leq C\psi$ at the endpoints holds
throughout the interval.

For $\beta\geq1$, let
\[
 \psi_{1,\beta}(t)=\bigl[\log(1+t^{\frac{1}{\beta}})\bigr]^\beta,
 \qquad
 \psi_{1,\beta}(t)\sim\beta^{-\beta}(\log t)^\beta
 \quad(t\to\infty),
\]
as in \cite[Example~1.6]{GS14}. The choice $\beta=1$
gives the Dixmier--Macaev ideal
$\mathcal M_{1,\infty}:=\mathcal M_{\psi_{1,1}}$.
Since $g$ is decreasing and $g(t)\sim t^{-1}\log t$,
\[
 \sum_{j=0}^{N-1}g(j)=\int_0^N g(t)\,dt+O(1)
 \sim\frac{1}{2}(\log N)^2\sim 2\psi_{1,2}(N).
\]
The construction in the proof of
\cite[Proposition~10]{SS13}
gives the following strict inclusions,
\[
 \mathcal L_{1,\infty}\subsetneq\mathcal M_{1,\infty},
 \qquad
 \mathcal L_g\subsetneq\mathcal M_{\psi_{1,2}}.
\]
For the second inclusion we have the bound
\begin{equation}\label{eq:log-marcinkiewicz-embedding}
 \norm{T}_{\mathcal M_{\psi_{1,2}}}
 \leq\left(\sup_{N\geq1}
       \frac{\sum_{j=0}^{N-1}g(j)}{\psi_{1,2}(N)}\right)\norm T_g,
 \qquad T\in\mathcal L_g.
\end{equation}

For $p>1$ and $v\in\{h_p,g_p\}$, an equivalent Banach norm is
\[
 \|T\|_{v,\mathrm{ave}}:=\sup_{N\geq1}
 \frac{\sum_{j=0}^{N-1}\mu(j,T)}{\sum_{j=0}^{N-1}v(j)},
\]
see \cite[Proposition~2.36(ii)]{PT26a}.

The diagonal subspace of $\mathcal L_g$ has quasi-norm
$\sup_{j\geq0}\frac{x_j^*}{g(j)}$, where $(x_j^*)$ is the decreasing
rearrangement of the absolute values of the diagonal entries. By
\cite[Theorem~2.5.11(ii)]{CRS07}, with $p=1$
and $W_j=g(j)^{-1}$, normability of this subspace requires
$\sum_{j=0}^{N-1}g(j)=O(Ng(N-1))$. Since
\[
 \frac{\sum_{j=0}^{N-1}g(j)}{Ng(N-1)}\sim\frac{1}{2}\log N,
\]
$\mathcal L_g$ admits no equivalent norm.

We now return to a positive decreasing weight $v$, regularly
varying with index $-\alpha<0$. By the Aoki--Rolewicz theorem
\cite{A42,R57}, there are $0<\rho\leq1$, $c,C>0$
and a quasi-norm
$\triplenorm{\cdot}_v$ such that
\[
 \begin{gathered}
 c\|T\|_v\leq\triplenorm{T}_v\leq C\|T\|_v,\\
 \triplenorm{S+T}_v^\rho
 \leq\triplenorm{S}_v^\rho+\triplenorm{T}_v^\rho.
 \end{gathered}
\]
For the quotient functional $q_v$, \cite[Lemma~4.1]{PT26a} gives

\begin{equation}\label{eq:q-quasi-triangle}
 q_v(S+T)\leq C_v\bigl(q_v(S)+q_v(T)\bigr),
 \qquad S,T\in\ideal{v}.
\end{equation}

The following theorem and its corollary are due to Ponge and Tian
\cite[Theorem~4.14 and Corollary~4.17]{PT26a}.

\begin{theorem}\label{thm:tail-stability}
Let $T\in\ideal{v}$ and let $(T_r)_{r\geq1}$ be a sequence in
$\ideal{v}$ such that
\begin{equation}\label{eq:q-convergence}
 q_v(T_r-T)\longrightarrow0
 \qquad\text{as }r\to\infty.
\end{equation}
If the limit
\[
 c_r:=\lim_{j\to\infty}\frac{\mu(j,T_r)}{v(j)}
\]
exists for every $r$, then $(c_r)$ converges and
\[
 \lim_{j\to\infty}\frac{\mu(j,T)}{v(j)}
 =\lim_{r\to\infty}c_r.
\]
\end{theorem}

\begin{corollary}\label{cor:zero-perturbation}
If $T\in\ideal{v}$ satisfies $\frac{\mu(j,T)}{v(j)}\to c$ as $j\to\infty$
and $E\in\idealzero{v}$, then
\[
 \lim_{j\to\infty}\frac{\mu(j,T+E)}{v(j)}=c.
\]
\end{corollary}

We will need the following H\"older's inequality for weak Schatten ideals in the form
given by Sukochev and Zanin \cite[Theorem~4]{SZ21}.

\begin{lemma}\label{lem:weak-holder}
Let $p,q,r>0$ satisfy $\frac{1}{r}=\frac{1}{p}+\frac{1}{q}$.
If $T\in\mathcal L_{p,\infty}$ and $S\in\mathcal L_{q,\infty}$,
then $TS\in\mathcal L_{r,\infty}$ and
\begin{equation}\label{eq:prelim-weak-holder}
 \norm{TS}_{r,\infty}
 \leq
 \frac{(p+q)^{\frac{1}{p}+\frac{1}{q}}}
      {q^{\frac{1}{p}}p^{\frac{1}{q}}}\,
 \norm{T}_{p,\infty}\norm{S}_{q,\infty}.
\end{equation}
\end{lemma}

\section{Tensor-product singular value asymptotics and divisor counting}\label{sec:tensor}

In this section we show how the singular value asymptotics of two
compact operators determine those of their tensor product.

For a compact operator $T$, define its singular value counting
function by
\[
 \nu_T(s):=\#\{j\geq0:\mu(j,T)>s\},\qquad s>0.
\]

\begin{theorem}\label{thm:tensor-weyl}
Let $0<p<\infty$.  Suppose $S_1,S_2\in\mathcal L_{p,\infty}$ and
\begin{equation}\label{eq:one-factor-asymptotic}
 \lim_{j\to\infty}(j+1)^{\frac{1}{p}}\mu(j,S_i)=c_i,
 \qquad i=1,2.
\end{equation}
Then
\begin{equation}\label{eq:tensor-sv-limit}
 \lim_{j\to\infty}
 \left(\frac{j+1}{\log(j+2)}\right)^{\frac{1}{p}}
 \mu(j,S_1\otimes S_2)=c_1c_2.
\end{equation}
If $c_1c_2>0$, the equivalent counting-function statement is
\begin{equation}\label{eq:tensor-counting-limit}
 \lim_{s\downarrow0}
 \frac{\nu_{S_1\otimes S_2}(s)}{s^{-p}\log\!\left(\frac{1}{s}\right)}
 =p(c_1c_2)^p.
\end{equation}
\end{theorem}

For $s>0$ and $j\in\mathbb N_0$, at most $j$ singular values
of $T$ exceed $s$ if and only if $\mu(j,T)\leq s$. Thus
\begin{equation}\label{eq:generalised-inverse}
 \nu_T(s)\leq j\quad\Longleftrightarrow\quad\mu(j,T)\leq s,
 \qquad
 \mu(j,T)=\inf\{s>0:\nu_T(s)\leq j\}.
\end{equation}

For compact $S_1$ and $S_2$, the nonzero singular values of
$S_1\otimes S_2$ are the positive terms in
\begin{equation}\label{eq:tensor-multiset}
 \{\mu(k,S_1)\mu(l,S_2):k,l\geq0\}
\end{equation}
arranged in decreasing order. Each pair $(k,l)$ with positive product contributes one term.

Indeed,
\[
 \begin{aligned}
 |S_1\otimes S_2|
 &=\bigl(S_1^*S_1\otimes S_2^*S_2\bigr)^{\frac{1}{2}}
   =|S_1|\otimes|S_2|,\\
 (|S_1|\otimes|S_2|)(e_k\otimes f_l)
 &=\mu(k,S_1)\mu(l,S_2)e_k\otimes f_l,
 \end{aligned}
\]
where $e_k$ and $f_l$ are orthonormal eigenvectors corresponding
to the positive eigenvalues of $|S_1|$ and $|S_2|$. The vectors
$e_k\otimes f_l$ form an orthonormal basis of
$\ker(S_1\otimes S_2)^\perp$.

\begin{lemma}\label{lem:divisor}
As $R\to\infty$,
\[
 D(R):=\#\{(k,l)\in\N_0^2:(k+1)(l+1)\leq R\}
 =R\log R+O(R).
\]
The same asymptotic holds with $<R$ in place of $\leq R$.
In particular, $D(R)\leq C R\log(e+R)$ for $R\geq1$.
\end{lemma}

\begin{proof}
For $R\geq1$,
\[
 D(R)=\sum_{r=1}^{\floor R}\left\lfloor\frac{R}{r}\right\rfloor
 =R\sum_{r=1}^{\floor R}\frac{1}{r}+O(\floor R)
 =R\log R+O(R).
\]

If $D_{<}(R):=\#\{(k,l):(k+1)(l+1)<R\}$, then
\[
 0\leq D(R)-D_{<}(R)
 =\#\{(k,l):(k+1)(l+1)=R\}\leq\lfloor R\rfloor.
\]
Thus $D_{<}(R)=R\log R+O(R)$.
\end{proof}

\begin{lemma}\label{lem:tensor-upper}
If $S_1,S_2\in\mathcal L_{p,\infty}$, then
\[
 S_1\otimes S_2\in\ideal{g_p}
\]
and
\[
 \norm{S_1\otimes S_2}_{g_p}
 \leq C_p\norm{S_1}_{p,\infty}\norm{S_2}_{p,\infty}.
\]
\end{lemma}

\begin{proof}
Set
\[
 a=\norm{S_1}_{p,\infty},
 \qquad b=\norm{S_2}_{p,\infty}.
\]
We may assume $ab>0$.  For all $k,l\geq0$, we have
\[
 \mu(k,S_1)\mu(l,S_2)
 \leq ab\bigl((k+1)(l+1)\bigr)^{-\frac{1}{p}}.
\]
From the tensor-product formula \eqref{eq:tensor-multiset}, we obtain, for $s>0$,
\begin{equation} \label{eq:tensor-upper-counting}
 \nu_{S_1\otimes S_2}(s)
 \leq
 \#\biggl\{(k,l)\in\N_0^2:(k+1)(l+1)
 <\Bigl(\frac{ab}{s}\Bigr)^p\biggr\}
\leq D\biggl(\Bigl(\frac{ab}{s}\Bigr)^p\biggr),
\end{equation}
where we set $D(R)=0$ for $0<R<1$.

Let $M\geq1$ and put
\[
 s_j=Mab\,g_p(j),
 \qquad
 R_j=\left(\frac{ab}{s_j}\right)^p
 =\frac{j+1}{M^p\log(j+2)}.
\]
If $R_j<1$, then \eqref{eq:tensor-upper-counting} gives
$\nu_{S_1\otimes S_2}(s_j)=0$.  If $R_j\geq1$, then
\Cref{lem:divisor} gives
\[
 \nu_{S_1\otimes S_2}(s_j)
 \leq C_0R_j\log(e+R_j)
 \leq \frac{C_0C_1}{M^p}(j+1),
\]
where $C_1$ is independent of $j$ and $M$, since
$\log(e+R_j)\leq C_1\log(j+2)$.  Take $M=M_p$ large enough that
$C_0C_1M^{-p}<1$.  Then
\[
 \nu_{S_1\otimes S_2}(s_j)<j+1.
\]
Since the counting function is integer-valued, it is at most $j$, and
\eqref{eq:generalised-inverse} yields
\[
 \mu(j,S_1\otimes S_2)\leq M_pab\,g_p(j),
 \qquad j\geq0.
\]
Consequently,
\[
 \|S_1\otimes S_2\|_{g_p}
 =\sup_{j\geq0}\frac{\mu(j,S_1\otimes S_2)}{g_p(j)}
 \leq M_p\|S_1\|_{p,\infty}\|S_2\|_{p,\infty}.
\]
\end{proof}

\begin{lemma}\label{lem:tensor-strong-weak}
Let $0<p<\infty$.  If
\[
 S_1\in\mathcal L_p,
 \qquad
 S_2\in\mathcal L_{p,\infty},
\]
then $S_1\otimes S_2\in\mathcal L_{p,\infty}$ and
\[
 \norm{S_1\otimes S_2}_{p,\infty}
 \leq \norm{S_1}_p\norm{S_2}_{p,\infty}.
\]
The same conclusion holds with the two factors interchanged.
\end{lemma}

\begin{proof}
Write
\[
 a_k=\mu(k,S_1),
 \qquad
 B=\norm{S_2}_{p,\infty}.
\]
The weak Schatten bound gives, for every $u>0$,
\begin{equation}\label{eq:weak-counting-bound}
 \nu_{S_2}(u)\leq B^p u^{-p}.
\end{equation}
Indeed, if $\mu(l,S_2)>u$, then
$u<B(l+1)^{-\frac{1}{p}}$, so the number of such indices $l$ is at most
$B^pu^{-p}$.  Summing over the first factor in
\eqref{eq:tensor-multiset} and applying \eqref{eq:weak-counting-bound},
we obtain, for $s>0$,
\begin{equation}\label{eq:strong-weak-counting}
 \nu_{S_1\otimes S_2}(s)
=\sum_{k:a_k>0}\nu_{S_2}\Bigl(\frac{s}{a_k}\Bigr)
\leq B^ps^{-p}\sum_{k\geq0}a_k^p
 =\bigl(\norm{S_1}_pB\bigr)^ps^{-p}.
\end{equation}
Set $C=\norm{S_1}_pB$ and assume $C>0$, the case $C=0$ being immediate.
For $j\geq0$ and $\varepsilon>0$, put
\[
 s=(1+\varepsilon)C(j+1)^{-\frac{1}{p}}.
\]
Then \eqref{eq:strong-weak-counting} gives
$\nu_{S_1\otimes S_2}(s)<j+1$.  Since the counting function is
integer-valued, $\nu_{S_1\otimes S_2}(s)\leq j$; hence
\eqref{eq:generalised-inverse} yields
\[
 \mu(j,S_1\otimes S_2)\leq
 (1+\varepsilon)C(j+1)^{-\frac{1}{p}}.
\]
Letting $\varepsilon\downarrow0$, we obtain
\[
 \|S_1\otimes S_2\|_{p,\infty}
 =\sup_{j\geq0}(j+1)^{\frac{1}{p}}\mu(j,S_1\otimes S_2)
 \leq\|S_1\|_p\|S_2\|_{p,\infty}.
\]
The unitary $U(x\otimes y)=y\otimes x$ satisfies
$U(S_1\otimes S_2)U^*=S_2\otimes S_1$, which proves the assertion
with the factors interchanged.
\end{proof}

\begin{lemma}\label{lem:tensor-zero}
If
\[
 S_1\in(\mathcal L_{p,\infty})_0,
 \qquad S_2\in\mathcal L_{p,\infty},
\]
then
\[
 S_1\otimes S_2\in\idealzero{g_p}.
\]
The same assertion holds with the factors interchanged.
\end{lemma}

\begin{proof}
For each $\varepsilon>0$, there is a finite-rank operator $F$ such that
\[
 \norm{S_1-F}_{p,\infty}<\varepsilon.
\]
By \Cref{lem:tensor-upper},
\[
 \norm{(S_1-F)\otimes S_2}_{g_p}
 \leq C_p\varepsilon\norm{S_2}_{p,\infty}.
\]
Since $F\in\mathcal L_p$, \Cref{lem:tensor-strong-weak} gives
$F\otimes S_2\in\mathcal L_{p,\infty}$.  Thus
\[
 \mu(j,F\otimes S_2)=O\bigl((j+1)^{-\frac{1}{p}}\bigr)=o\bigl(g_p(j)\bigr),
\]
Hence $q_{g_p}(F\otimes S_2)=0$, and
\[
 \begin{aligned}
 q_{g_p}(S_1\otimes S_2)
 &\leq C_{g_p}\bigl(
 q_{g_p}((S_1-F)\otimes S_2)+q_{g_p}(F\otimes S_2)\bigr)\\
 &\leq C_{g_p}C_p\varepsilon\|S_2\|_{p,\infty}.
 \end{aligned}
\]
Letting $\varepsilon\downarrow0$ gives
$q_{g_p}(S_1\otimes S_2)=0$.
\end{proof}

Recall that
\[
 q_{h_p}(T)
 =\limsup_{j\to\infty}(j+1)^{\frac{1}{p}}\mu(j,T),
 \qquad
 q_{g_p}(T)
 =\limsup_{j\to\infty}\frac{\mu(j,T)}{g_p(j)}.
\]

\begin{lemma}\label{lem:tensor-tail-map}
For $S_1,S_2\in\mathcal L_{p,\infty}$, we have
\[
 q_{g_p}(S_1\otimes S_2)
 \leq C_p'\norm{S_1}_{p,\infty}q_{h_p}(S_2).
\]
Consequently,
if $q_{h_p}(S_{2,r}-S_2)\to0$, then
\[
 q_{g_p}\bigl(S_1\otimes(S_{2,r}-S_2)\bigr)\longrightarrow0.
\]
The analogous estimate holds with the factors interchanged.  
\end{lemma}

\begin{proof}
Fix $a>q_{h_p}(S_2)$. Write a singular value expansion as
\[
 S_2u=\sum_{k\geq0}\mu(k,S_2)\langle u,e_k\rangle f_k,
\]
where the sum is over the positive singular values. Put
\[
 F_Nu=\sum_{k=0}^{N-1}\mu(k,S_2)\langle u,e_k\rangle f_k,
 \qquad R_N=S_2-F_N;
\]
if $S_2$ has rank less than $N$, take $F_N=S_2$. For all
sufficiently large $N$,
\[
 \mu(j,R_N)=\mu(j+N,S_2)\leq a(j+N+1)^{-\frac{1}{p}}
 \leq a(j+1)^{-\frac{1}{p}},\qquad j\geq0.
\]
Hence $\|R_N\|_{p,\infty}\leq a$. By
\Cref{lem:tensor-upper,lem:tensor-strong-weak},
\[
 \|S_1\otimes R_N\|_{g_p}\leq C_p\|S_1\|_{p,\infty}a,\qquad
 S_1\otimes F_N\in\mathcal L_{p,\infty}\subset\idealzero{g_p}.
\]
It follows from \eqref{eq:q-quasi-triangle} that
\[
 \begin{aligned}
 q_{g_p}(S_1\otimes S_2)
 &\leq C_{g_p}\bigl(q_{g_p}(S_1\otimes R_N)
                    +q_{g_p}(S_1\otimes F_N)\bigr)\\
 &\leq C_{g_p}C_p\|S_1\|_{p,\infty}a.
 \end{aligned}
\]
Letting $a\downarrow q_{h_p}(S_2)$ gives the estimate with
$C_p'=C_{g_p}C_p$. The estimate with the factors interchanged
follows by unitary equivalence.
\end{proof}

Now we are ready to give the proof of \Cref{thm:tensor-weyl}.
\begin{proof}[Proof of \Cref{thm:tensor-weyl}]
First suppose $c_1c_2=0$.  If, for instance, $c_1=0$, then
\eqref{eq:one-factor-asymptotic} says precisely that
$S_1\in(\mathcal L_{p,\infty})_0$.  Hence \Cref{lem:tensor-zero} gives
$S_1\otimes S_2\in\idealzero{g_p}$, which is \eqref{eq:tensor-sv-limit}.

Suppose that $c_1,c_2>0$. Then both operators have infinite rank,
and all their singular values are positive. Put
\[
 \lambda_k^{(i)}=\mu(k-1,S_i)^{-1},\qquad
 N_i(\lambda)=\#\{k\geq1:\lambda_k^{(i)}\leq\lambda\}.
\]
For $0<\varepsilon<c_i$, there is $K_\varepsilon$ such that
\[
 \frac{k^{\frac{1}{p}}}{c_i+\varepsilon}\leq\lambda_k^{(i)}
 \leq\frac{k^{\frac{1}{p}}}{c_i-\varepsilon},\qquad k\geq K_\varepsilon.
\]
Consequently,
\[
 \lfloor((c_i-\varepsilon)\lambda)^p\rfloor-K_\varepsilon
 \leq N_i(\lambda)\leq
 \lfloor((c_i+\varepsilon)\lambda)^p\rfloor+K_\varepsilon.
\]
Divide by $\lambda^p$, and then let $\lambda\to\infty$ and
$\varepsilon\downarrow0$. We obtain
$N_i(\lambda)\sim c_i^p\lambda^p$. Thus
\cite[Lemma~2.2]{GPRV15} gives
\[
 N(\lambda):=\#\{(k,l):\lambda_k^{(1)}\lambda_l^{(2)}\leq\lambda\}
 \sim p(c_1c_2)^p\lambda^p\log\lambda.
\]
For $0<\varepsilon<1$,
\[
 N((1-\varepsilon)\lambda)\leq
 \nu_{S_1\otimes S_2}(\lambda^{-1})\leq N(\lambda).
\]
It follows that
\[
 \begin{aligned}
 p(c_1c_2)^p(1-\varepsilon)^p
 &\leq\liminf_{\lambda\to\infty}
 \frac{\nu_{S_1\otimes S_2}(\lambda^{-1})}{\lambda^p\log\lambda}\\
 &\leq\limsup_{\lambda\to\infty}
 \frac{\nu_{S_1\otimes S_2}(\lambda^{-1})}{\lambda^p\log\lambda}
 \leq p(c_1c_2)^p.
 \end{aligned}
\]
Letting $\varepsilon\downarrow0$ and setting $s=\lambda^{-1}$
proves \eqref{eq:tensor-counting-limit}.

To pass from the counting function to the singular values, put
$c=c_1c_2$ and, for $0<\delta<1$, set
\[
 s_j^\pm=(1\pm\delta)c\,g_p(j).
\]
Substituting these values in \eqref{eq:tensor-counting-limit}, we obtain
\[
 \frac{\nu_{S_1\otimes S_2}(s_j^\pm)}{j+1}
 \longrightarrow(1\pm\delta)^{-p}.
\]
Indeed,
\[
 (s_j^\pm)^{-p}
 =\frac{j+1}{(1\pm\delta)^pc^p\log(j+2)},
 \qquad
 \log\Bigg(\frac{1}{s_j^\pm}\Bigg)=\frac{1}{p}\log(j+1)+o(\log j).
\]
Thus, for all sufficiently large $j$,
\[
 \nu_{S_1\otimes S_2}(s_j^+)<j+1,
 \qquad
 \nu_{S_1\otimes S_2}(s_j^-)>j+1.
\]
The first count is an integer and is at most $j$. By
\eqref{eq:generalised-inverse}, we obtain
\[
 (1-\delta)c\,g_p(j)<\mu(j,S_1\otimes S_2)
 \leq(1+\delta)c\,g_p(j)
\]
for all sufficiently large $j$.  Taking first $j\to\infty$ and then
$\delta\downarrow0$ proves \eqref{eq:tensor-sv-limit}.
\end{proof}

\begin{remark}\label{rem:tensor-history}
For $p=1$ and $\mu(j,S_i)=(j+1)^{-1}$, \eqref{eq:tensor-sv-limit} appears in
\cite[Proposition~3.18, formula~(79)]{DFWW04}. For tensor products of
regularly varying sequences, see also \cite{P18}.
\end{remark}

\section{One-parameter Weyl's law and the quantisation of principal symbols}
\label{sec:one-parameter}

In this section we recall the Birman--Solomyak Weyl's law for singular
values \cite{BS77,BS79}.  For $u\in C_c^\infty(Z_i)$ we construct a one-parameter $\Psi$DO
$\mathcal Q_i(u)$ with compactly supported kernel and principal symbol
$u$. We will see in Section~\ref{sec:product-theorem} that, finite sums of tensor products of the
one-parameter $\Psi$DOs $\mathcal Q_1(u_k)$ and $\mathcal Q_2(v_k)$ constructed in this section will approximate the bi-parameter
$\Psi$DO $\mathcal Q(b)$ constructed in \eqref{eq:joint-canonical-quantization}.

We begin with the following theorem quoted from \cite{BS77,BS79}.

\begin{theorem}\label{thm:one-parameter}
Let $d\geq1$, $s>0$, and $q=\frac{d}{s}$.  If
$P\in\Psi_{\mathrm{cl}}^{-s}(\R^d)$ has a compactly supported
distribution kernel, then $P\in\mathcal L_{q,\infty}$ and 
\[
\lim_{j\to\infty}(j+1)^{\frac{1}{q}}\mu(j,P)
=
d^{-\frac{1}{q}}(2\pi)^{-\frac{d}{q}}
\bigl\lVert\sigma(P)_{-s}\bigr\rVert_{L_q(\R^d\times\Sph^{d-1})}.
\]
 For $0<q<1$, the
right-hand side uses the $L_q$ quasi-norm.
\end{theorem}

Write $J^s=(1-\Delta)^{\frac{s}{2}}$ on $L_2(\R^d)$.

\begin{corollary}\label{cor:one-parameter-supported}
The conclusion of \Cref{thm:one-parameter} also holds if $P$ is
compactly supported from the left or from the right. In particular,
if $\chi\in C_c^\infty(\R^d)$, then
$J^{-s}M_\chi\in\mathcal L_{q,\infty}$ and
\[
 \lim_{j\to\infty}(j+1)^{\frac{1}{q}}\mu(j,J^{-s}M_\chi)
 =d^{-\frac{1}{q}}(2\pi)^{-\frac{d}{q}}
 \norm{\chi}_{L_q(\R^d)}\abs{\Sph^{d-1}}^{\frac{1}{q}}.
\]
\end{corollary}

\begin{proof}
Since $P$ has negative order, it is bounded on $L_2(\R^d)$.
Suppose first that $P=PM_\alpha$, where 
$\alpha\in C_c^\infty(\R^d)$ is real. Put $Q=P^*P$. Then
\[
 Q=M_\alpha Q M_\alpha,
 \qquad
 \supp K_Q\subset\supp\alpha\times\supp\alpha.
\]
The one-parameter composition and adjoint formulas
\cite[Theorems~18.1.7 and~18.1.8]{H85} give
\[
 Q\in\Psi_{\mathrm{cl}}^{-2s}(\R^d),
 \qquad
 \sigma(Q)_{-2s}=|\sigma(P)_{-s}|^2.
\]
Since $\frac{d}{2s}=\frac{q}{2}$, \Cref{thm:one-parameter}
gives $Q\in\mathcal L_{\frac{q}{2},\infty}$ and
\[
 \lim_{j\to\infty}(j+1)^{\frac{2}{q}}\mu(j,Q)
 =d^{-\frac{2}{q}}(2\pi)^{-\frac{2d}{q}}
   \bigl\||\sigma(P)_{-s}|^2\bigr\|_
   {L_{\frac{q}{2}}(\R^d\times\Sph^{d-1})}
 =d^{-\frac{2}{q}}(2\pi)^{-\frac{2d}{q}}
   \|\sigma(P)_{-s}\|_{L_q(\R^d\times\Sph^{d-1})}^2.
\]
Since $|P|=Q^{\frac{1}{2}}$, we have
\[
 P\in\mathcal L_{q,\infty},
 \qquad
 \mu(j,P)=\mu(j,Q)^{\frac{1}{2}}.
\]
Taking square roots gives the required limit.

If $P=M_\alpha P$, then $P^*=P^*M_\alpha$. Apply the
preceding argument to $P^*$, using
\[
 \mu(j,P^*)=\mu(j,P),
 \qquad
 \sigma(P^*)_{-s}=\overline{\sigma(P)_{-s}}.
\]
Finally, $J^{-s}M_\chi$ is compactly supported from the right,
and its principal symbol on $\R^d\times\Sph^{d-1}$ is
$\chi(x)$.
\end{proof}

The formula for $J^{-s}M_\chi$ holds more generally for
$\chi\in C_c(\R^d)$. Since $(J^{-s}M_\chi)^*=M_{\overline\chi}J^{-s}$,
this follows from \cite[Theorems~6.1 and~6.9]{FSZ24}
with $p=\frac ds$, for $d\geq2$ and $d=1$, respectively.

For $i=1,2$, recall that $p=\frac{d_i}{m_i}$, and write
\[
 J_i=(1-\Delta_i)^{\frac{1}{2}},\qquad
 Z_i=\R^{d_i}\times\Sph^{d_i-1},
\]
where $\Delta_i=\sum_{k=1}^{d_i}\partial_{x_{i,k}}^2$.

\begin{lemma}\label{lem:one-disjoint}
Let $P,Q\in\Psi_{\mathrm{cl}}^{-m_i}(\R^{d_i})$ have compactly
supported distribution kernels. Suppose that
$\overline{\sigma(P)_{-m_i}}\,\sigma(Q)_{-m_i}$ vanishes on $Z_i$.
Then
\[
 P^*Q,\ PQ^*\in(\mathcal L_{\frac{p}{2},\infty})_0.
\]
\end{lemma}

\begin{proof}
By the one-parameter composition and adjoint formulas,
\[
 \begin{aligned}
 \sigma(P^*Q)_{-2m_i}&=\overline{\sigma(P)_{-m_i}}\,\sigma(Q)_{-m_i}=0,\\
 \sigma(PQ^*)_{-2m_i}&=\sigma(P)_{-m_i}\,\overline{\sigma(Q)_{-m_i}}=0.
 \end{aligned}
\]
Consequently,
\[
 P^*Q,\ PQ^*\in\Psi_{\mathrm{cl}}^{-2m_i-1}(\R^{d_i}).
\]
Choose a real cutoff $\theta\in C_c^\infty(\R^{d_i})$ such that
$P=M_\theta P=PM_\theta$ and $Q=M_\theta Q=QM_\theta$. Then
\[
 P^*Q=M_\theta P^*QM_\theta,
 \qquad PQ^*=M_\theta PQ^*M_\theta,
\]
so both kernels are supported in $\supp\theta\times\supp\theta$.

For each $A\in\{P^*Q,PQ^*\}$, \Cref{thm:one-parameter} gives
\[
 \mu(j,A)=O\bigl((j+1)^{-\frac{2m_i+1}{d_i}}\bigr).
\]
Since $\frac{2}{p}=\frac{2m_i}{d_i}$, we obtain
\[
 (j+1)^{\frac{2}{p}}\mu(j,A)
 =O\bigl((j+1)^{-\frac{1}{d_i}}\bigr)\longrightarrow 0.
\]
Hence $A\in(\mathcal L_{\frac{p}{2},\infty})_0$.
\end{proof}

We now construct an operator on $\R^{d_i}$ with a given
principal symbol and compactly supported kernel. Fix a compact set
$K_i\subset\R^{d_i}$ and choose real-valued functions
$\alpha_i,\beta_i\in C_c^\infty(\R^{d_i})$ such that
\begin{equation}\label{eq:quantization-cutoffs}
 \alpha_i=\beta_i=1\quad\text{on a neighbourhood of }K_i.
\end{equation}
Let $\chi_i$ be the cutoff function in \Cref{def:principal-triple}.
For $u\in C_c^\infty(Z_i)$ with
$\supp u\subset K_i\times\Sph^{d_i-1}$, put
\[
 a_u(x_i,\xi_i)
 =\chi_i(\xi_i)|\xi_i|^{-m_i}
   u\left(x_i,\frac{\xi_i}{|\xi_i|}\right)
 \quad (\xi_i\ne0),
 \qquad a_u(x_i,0)=0.
\]
Define
\begin{equation}\label{eq:canonical-quantization}
 \mathcal Q_i(u):=M_{\alpha_i}\Op_i(a_u)M_{\beta_i}.
\end{equation}
We have
\[
 K_{\mathcal Q_i(u)}(x_i,y_i)
 =\alpha_i(x_i)K_{\Op_i(a_u)}(x_i,y_i)\beta_i(y_i),
 \qquad
 \supp K_{\mathcal Q_i(u)}\subset\supp\alpha_i\times\supp\beta_i.
\]
Put
\[
 \widetilde u(x_i,\xi_i)
 =|\xi_i|^{-m_i}u\left(x_i,\frac{\xi_i}{|\xi_i|}\right),
 \qquad \xi_i\ne0.
\]
Then $a_u=\chi_i\widetilde u$ and
\[
 \widetilde u(x_i,t\xi_i)=t^{-m_i}\widetilde u(x_i,\xi_i),
 \qquad t>0.
\]
Thus $\mathcal Q_i(u)\in\Psi_{\mathrm{cl}}^{-m_i}(\R^{d_i})$, and
its principal symbol on $Z_i$ is
\begin{equation}\label{eq:canonical-principal-symbol}
 \sigma(\mathcal Q_i(u))_{-m_i}=\alpha_i\beta_i u=u.
\end{equation}

We equip $Z_i$ with the product of the Euclidean metric on
$\R^{d_i}$ and the round metric on $\Sph^{d_i-1}$. For each
integer $N\geq0$, write
\[
 \norm{u}_{C^N(Z_i)}
 :=\max_{0\leq k\leq N}\sup_{z\in Z_i}|\nabla^k u(z)|.
\]

\begin{lemma}\label{lem:quantization-estimate}
With $K_i,\chi_i,\alpha_i,\beta_i$ fixed, there are an integer
$N_i\geq0$ and a constant $C_i>0$ such that
\[
 \norm{\mathcal Q_i(u)}_{p,\infty}
 \leq C_i\norm{u}_{C^{N_i}(Z_i)}
\]
for every $u\in C_c^\infty(Z_i)$ supported in
$K_i\times\Sph^{d_i-1}$.
\end{lemma}

\begin{proof}
Put
\[
 b_u(x_i,\xi_i)=a_u(x_i,\xi_i)\langle\xi_i\rangle^{m_i},
 \qquad B_i(u)=M_{\alpha_i}\Op_i(b_u).
\]
Since $J_i^{-m_i}$ is the Fourier multiplier with symbol
$\langle\xi_i\rangle^{-m_i}$, the definition of left quantisation
gives
\[
 \Op_i(b_u)J_i^{-m_i}
 =\Op_i\bigl(b_u\langle\xi_i\rangle^{-m_i}\bigr)
 =\Op_i(a_u).
\]
It follows from \eqref{eq:canonical-quantization} that
\[
 \mathcal Q_i(u)=B_i(u)J_i^{-m_i}M_{\beta_i}
 \qquad\text{on }\mathscr S(\R^{d_i}).
\]

Put $r_i(\xi_i)=\chi_i(\xi_i)\langle\xi_i\rangle^{m_i}|\xi_i|^{-m_i}$,
extended by zero near $\xi_i=0$. For $|\xi_i|$ bounded away from zero,
\[
 \begin{aligned}
 |\partial_{\xi_i}^{\delta}r_i(\xi_i)|
 &\leq C_\delta\langle\xi_i\rangle^{-|\delta|},\\
 \left|\partial_{\xi_i}^{\delta}\left(\frac{\xi_i}{|\xi_i|}\right)\right|
 &\leq C_\delta|\xi_i|^{-|\delta|}.
 \end{aligned}
\]
Since $b_u(x_i,\xi_i)=r_i(\xi_i)u(x_i,\frac{\xi_i}{|\xi_i|})$,
the product rule and the chain rule give
\[
 \begin{aligned}
 \bigl|\partial_{x_i}^{\gamma}\partial_{\xi_i}^{\delta}
        b_u(x_i,\xi_i)\bigr|
 &\leq C_{\gamma,\delta}\langle\xi_i\rangle^{-|\delta|}
       \sum_{k=0}^{|\delta|}
       \sup_{\omega_i\in\Sph^{d_i-1}}
       |\nabla_{\omega_i}^k\partial_{x_i}^{\gamma}u(x_i,\omega_i)|\\
 &\leq C'_{\gamma,\delta}\langle\xi_i\rangle^{-|\delta|}
       \norm{u}_{C^{|\gamma|+|\delta|}(Z_i)}.
 \end{aligned}
\]
The constants are independent of $u$.

Using the Calder\'on--Vaillancourt estimate
\cite[Corollary, p.~377]{CV71}, there is an integer
$L_i$ such that
\[
 \norm{B_i(u)}_{\mathcal B(H_i)}
 \leq C\norm{\alpha_i}_\infty
   \sum_{|\gamma|,|\delta|\leq L_i}
   \sup_{x_i,\xi_i}
   |\partial_{x_i}^{\gamma}\partial_{\xi_i}^{\delta}b_u(x_i,\xi_i)|
 \leq C_i'\norm{u}_{C^{2L_i}(Z_i)}.
\]
With $N_i=2L_i$, this is
\begin{equation}\label{eq:Bi-bound}
 \norm{B_i(u)}_{\mathcal B(H_i)}
 \leq C_i'\norm{u}_{C^{N_i}(Z_i)}.
\end{equation}

By \Cref{cor:one-parameter-supported},
$J_i^{-m_i}M_{\beta_i}\in\mathcal L_{p,\infty}$. Together with \eqref{eq:Bi-bound}, we obtain
\[
 \norm{\mathcal Q_i(u)}_{p,\infty}
 \leq C_i'\norm{u}_{C^{N_i}(Z_i)}
       \norm{J_i^{-m_i}M_{\beta_i}}_{p,\infty}.
\]
The last factor is independent of $u$, which proves the estimate.
\end{proof}

\section{Logarithmic Weyl's law for classical bi-parameter \texorpdfstring{$\Psi$DOs}{PsiDOs} with compactly supported kernels}\label{sec:product-theorem}

In this section we prove the logarithmic Weyl's law for classical
bi-parameter operators with compactly supported kernels. We start with
finite sums of tensor products and then approximate the joint principal
symbol by such sums.

\subsection{Asymptotic orthogonality and finite sums of tensor products}

We first show that lowering the order in either frequency variable
gives an operator in $\mathcal L_{p,\infty}$ under a one-sided
compact support condition.

\begin{lemma}\label{lem:lower-order}
Let $R$ be compactly supported from the right or from the left.  If either
\[
 R\in\Psi^{-m_1-\delta,-m_2}(X)
 \quad\text{or}\quad
 R\in\Psi^{-m_1,-m_2-\delta}(X)
\]
for some $\delta>0$, then
\begin{equation}\label{eq:lower-order-inclusions}
 R\in\mathcal L_{p,\infty}\subset\idealzero{g_p}.
\end{equation}
\end{lemma}

\begin{proof}
We first assume that $R$ is compactly supported from the right and has order
$(-m_1-\delta,-m_2)$.  Take a product cutoff
$\varphi=\varphi_1\otimes\varphi_2$ such that
$R=RM_\varphi$.  On
$\mathscr S(X)$ define
\[
 P=R\bigl(J_1^{m_1+\delta}\otimes J_2^{m_2}\bigr).
\]
Then we have
\[
 \sigma(P)(x,\xi)
 =\sigma(R)(x,\xi)\langle\xi_1\rangle^{m_1+\delta}
                    \langle\xi_2\rangle^{m_2}\in S^{0,0}.
\]
The Calder\'on--Vaillancourt theorem
\cite[Theorem, p.~374]{CV71} gives
$P\in\mathcal B(H)$. On $\mathscr S(X)$,
\[
 P(J_1^{-(m_1+\delta)}\otimes J_2^{-m_2})M_\varphi
 =RM_\varphi=R,
\]
and hence
\begin{equation}\label{eq:lower-factorization}
 R=P\Bigl(\bigl(J_1^{-(m_1+\delta)}M_{\varphi_1}\bigr)\otimes\bigl(J_2^{-m_2}M_{\varphi_2}\bigr)\Bigr).
\end{equation}
Put $q=\frac{d_1}{m_1+\delta}<p$. By \Cref{cor:one-parameter-supported},
\[
 J_1^{-(m_1+\delta)}M_{\varphi_1}\in\mathcal L_{q,\infty}.
\]
Since $q<p$,
\[
 \sum_{j\geq0}
 \mu\bigl(j,J_1^{-(m_1+\delta)}M_{\varphi_1}\bigr)^p
 \leq C^p\sum_{j\geq0}(j+1)^{-\frac{p}{q}}<\infty,
\]
so the first tensor factor in \eqref{eq:lower-factorization} belongs to
$\mathcal L_p$.  The second tensor factor belongs to $\mathcal L_{p,\infty}$ by
the same corollary.  Thus \Cref{lem:tensor-strong-weak} gives
\[
 \bigl(J_1^{-(m_1+\delta)}M_{\varphi_1}\bigr)
 \otimes\bigl(J_2^{-m_2}M_{\varphi_2}\bigr)
 \in\mathcal L_{p,\infty}.
\]
Therefore
\[
 \norm R_{p,\infty}
 \leq\norm P_{\mathcal B(H)}
      \norm{J_1^{-(m_1+\delta)}M_{\varphi_1}}_p
      \norm{J_2^{-m_2}M_{\varphi_2}}_{p,\infty}<\infty.
\]

The right-supported case $R\in\Psi^{-m_1,-m_2-\delta}(X)$
follows by interchanging the two factors.
If $R=M_\varphi R$ with $\varphi$ real, then
by \Cref{lem:adjoint-rules},
\[
 \begin{gathered}
 R^*=R^*M_\varphi,\\
 R^*\in\Psi^{-m_1-\delta,-m_2}(X)
 \quad\text{or}\quad R^*\in\Psi^{-m_1,-m_2-\delta}(X).
 \end{gathered}
\]
The cases proved above apply
to $R^*$, and $\mu(j,R)=\mu(j,R^*)$.
Finally, for $R\in\mathcal L_{p,\infty}$,
\[
 \frac{\mu(j,R)}{g_p(j)}
 \leq \norm R_{p,\infty}\bigl(\log(j+2)\bigr)^{-\frac{1}{p}}
 \longrightarrow0.
\]
This gives the inclusion $\mathcal L_{p,\infty}\subset\idealzero{g_p}$
in \eqref{eq:lower-order-inclusions}.
\end{proof}

We next approximate continuous compactly supported functions on
$Z_2=\R^{d_2}\times\Sph^{d_2-1}$ in $L_p(Z_2)$ by finite
linear combinations of smooth functions with pairwise disjoint
supports.

\begin{lemma}
\label{lem:partition}
Let $h_1,\ldots,h_N\in C_c(Z_2)$, and let $K\Subset Z_2$ contain their
supports.  For every integer $r\geq1$, there are finitely many pairwise disjoint
open sets $E_{k,r}\Subset Z_2$ of positive finite measure and functions
\[
 0\leq\psi_{k,r}\leq1,
 \qquad \psi_{k,r}\in C_c^\infty(E_{k,r}),
\]
such that, with
\[
 a_{k,r}(h)=\frac{1}{|E_{k,r}|}\int_{E_{k,r}}h(z)\dd z,
 \qquad
 \mathcal E_rh=\sum_k a_{k,r}(h)\psi_{k,r},
\]
one has
\[
 \norm{\mathcal E_rh_j-h_j}_{L_p(Z_2)}\longrightarrow0,
 \qquad j=1,\ldots,N.
\]
Moreover, the supports of the $\psi_{k,r}$ have pairwise disjoint
closures.
\end{lemma}

\begin{proof}

Take a relatively compact neighbourhood $U$ of $K$ with smooth
boundary. A sufficiently fine smooth triangulation of $\overline U$
has top-dimensional simplex interiors $\Omega_{k,r}$ satisfying
\[
 \Omega_{k,r}\cap\Omega_{l,r}=\varnothing\ (k\ne l),
 \qquad \operatorname{diam}\Omega_{k,r}\leq\frac1r,
 \qquad \Bigg|U\setminus\bigcup_k\Omega_{k,r}\Bigg|=0.
\]
For $d_2=1$, take intervals in each of the two components of $Z_2$.
For $\varepsilon>0$, put
\[
 E_{k,r}(\varepsilon)
 =\{z\in\Omega_{k,r}:\dist(z,Z_2\setminus\Omega_{k,r})>\varepsilon\}.
\]
Since $E_{k,r}(\varepsilon)\uparrow\Omega_{k,r}$ as
$\varepsilon\downarrow0$, we may choose $\varepsilon_r>0$ with
\[
 E_{k,r}=E_{k,r}(\varepsilon_r),\qquad
 \sum_k|\Omega_{k,r}\setminus E_{k,r}|\leq\frac1r.
\]
Discard the empty sets. By inner regularity, take compact sets
$F_{k,r}\subset E_{k,r}$ such that
\[
 \sum_k|E_{k,r}\setminus F_{k,r}|\leq\frac1r,
 \qquad \Bigg|U\setminus\bigcup_kF_{k,r}\Bigg|\leq\frac2r.
\]
Choose $\psi_{k,r}\in C_c^\infty(E_{k,r})$ with
$0\leq\psi_{k,r}\leq1$ and $\psi_{k,r}=1$ on $F_{k,r}$.
Then
\[
 \supp\psi_{k,r}\cap\supp\psi_{l,r}=\varnothing\qquad(k\ne l).
\]

Put
\[
 \varrho(\delta)
 =\max_{1\leq j\leq N}\sup_{\substack{z,w\in\overline U\\
                                  \dist(z,w)\leq\delta}}
                  |h_j(z)-h_j(w)|,
 \qquad M=\max_j\norm{h_j}_\infty.
\]
For $z\in F_{k,r}$, we have
\[
 |h_j(z)-a_{k,r}(h_j)|
 \leq\frac1{|E_{k,r}|}\int_{E_{k,r}}|h_j(z)-h_j(w)|\,dw
 \leq\varrho\left(\frac1r\right).
\]
On the remaining set,
$|\mathcal E_rh_j-h_j|\leq2M$.
Since $|U\setminus\bigcup_kF_{k,r}|\leq\frac{2}{r}$,
\[
 \norm{\mathcal E_rh_j-h_j}_{L_p(Z_2)}^p
 \leq |U|\,\varrho\!\left(\frac{1}{r}\right)^p+(2M)^p\frac{2}{r}.
\]
This tends to zero for every $p>0$.
\end{proof}

The next two lemmas give the singular value asymptotics for finite
direct sums and for sums of asymptotically orthogonal operators.

\begin{lemma}\label{lem:direct-sum}
For $0<q<\infty$, put
\[
 g_q(t)=\left(\frac{\log(t+2)}{t+1}\right)^{\frac{1}{q}},
 \qquad t\geq0.
\]
Let $A_1,\ldots,A_N\in\ideal{g_q}$ and suppose
\[
 \lim_{j\to\infty}g_q(j)^{-1}\mu(j,A_r)=d_r,
 \qquad r=1,\ldots,N.
\]
Then
\[
 \lim_{j\to\infty}g_q(j)^{-1}
 \mu\bigl(j,\operatorname{diag}(A_1,\ldots,A_N)\bigr)
 =\biggl(\sum_{r=1}^N d_r^q\biggr)^{\frac{1}{q}}.
\]
\end{lemma}

\begin{proof}

Put $D=\operatorname{diag}(A_1,\ldots,A_N)$. We have
\[
 \nu_D(s)=\sum_{r=1}^N\nu_{A_r}(s),\qquad s>0.
\]
For each $c>0$ and each $r$, we shall show that
\begin{equation}\label{eq:block-counting-scaling}
 \frac{\nu_{A_r}(c g_q(j))}{j+1}
 \longrightarrow \left(\frac{d_r}{c}\right)^q .
\end{equation}

For $\lambda>0$, set $k_j=\floor{\lambda(j+1)}$. Then
\[
 \frac{\mu(k_j,A_r)}{c g_q(j)}
 =\frac{\mu(k_j,A_r)}{g_q(k_j)}
   \frac{g_q(k_j)}{c g_q(j)}
 \longrightarrow\frac{d_r}{c}\lambda^{-\frac1q}.
\]
If $d_r>0$, choose
$0<\lambda_-<(\frac{d_r}{c})^q<\lambda_+$. For all sufficiently
large $j$, \eqref{eq:generalised-inverse} gives
\[
 \begin{aligned}
 \mu(\floor{\lambda_-(j+1)},A_r)>c g_q(j)
 &\ \Longrightarrow\ \nu_{A_r}(c g_q(j))>
                      \floor{\lambda_-(j+1)},\\
 \mu(\floor{\lambda_+(j+1)},A_r)\leq c g_q(j)
 &\ \Longrightarrow\ \nu_{A_r}(c g_q(j))\leq
                      \floor{\lambda_+(j+1)}.
 \end{aligned}
\]
Consequently,
\[
 \lambda_-\leq\liminf_{j\to\infty}\frac{\nu_{A_r}(c g_q(j))}{j+1}
 \leq\limsup_{j\to\infty}\frac{\nu_{A_r}(c g_q(j))}{j+1}
 \leq\lambda_+.
\]
Letting $\lambda_-\uparrow(\frac{d_r}{c})^q$ and
$\lambda_+\downarrow(\frac{d_r}{c})^q$ proves
\eqref{eq:block-counting-scaling}. If $d_r=0$, the upper comparison
holds for every $\lambda_+>0$, so the limit is zero.

Put $d=(\sum_r d_r^q)^{\frac1q}$. If $d=0$, then, for every
$c>0$,
\[
 \frac{\nu_D(c g_q(j))}{j+1}\longrightarrow0,
 \qquad
 \mu(j,D)\leq c g_q(j)\quad\text{for all sufficiently large }j.
\]
Letting $c\downarrow0$ proves the assertion. Suppose now that $d>0$,
and fix $0<\varepsilon<1$. Summing
\eqref{eq:block-counting-scaling} over the blocks gives, for either sign,
\[
 \frac{\nu_{\operatorname{diag}(A_1,\ldots,A_N)}
 \bigl((1\pm\varepsilon)d\,g_q(j)\bigr)}{j+1}
 \longrightarrow (1\pm\varepsilon)^{-q}.
\]
Clearly, the limit is less than one for the plus sign and greater than one for the
minus sign. By \eqref{eq:generalised-inverse}, for large $j$,
\[
 (1-\varepsilon)d\,g_q(j)
 <\mu\bigl(j,\operatorname{diag}(A_1,\ldots,A_N)\bigr)
 \leq(1+\varepsilon)d\,g_q(j).
\]
Letting $\varepsilon\downarrow0$ completes the proof.
\end{proof}

\begin{lemma}\label{lem:asym-orth}
Let $W_1,\ldots,W_N\in\ideal{g_p}$ act on a common Hilbert space.  Assume
that, for $r\neq s$,
\[
 W_r^*W_s,\ W_rW_s^*\in\idealzero{g_{\frac{p}{2}}},
\]
and that
\[
 \lim_{j\to\infty}g_p(j)^{-1}\mu(j,W_r)=c_r.
\]
Then
\[
 \lim_{j\to\infty}g_p(j)^{-1}
 \mu\biggl(j,\sum_{r=1}^N W_r\biggr)
 =\biggl(\sum_{r=1}^N c_r^p\biggr)^{\frac{1}{p}}.
\]
\end{lemma}

\begin{proof}
Define the column operator
\[
 \mathcal Wu=(W_1u,\ldots,W_Nu).
\]
Then
\[
 \mathcal W^*\mathcal W=\sum_rW_r^*W_r,
 \qquad
 \mathcal W\mathcal W^*=(W_rW_s^*)_{r,s=1}^N.
\]
For every $r$,
\[
 \mu(j,W_r^*W_r)=\mu(j,W_rW_r^*)=\mu(j,W_r)^2
 =O(g_p(j)^2)=O(g_{\frac{p}{2}}(j)),
\]
and hence
\[
 D:=\operatorname{diag}(W_1W_1^*,\ldots,W_NW_N^*)
 \in\ideal{g_{\frac p2}}.
\]
Let $I_r$ denote the inclusion into the $r$-th coordinate of the
orthogonal direct sum. Then
\[
 \mathcal W\mathcal W^*-D
 =\sum_{r\ne s} I_rW_rW_s^*I_s^*
 \in\idealzero{g_{\frac p2}},
\]
because
\[
 \mu(j,I_rW_rW_s^*I_s^*)\leq\mu(j,W_rW_s^*)=o(g_{\frac p2}(j)).
\]
The nonzero eigenvalues of $\mathcal W^*\mathcal W$ and
$\mathcal W\mathcal W^*$ coincide, with multiplicities. Thus
\Cref{cor:zero-perturbation,lem:direct-sum} give
\begin{equation}\label{eq:sum-2p}
 \lim_{j\to\infty}g_{\frac{p}{2}}(j)^{-1}
 \mu\Bigl(j,\sum_rW_r^*W_r\Bigr)
 =\Bigl(\sum_r c_r^p\Bigr)^{\frac{2}{p}}.
\end{equation}

On the other hand,
\[
 \Bigl\lvert\sum_rW_r\Bigr\rvert^2
 =\sum_rW_r^*W_r+\sum_{r\neq s}W_r^*W_s.
\]
The second sum belongs to $\idealzero{g_{\frac{p}{2}}}$.  Combining \Cref{cor:zero-perturbation} with \eqref{eq:sum-2p}, we obtain
\[
 \lim_{j\to\infty}\frac{\mu(j,\sum_rW_r)}{g_p(j)}
 =\Bigg(\lim_{j\to\infty}
   \frac{\mu(j,|\sum_rW_r|^2)}{g_{\frac p2}(j)}\Bigg)^{\frac12}
 =\Big(\sum_r c_r^p\Big)^{\frac1p}.
\]
This completes the proof.
\end{proof}

We can now prove Weyl's law for finite sums of tensor products.

\begin{theorem}\label{thm:algebraic}
For $1\leq j\leq N$, let
\[
 P_j\in\Psi_{\mathrm{cl}}^{-m_1}(\R^{d_1}),\qquad
 Q_j\in\Psi_{\mathrm{cl}}^{-m_2}(\R^{d_2})
\]
have compactly supported distribution kernels, and put
\[
 T=\sum_{j=1}^N P_j\otimes Q_j.
\]
Then
\[
 \lim_{l\to\infty}g_p(l)^{-1}\mu(l,T)
 =(2\pi)^{-\frac{d_1+d_2}{p}}(d_1d_2)^{-\frac{1}{p}}
 \norm{\sigma(T)_{-m_1,-m_2}}_{L_p(Z_1\times Z_2)}.
\]
\end{theorem}

\begin{proof}
The symbols $\sigma(Q_j)_{-m_2}$ have compact support on $Z_2$
because the kernels of the $Q_j$ are compactly supported. Choose a
relatively compact neighbourhood $U_2$ of their supports with smooth
boundary. In \eqref{eq:quantization-cutoffs}, take $K_2$ to contain
the spatial projection of $\overline U_2$, and fix the corresponding
cutoffs for $\mathcal Q_2$. Put
\[
 T^{\mathrm{can}}
 =\sum_{j=1}^N P_j\otimes\mathcal Q_2\bigl(\sigma(Q_j)_{-m_2}\bigr).
\]
By \eqref{eq:canonical-principal-symbol}, each difference
$Q_j-\mathcal Q_2(\sigma(Q_j)_{-m_2})$ has order at most $-m_2-1$
and a compactly supported kernel. By \Cref{thm:one-parameter},
its singular values are $O((l+1)^{-\frac{m_2+1}{d_2}})$, so it
belongs to $(\mathcal L_{p,\infty})_0$. Since
$P_j\in\mathcal L_{p,\infty}$, \Cref{lem:tensor-zero} gives
\begin{equation}\label{eq:canonical-reduction-zero}
 T-T^{\mathrm{can}}
 =\sum_{j=1}^N P_j\otimes
     \bigl(Q_j-\mathcal Q_2(\sigma(Q_j)_{-m_2})\bigr)
 \in\idealzero{g_p}.
\end{equation}

Apply \Cref{lem:partition} to the symbols $\sigma(Q_j)_{-m_2}$,
using $U_2$ as the neighbourhood in its proof, and put
\[
 h_{j,r}=\mathcal E_r\bigl(\sigma(Q_j)_{-m_2}\bigr).
\]
With the cutoffs fixed above, set
\[
 U_{k,r}=\sum_{j=1}^N a_{k,r}(\sigma(Q_j)_{-m_2})P_j,\qquad
 V_{k,r}=\mathcal Q_2(\psi_{k,r}),\qquad
 T_r=\sum_k U_{k,r}\otimes V_{k,r}.
\]
By linearity of $\mathcal Q_2$,
\begin{equation}\label{eq:Tr-canonical-identity}
 T_r=\sum_{j=1}^N P_j\otimes\mathcal Q_2(h_{j,r}).
\end{equation}
It follows that
\[
 \sigma(T_r)_{-m_1,-m_2}-\sigma(T)_{-m_1,-m_2}
 =\sum_{j=1}^N \sigma(P_j)_{-m_1}\otimes
       \bigl(h_{j,r}-\sigma(Q_j)_{-m_2}\bigr).
\]
Each summand tends to zero in $L_p(Z_1\times Z_2)$ by
\Cref{lem:partition}. Since the sum is finite,
\begin{equation}\label{eq:Tr-symbol-convergence}
 \sigma(T_r)_{-m_1,-m_2}\longrightarrow
 \sigma(T)_{-m_1,-m_2}\quad\text{in }L_p(Z_1\times Z_2).
\end{equation}
Set $W_{k,r}=U_{k,r}\otimes V_{k,r}$. By
\Cref{thm:one-parameter,thm:tensor-weyl} and
\eqref{eq:canonical-principal-symbol},
\[
 \lim_{l\to\infty}g_p(l)^{-1}\mu(l,W_{k,r})
 =(2\pi)^{-\frac{d_1+d_2}{p}}(d_1d_2)^{-\frac{1}{p}}
 \norm{\sigma(U_{k,r})_{-m_1}}_{L_p(Z_1)}
 \norm{\psi_{k,r}}_{L_p(Z_2)} .
\]
For $k\ne l$, we have $\psi_{k,r}\psi_{l,r}=0$. Hence
\Cref{lem:one-disjoint} gives
\[
 V_{k,r}^*V_{l,r},\ V_{k,r}V_{l,r}^*
 \in(\mathcal L_{\frac p2,\infty})_0.
\]
By \Cref{lem:weak-holder},
\[
 \max\bigl\{\norm{U_{k,r}^*U_{l,r}}_{\frac p2,\infty},
             \norm{U_{k,r}U_{l,r}^*}_{\frac p2,\infty}\bigr\}
 \leq2^{\frac2p}\norm{U_{k,r}}_{p,\infty}
                       \norm{U_{l,r}}_{p,\infty}.
\]
We also have
\[
 W_{k,r}^*W_{l,r}=(U_{k,r}^*U_{l,r})\otimes(V_{k,r}^*V_{l,r}).
\]
Similarly,
\[
 W_{k,r}W_{l,r}^*=(U_{k,r}U_{l,r}^*)\otimes(V_{k,r}V_{l,r}^*).
\]
By \Cref{lem:tensor-zero} at exponent $\frac{p}{2}$,
\[
 W_{k,r}^*W_{l,r},\ W_{k,r}W_{l,r}^*
 \in\idealzero{g_{\frac{p}{2}}}.
\]
Since the $\psi_{k,r}$ have pairwise disjoint supports and
$\sigma(T_r)_{-m_1,-m_2}
=\sum_k\sigma(U_{k,r})_{-m_1}\otimes\psi_{k,r}$, we have
\[
 \norm{\sigma(T_r)_{-m_1,-m_2}}_{L_p(Z_1\times Z_2)}^p
 =\sum_k \norm{\sigma(U_{k,r})_{-m_1}}_{L_p(Z_1)}^p
         \norm{\psi_{k,r}}_{L_p(Z_2)}^p .
\]
By \Cref{lem:asym-orth},
\begin{equation}\label{eq:Tr-limit}
 \lim_{l\to\infty}g_p(l)^{-1}\mu(l,T_r)
 =(2\pi)^{-\frac{d_1+d_2}{p}}(d_1d_2)^{-\frac{1}{p}}
 \norm{\sigma(T_r)_{-m_1,-m_2}}_{L_p(Z_1\times Z_2)}.
\end{equation}

By \Cref{thm:one-parameter} and \eqref{eq:canonical-principal-symbol},
\[
 \begin{aligned}
 q_{h_p}\bigl(\mathcal Q_2(h_{j,r}-\sigma(Q_j)_{-m_2})\bigr)
 &=d_2^{-\frac{1}{p}}(2\pi)^{-\frac{d_2}{p}}
     \norm{h_{j,r}-\sigma(Q_j)_{-m_2}}_{L_p(Z_2)}
 \longrightarrow0 .
 \end{aligned}
\]
Since $T_r,T^{\mathrm{can}}\in\ideal{g_p}$ by
\Cref{lem:tensor-upper}, we may use \eqref{eq:Tr-canonical-identity},
\Cref{lem:tensor-tail-map} and \eqref{eq:q-quasi-triangle} to obtain
\[
 q_{g_p}(T_r-T^{\mathrm{can}})
 \leq C_{p,N}\sum_{j=1}^N\norm{P_j}_{p,\infty}
 q_{h_p}\bigl(\mathcal Q_2(h_{j,r}-\sigma(Q_j)_{-m_2})\bigr)
 \longrightarrow0 .
\]
By \Cref{thm:tail-stability}, \eqref{eq:Tr-limit} and
\eqref{eq:Tr-symbol-convergence}, the limit for $T^{\mathrm{can}}$
is the asserted coefficient. The same limit holds for $T$ by
\eqref{eq:canonical-reduction-zero} and \Cref{cor:zero-perturbation}.
\end{proof}

\subsection{Approximation of joint principal symbols}

We first show that operators with zero joint principal symbol belong
to $\idealzero{g_p}$. We then approximate the joint principal
symbol by finite sums of tensor products.

\begin{lemma}
\label{lem:zero-joint-classical}
Let $R\in\Psi_{\mathrm{cl}}^{-m_1,-m_2}(X)$ have a compactly supported
distribution kernel.  If its joint principal symbol is zero, then
$R\in\idealzero{g_p}$.
\end{lemma}

\begin{proof}
Let $\chi_i$ be the frequency cutoffs fixed before
\Cref{def:principal-triple}.
Since $\sigma(R)_{-m_1,-m_2}=0$,
\Cref{def:principal-triple} gives
\[
 \chi_1\sigma(R)_{-m_1,\bullet}\in S^{-m_1,-m_2-1},
 \qquad
 \chi_2\sigma(R)_{\bullet,-m_2}\in S^{-m_1-1,-m_2}.
\]
By \eqref{eq:first-layer},
\[
 \sigma(R)-\chi_1\sigma(R)_{-m_1,\bullet}
          -\chi_2\sigma(R)_{\bullet,-m_2}
 \in S^{-m_1-1,-m_2-1}.
\]
Thus $\sigma(R)=r^{(1)}+r^{(2)}$, where
$r^{(1)}\in S^{-m_1-1,-m_2}$ and $r^{(2)}\in S^{-m_1,-m_2-1}$.
Fix a product cutoff $\varphi$ with $R=RM_\varphi$.  Then
\[
 R=\Op(r^{(1)})M_\varphi+\Op(r^{(2)})M_\varphi.
\]

Let $\psi\in C_c^\infty(X)$ be a product cutoff equal to one near
$\supp\varphi$, and put $S_\ell=\Op(r^{(\ell)})M_\varphi$,
$\ell=1,2$. Then
\[
 S_\ell M_\psi
 =\Op(r^{(\ell)})M_{\varphi\psi}
 =\Op(r^{(\ell)})M_\varphi=S_\ell.
\]
By \Cref{lem:calculus-rules,lem:lower-order},
\[
 \begin{aligned}
 S_1&\in\Psi^{-m_1-1,-m_2}(X)\cap\mathcal L_{p,\infty},\\
 S_2&\in\Psi^{-m_1,-m_2-1}(X)\cap\mathcal L_{p,\infty}.
 \end{aligned}
\]
Consequently,
\[
 R=S_1+S_2\in\mathcal L_{p,\infty}
 \subset\idealzero{g_p}.
\]
\end{proof}

To pass from finite separated sums to a general smooth symbol, we need
an expansion whose quantisation converges in $\mathcal L_{g_p}$.
The summability estimate below holds for every positive exponent.

\begin{lemma}\label{lem:rapid-expansion}
Let $K_i\Subset\R^{d_i}$ and let
$b\in C_c^\infty(Z_1\times Z_2)$ have spatial support in
$K_1\times K_2$.  There are $u_k\in C_c^\infty(Z_1)$ and
$v_k\in C_c^\infty(Z_2)$, all with spatial supports in fixed compact
sets, such that
\begin{equation}\label{eq:rapid-expansion}
 b=\sum_{k=0}^\infty u_k\otimes v_k
 \quad\text{in }C_c^\infty(Z_1\times Z_2).
\end{equation}
For every integer $N\geq0$ and every $\rho>0$,
\begin{equation}\label{eq:rapid-summability}
 \sum_{k=0}^\infty
 \bigl(\norm{u_k}_{C^N(Z_1)}
       \norm{v_k}_{C^N(Z_2)}\bigr)^\rho<\infty.
\end{equation}
\end{lemma}

\begin{proof}
Put $L_i=K_i\times\Sph^{d_i-1}$. For a compact subset $L$ of a
smooth manifold $Y$, write
$\mathcal D_L(Y)=\{u\in C^\infty(Y):\supp u\subset L\}$.
The spaces $E_i=\mathcal D_{L_i}(Z_i)$ are nuclear Fr\'echet spaces,
and
\[
 E_1\widehat\otimes_\pi E_2
 \cong \mathcal D_{L_1\times L_2}(Z_1\times Z_2)
\]
under $e\otimes f\mapsto e(z_1)f(z_2)$. This is
\cite[Theorem~51.6, formula~(51.5)]{T67} in local coordinates,
with a finite partition of unity on each sphere.

By \cite[p.~109]{G52},
we may write $b=\sum_{k\geq0}\lambda_k e_k\otimes f_k$
in this tensor product, where $(e_k)$ and $(f_k)$ are bounded
in $E_1$ and $E_2$, respectively, and $(\lambda_k)$ is rapidly
decreasing. Set $u_k=\lambda_k e_k$ and $v_k=f_k$.
The series converges in $\mathcal D_{L_1\times L_2}(Z_1\times Z_2)$,
which gives \eqref{eq:rapid-expansion}. For each $N\geq0$, we have
$C_N:=\sup_k\norm{e_k}_{C^N(Z_1)}\norm{f_k}_{C^N(Z_2)}<\infty$.
Hence, for every $\rho>0$,
\[
 \sum_{k\geq0}
 \bigl(\norm{u_k}_{C^N(Z_1)}\norm{v_k}_{C^N(Z_2)}\bigr)^\rho
 \leq C_N^\rho\sum_{k\geq0}|\lambda_k|^\rho<\infty.
\]
\end{proof}

For $b\in C_c^\infty(Z_1\times Z_2)$, fix cutoffs as in
\eqref{eq:quantization-cutoffs} that equal one near its spatial support.
Define the canonical quantisation of the
joint principal symbol by
\begin{equation}\label{eq:joint-canonical-quantization}
 \mathcal Q(b)
 :=M_{\alpha_1\otimes\alpha_2}\Op\Biggl(
 \chi_1(\xi_1)\chi_2(\xi_2)
 \abs{\xi_1}^{-m_1}\abs{\xi_2}^{-m_2}
 \cdot b\biggl(x,
 \frac{\xi_1}{\abs{\xi_1}},
 \frac{\xi_2}{\abs{\xi_2}}\biggr)\Biggr)
 M_{\beta_1\otimes\beta_2}.
\end{equation}

Write $a_b$ for the symbol inside $\Op$ in
\eqref{eq:joint-canonical-quantization}, with $a_b=0$ when
$\xi_1=0$ or $\xi_2=0$. Since each $\chi_i$ vanishes near zero,
$a_b$ is smooth and belongs to $S_{\mathrm{cl}}^{-m_1,-m_2}$.
Moreover,
$$ \supp K_{\mathcal Q(b)}
 \subset
 (\supp\alpha_1\times\supp\alpha_2)
 \times(\supp\beta_1\times\supp\beta_2),$$
$$
 \sigma(\mathcal Q(b))_{-m_1,-m_2}
 =(\alpha_1\beta_1\otimes\alpha_2\beta_2)b=b.
$$

\begin{proposition}
\label{prop:classical-completion}
For every $b\in C_c^\infty(Z_1\times Z_2)$,
$\mathcal Q(b)\in\ideal{g_p}$ and
\[
 \lim_{j\to\infty}g_p(j)^{-1}\mu(j,\mathcal Q(b))
 =(2\pi)^{-\frac{d_1+d_2}{p}}(d_1d_2)^{-\frac{1}{p}}\norm b_{L_p(Z_1\times Z_2)}.
\]
\end{proposition}

\begin{proof}
By the construction in \Cref{lem:rapid-expansion}, the spatial
supports of all $u_k$ and $v_k$ lie in fixed compact sets
where $\alpha_i=\beta_i=1$.

Let $b_N=\sum_{k=0}^Nu_k\otimes v_k$. For each $k$,
\[
 a_{u_k\otimes v_k}=a_{u_k}\otimes a_{v_k},
 \qquad
 \Op(a_{u_k}\otimes a_{v_k})
 =\Op_1(a_{u_k})\otimes\Op_2(a_{v_k}).
\]
Multiplying by the product cutoffs in
\eqref{eq:joint-canonical-quantization}, we obtain
\[
 \mathcal Q(b_N)
 =\sum_{k=0}^N\mathcal Q_1(u_k)\otimes\mathcal Q_2(v_k).
\]
Thus \Cref{thm:algebraic} gives
\begin{equation}\label{eq:finite-model-limit}
 \lim_{j\to\infty}g_p(j)^{-1}\mu(j,\mathcal Q(b_N))
 =(2\pi)^{-\frac{d_1+d_2}{p}}(d_1d_2)^{-\frac{1}{p}}\norm{b_N}_{L_p}.
\end{equation}

The ideal $\mathcal L_{g_p}$ is complete. By the Aoki--Rolewicz
theorem \cite{A42,R57}, there are
$0<\rho\leq1$, constants $c_0,C_0>0$, and a quasi-norm
$\triplenorm{\cdot}_{g_p}$ such that
\[
 \begin{gathered}
 c_0\norm T_{g_p}\leq\triplenorm T_{g_p}\leq C_0\norm T_{g_p},\\
 \triplenorm{S+T}_{g_p}^{\rho}
 \leq\triplenorm S_{g_p}^{\rho}+\triplenorm T_{g_p}^{\rho}.
 \end{gathered}
\]
By \Cref{lem:tensor-upper,lem:quantization-estimate},
\begin{equation}\label{eq:model-term-bound}
 \norm{\mathcal Q_1(u_k)\otimes\mathcal Q_2(v_k)}_{g_p}
 \leq C
 \norm{u_k}_{C^{N_*}(Z_1)}\norm{v_k}_{C^{N_*}(Z_2)}
\end{equation}
where $N_*=\max\{N_1,N_2\}$ and $N_i$ are the integers
in \Cref{lem:quantization-estimate}. Equations
\eqref{eq:rapid-summability} and \eqref{eq:model-term-bound} give
\[
 \triplenorm{\mathcal Q(b_M)-\mathcal Q(b_N)}_{g_p}^{\rho}
 \leq C\sum_{k=N+1}^{M}\bigl(\norm{u_k}_{C^{N_*}(Z_1)}\norm{v_k}_{C^{N_*}(Z_2)}\bigr)^{\rho}.
\]
The right-hand side tends to zero uniformly for $M>N$, so completeness
gives $S\in\mathcal L_{g_p}$ with
$\norm{\mathcal Q(b_N)-S}_{g_p}\to0$.

For $\alpha=(\alpha_1,\alpha_2)$ and
$\beta=(\beta_1,\beta_2)$, the chain rule gives
\[
 \sup_{x,\xi}
 \prod_{i=1}^2\langle\xi_i\rangle^{m_i+|\alpha_i|}
 \bigl|\partial_x^\beta\partial_\xi^\alpha
        (a_{b_N}-a_b)(x,\xi)\bigr|
\leq C_{\alpha,\beta}
       \norm{b_N-b}_{C^{|\alpha|+|\beta|}(Z_1\times Z_2)}
 \longrightarrow0.
\]
The constants depend on the fixed frequency cutoffs, but not on $N$.
Since $S^{-m_1,-m_2}\subset S^{0,0}$, the Calder\'on--Vaillancourt
estimate \cite[Corollary, p.~377]{CV71} gives an
integer $K$ and a constant $C$ such that
\[
 \norm{\mathcal Q(b_N)-\mathcal Q(b)}_{\mathcal B(H)}
 \leq C\norm{b_N-b}_{C^K(Z_1\times Z_2)}\longrightarrow0.
\]
Since $\norm T_{\mathcal B(H)}\leq g_p(0)\norm T_{g_p}$,
\[
 \norm{S-\mathcal Q(b)}_{\mathcal B(H)}
 \leq g_p(0)\norm{S-\mathcal Q(b_N)}_{g_p}
       +C\norm{b_N-b}_{C^K(Z_1\times Z_2)}
 \longrightarrow0.
\]
Thus $S=\mathcal Q(b)$, and
\begin{equation}\label{eq:model-gp-convergence}
 \norm{\mathcal Q(b_N)-\mathcal Q(b)}_{g_p}\longrightarrow0.
\end{equation}

Choose a compact set $E\subset Z_1\times Z_2$ containing
$\supp b$ and $\supp b_N$ for every $N$, and put
$r=\min\{1,p\}$. Then
\[
 \norm{b_N-b}_{L_p}
 \leq |E|^{\frac{1}{p}}\norm{b_N-b}_\infty\longrightarrow0,
\]
and the triangle inequality for $p\geq1$, respectively
$|a+b|^p\leq|a|^p+|b|^p$ for $p<1$, gives
\[
 \bigl|\norm{b_N}_{L_p}^{r}-\norm b_{L_p}^{r}\bigr|
 \leq\norm{b_N-b}_{L_p}^{r}\longrightarrow0.
\]
Moreover,
\[
 q_{g_p}\bigl(\mathcal Q(b_N)-\mathcal Q(b)\bigr)
 \leq\norm{\mathcal Q(b_N)-\mathcal Q(b)}_{g_p}\longrightarrow0.
\]
Using \Cref{thm:tail-stability} and \eqref{eq:finite-model-limit}, we obtain
\[
\lim_{j\to\infty}\frac{\mu(j,\mathcal Q(b))}{g_p(j)}
 =\lim_{N\to\infty}(2\pi)^{-\frac{d_1+d_2}{p}}(d_1d_2)^{-\frac{1}{p}}\norm{b_N}_{L_p}
 =(2\pi)^{-\frac{d_1+d_2}{p}}(d_1d_2)^{-\frac{1}{p}}\norm b_{L_p}.
\]
\end{proof}

\begin{theorem}
\label{thm:product}
Let $T\in\Psi_{\mathrm{cl}}^{-m_1,-m_2}(X)$ have a
compactly supported distribution kernel, and let
$\sigma(T)_{-m_1,-m_2}$ be its joint classical principal symbol.  Then
$T\in\ideal{g_p}$ and
\[
 \lim_{j\to\infty}g_p(j)^{-1}\mu(j,T)
 =\frac{\norm{\sigma(T)_{-m_1,-m_2}}_{L_p(Z_1\times Z_2)}}
 {(2\pi)^{\frac{d_1+d_2}{p}}(d_1d_2)^{\frac{1}{p}}}.
\]
\end{theorem}

\begin{proof}

Put $b=\sigma(T)_{-m_1,-m_2}$, and choose a real
$\varphi\in C_c^\infty(X)$ such that $M_\varphi T=T$. Then
\[
 b=\sigma(M_\varphi T)_{-m_1,-m_2}=\varphi b,
 \qquad
 \supp b\subset\{\varphi=1\}\times
          \Sph^{d_1-1}\times\Sph^{d_2-1}.
\]
Choose the cutoffs in \eqref{eq:joint-canonical-quantization} equal
to one near the spatial support of $b$, and put
$R=T-\mathcal Q(b)$. We have
\[
 \begin{gathered}
 \supp K_R\subset\supp K_T\cup\supp K_{\mathcal Q(b)},\\
 \sigma(R)_{-m_1,-m_2}=b-b=0.
 \end{gathered}
\]
Thus $R$ has a compactly supported kernel, and
\Cref{lem:zero-joint-classical} gives $R\in\idealzero{g_p}$.
By \Cref{prop:classical-completion}, $\mathcal Q(b)\in\mathcal L_{g_p}$,
so $T=\mathcal Q(b)+R\in\mathcal L_{g_p}$. Now
\Cref{cor:zero-perturbation} gives
\[
 \lim_{j\to\infty}\frac{\mu(j,T)}{g_p(j)}
 =\lim_{j\to\infty}\frac{\mu(j,\mathcal Q(b))}{g_p(j)}
 =\frac{\norm b_{L_p(Z_1\times Z_2)}}
 {(2\pi)^{\frac{d_1+d_2}{p}}(d_1d_2)^{\frac{1}{p}}}.
\]
\end{proof}

\section{Logarithmic Weyl's law for \texorpdfstring{$AM_f$}{AMf} with rapidly decreasing \texorpdfstring{$f$}{f}}\label{sec:main-proof}

In this section we prove \Cref{thm:main} for continuous, rapidly
decreasing multipliers. We also deduce the Weyl law for bisingular
operators on products of closed manifolds.

\subsection{Proof of \texorpdfstring{\Cref{thm:main}}{Theorem \ref*{thm:main}}}

For $f\in C_c^\infty(X)$, a left cutoff changes $AM_f$ by
an operator in $\idealzero{g_p}$. A bound on unit cubes controls
the error from truncating a rapidly decreasing $f$.

\begin{lemma}\label{lem:left-tail}
Let $A\in\Psi^{-m_1,-m_2}(X)$ and
$f\in C_c^\infty(X)$.  There is a product cutoff
$\eta=\eta_1\otimes\eta_2$ equal to one near $\supp f$ such that
\[
 AM_f-M_\eta AM_f\in\idealzero{g_p}.
\]
\end{lemma}

\begin{proof}
Choose a real product cutoff $\eta\in C_c^\infty(X)$ equal
to one near $\supp f$. Since $\eta f=f$, we have
\[
 AM_f-M_\eta AM_f=[A,M_\eta]M_f.
\]
By \Cref{lem:calculus-rules}, with $N_1=N_2=1$ in the
composition expansion,
\[
 \sigma([A,M_\eta])
 =\sigma(AM_\eta)-\eta\sigma(A)
 \in S^{-m_1-1,-m_2}+S^{-m_1,-m_2-1}.
\]
Thus we may write
\[
 [A,M_\eta]=R_1+R_2,
 \qquad
 R_1\in\Psi^{-m_1-1,-m_2}(X),
 \qquad
 R_2\in\Psi^{-m_1,-m_2-1}(X).
\]
Put $T_i=R_iM_f$, $i=1,2$. By \Cref{lem:calculus-rules},
\[
 T_1\in\Psi^{-m_1-1,-m_2}(X),
 \qquad
 T_2\in\Psi^{-m_1,-m_2-1}(X).
\]
Moreover,
\[
 T_iM_\eta=R_iM_{f\eta}=R_iM_f=T_i,
 \qquad i=1,2.
\]
Hence both operators are compactly supported from the right.
By \Cref{lem:lower-order},
\[
 T_1,T_2\in\mathcal L_{p,\infty}
 \subset(\mathcal L_{g_p})_0.
\]
Since $AM_f-M_\eta AM_f=T_1+T_2$, the conclusion follows.
\end{proof}

\begin{lemma}\label{lem:uniform-localization}
Put  $Q_k=k+[0,1)^{d_1+d_2}$, $k\in\mathbb Z^{d_1+d_2}$.
There exists $0<\rho\leq\min\{1,p\}$ such that, for every
$A\in\Psi^{-m_1,-m_2}(X)$,
\[
 \norm{AM_h}_{g_p}
 \leq C_A
 \biggl(\sum_{k\in\mathbb Z^{d_1+d_2}}
 \norm{h}_{L_\infty(Q_k)}^\rho\biggr)^{\frac{1}{\rho}}
\]
whenever $h$ is bounded and measurable and the sum on the right is finite.
In particular, $AM_h$ is compact.
If $f$ is continuous and satisfies \eqref{eq:rapid-decay}, and if
$\phi\in C_c^\infty(X)$ satisfies $0\leq\phi\leq1$ and equals
one near the origin, then
\[
 \norm{AM_f-AM_{\phi\!\left(\frac{\cdot}{L}\right)f}}_{g_p}\longrightarrow0
 \qquad(L\to\infty).
\]
\end{lemma}

\begin{proof}

By the Aoki--Rolewicz theorem \cite{A42,R57}, there
are a quasi-norm $\triplenorm{\cdot}_{g_p}$, constants $c_0,C_0>0$
and $0<\rho_0\leq1$ such that
\[
 c_0\norm{T}_{g_p}\leq\triplenorm{T}_{g_p}
 \leq C_0\norm{T}_{g_p},\qquad
 \triplenorm{S+T}_{g_p}^{\rho_0}
 \leq\triplenorm{S}_{g_p}^{\rho_0}
      +\triplenorm{T}_{g_p}^{\rho_0}.
\]
Put $\rho=\min\{\rho_0,p\}$. Since $0<\frac{\rho}{\rho_0}\leq1$,
\[
 \triplenorm{S+T}_{g_p}^{\rho}
 \leq\bigl(\triplenorm{S}_{g_p}^{\rho_0}
          +\triplenorm{T}_{g_p}^{\rho_0}\bigr)^{\frac{\rho}{\rho_0}}
 \leq\triplenorm{S}_{g_p}^{\rho}
      +\triplenorm{T}_{g_p}^{\rho}.
\]

Recall that $J_i=(1-\Delta_i)^{\frac{1}{2}}$, $i=1,2$, and set
\[
 V=J_1^{-m_1}\otimes J_2^{-m_2},
 \qquad B=A(J_1^{m_1}\otimes J_2^{m_2})
 \quad\text{on }\mathscr S(X).
\]
Since $J_1^{m_1}\otimes J_2^{m_2}$ is a Fourier multiplier, the left symbol of $B$
is exactly
\[
 \sigma(B)(x,\xi_1,\xi_2)
 =\sigma(A)(x,\xi_1,\xi_2)
  \langle\xi_1\rangle^{m_1}\langle\xi_2\rangle^{m_2}.
\]
Thus $\sigma(B)\in S^{0,0}$. The Calder\'on--Vaillancourt estimate
\cite[Corollary, p.~377]{CV71} gives
\[
 \norm B_{\mathcal B(H)}
 \leq C\max_{|\alpha|,|\beta|\leq N_0}
       \sup_{x,\xi}
       \bigl|\partial_x^\beta\partial_\xi^\alpha\sigma(B)(x,\xi)\bigr|
 <\infty
\]
for some $N_0$ depending only on $d_1+d_2$. On $\mathscr S(X)$,
\[
 BV=\Op\bigl(\sigma(B)
       \langle\xi_1\rangle^{-m_1}\langle\xi_2\rangle^{-m_2}\bigr)=A.
\]
Since $V$ and $B$ are bounded, this identity gives the bounded
extension of $A$ to $H$.

Let $\varphi_i\in C_c^\infty(\R^{d_i})$ be equal to one on a
neighbourhood of $[0,1]^{d_i}$, and put
$\varphi=\varphi_1\otimes\varphi_2$.
By \Cref{cor:one-parameter-supported,lem:tensor-upper},
\[
 VM_\varphi
 =(J_1^{-m_1}M_{\varphi_1})
   \otimes(J_2^{-m_2}M_{\varphi_2})
 \in\mathcal L_{g_p}.
\]
For $k\in\mathbb Z^{d_1+d_2}$, write $\varphi_k(x)=\varphi(x-k)$ and
$(U_ku)(x)=u(x-k)$.  By translation invariance of $V$, we have
\[
 VM_{\varphi_k}=U_kVM_\varphi U_k^*,
 \qquad
 \norm{VM_{\varphi_k}}_{g_p}=\norm{VM_\varphi}_{g_p}.
\]
For $h_k=h\mathbf1_{Q_k}$, the identity
$M_{\varphi_k}M_{h_k}=M_{h_k}$ and the ideal inequality imply
\[
 \norm{AM_{h_k}}_{g_p}
 \leq\norm B_{\mathcal B(H)}\norm{VM_\varphi}_{g_p}
       \norm{h}_{L_\infty(Q_k)}.
\]

For every finite $F\subset\mathbb Z^{d_1+d_2}$, we have
\[
 \Bigl\lVert\sum_{k\in F}AM_{h_k}\Bigr\rVert_{g_p}^{\rho}
 \leq c_0^{-\rho}\sum_{k\in F}\triplenorm{AM_{h_k}}_{g_p}^{\rho}
 \leq C_A^{\rho}\sum_{k\in F}\norm h_{L_\infty(Q_k)}^{\rho},
 \qquad
 C_A=\frac{C_0}{c_0}\norm B\norm{VM_\varphi}_{g_p}.
\]
Put $F_N=\{k:|k|_\infty\leq N\}$ and
$S_N=\sum_{k\in F_N}AM_{h_k}$. For $M>N$,
\[
 \norm{S_M-S_N}_{g_p}^{\rho}
 \leq C_A^{\rho}\sum_{k\notin F_N}\norm h_{L_\infty(Q_k)}^{\rho}
 \longrightarrow0.
\]
Completeness gives $S_N\to S$ in $\mathcal L_{g_p}$ for some $S$.
On the other hand,
\[
 \begin{aligned}
 \norm{AM_h-S_N}_{\mathcal B(H)}
 &\leq\norm A_{\mathcal B(H)}
       \sup_{k\notin F_N}\norm h_{L_\infty(Q_k)}\longrightarrow0,\\
 \norm{S-S_N}_{\mathcal B(H)}
 &\leq g_p(0)\norm{S-S_N}_{g_p}\longrightarrow0.
 \end{aligned}
\]
Hence $S=AM_h$. For every $j$, operator-norm convergence gives
\[
 \frac{\mu(j,AM_h)}{g_p(j)}
 =\lim_{N\to\infty}\frac{\mu(j,S_N)}{g_p(j)}
 \leq C_A\biggl(\sum_k\norm h_{L_\infty(Q_k)}^\rho\biggr)^{\frac{1}{\rho}}.
\]
Taking the supremum over $j$ proves the estimate.

If $f$ satisfies \eqref{eq:rapid-decay}, then for any integer
$N$ with $N\rho>d_1+d_2$ we have
\[
 \norm f_{L_\infty(Q_k)}\leq C_N\langle k\rangle^{-N},
 \qquad
 \sum_k\norm f_{L_\infty(Q_k)}^\rho<\infty.
\]
Choose $r_0>0$ such that $\phi=1$ on $B(0,r_0)$, and put
$e_L=(1-\phi(\frac{\cdot}{L}))f$. If
$|k|+\sqrt{d_1+d_2}\leq r_0L$, then $e_L=0$ on $Q_k$.
Consequently,
\[
 \norm{AM_{e_L}}_{g_p}^{\rho}
 \leq C_A^{\rho}\sum_k\norm{e_L}_{L_\infty(Q_k)}^{\rho}
 \leq C\sum_{|k|>r_0L-\sqrt{d_1+d_2}}
              \langle k\rangle^{-N\rho}\longrightarrow0,
\]
because $N\rho>d_1+d_2$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:main}]
We prove the formula first for smooth compactly supported multipliers,
then pass to continuous multipliers by approximation.

Let $f\in C_c^\infty(X)$ and take the cutoff $\eta$ from
\Cref{lem:left-tail}. By \Cref{lem:calculus-rules},
$M_\eta AM_f\in\Psi_{\mathrm{cl}}^{-m_1,-m_2}(X)$. Its kernel is
supported in $\supp\eta\times\supp f$, and \eqref{eq:joint-product}
gives
\[
 \sigma(M_\eta AM_f)_{-m_1,-m_2}
 =\eta\,\sigma(A)_{-m_1,-m_2}f=\sigma(A)_{-m_1,-m_2}f .
\]
By \Cref{thm:product}, $M_\eta AM_f\in\mathcal L_{g_p}$ and
\[
 \lim_{j\to\infty}g_p(j)^{-1}\mu(j,M_\eta AM_f)
 =\mathcal C(A,f)^{\frac{1}{p}}.
\]
By \Cref{lem:left-tail},
$AM_f-M_\eta AM_f\in\idealzero{g_p}$, so $AM_f\in\mathcal L_{g_p}$.
Now \Cref{cor:zero-perturbation} gives \eqref{eq:main-limit}.

Now let $f\in C_c(X)$. Put $n_0=d_1+d_2$, and choose
$\theta\in C_c^\infty(B(0,1))$ with $\theta\geq0$ and
$\int_X\theta=1$. Set
\[
 \theta_n(x)=n^{n_0}\theta(nx),\qquad f_n=\theta_n*f,\qquad
 K=\supp f+\overline{B(0,1)}.
\]
Then $f_n\in C_c^\infty(X)$, $\supp f_n\subset K$, and
\[
 \norm{f_n-f}_\infty
 \leq\sup_{|y|\leq n^{-1}}\sup_x|f(x-y)-f(x)|\longrightarrow0.
\]
Let $\chi\in C_c^\infty(X)$ be real and equal to one on a neighbourhood
of $K$.  The smooth case just proved gives
$AM_\chi\in\mathcal L_{g_p}$.  Since
\[
 AM_f=(AM_\chi)M_f,
\]
the ideal property gives $AM_f\in\mathcal L_{g_p}$ and
\begin{equation}\label{eq:continuous-multiplier-approximation}
 \norm{AM_{f_n}-AM_f}_{g_p}
 \leq\norm{AM_\chi}_{g_p}\norm{f_n-f}_\infty\longrightarrow0.
\end{equation}
The joint principal symbol $\sigma(A)_{-m_1,-m_2}$ is bounded on
the product of unit cospheres. Since the $f_n$ are uniformly bounded
with support in $K$, dominated convergence in \eqref{eq:weyl-coefficient}
gives $\mathcal C(A,f_n)\to\mathcal C(A,f)$.

Applying the result for smooth compactly supported multipliers to $f_n$ gives
\[
 \lim_{j\to\infty}g_p(j)^{-1}\mu(j,AM_{f_n})
 =\mathcal C(A,f_n)^{\frac{1}{p}}.
\]
Moreover, \eqref{eq:continuous-multiplier-approximation} implies
$q_{g_p}(AM_{f_n}-AM_f)\to0$.  Applying
\Cref{thm:tail-stability} proves
\[
 \lim_{j\to\infty}g_p(j)^{-1}\mu(j,AM_f)
 =\mathcal C(A,f)^{\frac{1}{p}}.
\]
Now let $f$ be continuous and satisfy \eqref{eq:rapid-decay}.
Take $\phi\in C_c^\infty(X)$ with $0\leq\phi\leq1$, equal to
one near the origin, and set $f_L=\phi\!\left(\frac{\cdot}{L}\right)f$.
We have $f_L\in C_c(X)$, and \Cref{lem:uniform-localization} gives
\[
 AM_f\in\mathcal L_{g_p},\qquad
 q_{g_p}(AM_{f_L}-AM_f)
 \leq\norm{AM_{f_L}-AM_f}_{g_p}\longrightarrow0.
\]
Since $|f_L|\leq|f|\in L_p(X)$, dominated convergence in
\eqref{eq:weyl-coefficient} gives $\mathcal C(A,f_L)\to\mathcal C(A,f)$.
The case $f\in C_c(X)$, applied to $f_L$, and \Cref{thm:tail-stability}
give
\[
 \lim_{j\to\infty}\frac{\mu(j,AM_f)}{g_p(j)}
 =\lim_{L\to\infty}\mathcal C(A,f_L)^{\frac{1}{p}}
 =\mathcal C(A,f)^{\frac{1}{p}}.
\]
If $\mathcal C(A,f)=0$, the limit gives
$AM_f\in(\mathcal L_{g_p})_0$.
\end{proof}

\subsection{Two corollaries}

The first corollary concerns operators on $X$ that are compactly
supported from the right. The second gives Weyl's law for bisingular
operators on products of closed manifolds.

\begin{corollary}\label{cor:right-supported}
Let $A\in\Psi_{\mathrm{cl}}^{-m_1,-m_2}(X)$ be compactly supported from the right, so that $A=AM_\chi$ for some real
$\chi\in C_c^\infty(X)$.  Then $A$ is compact and
\[
 \lim_{j\to\infty}g_p(j)^{-1}\mu(j,A)=
 \left[
 \frac{1}{(2\pi)^{d_1+d_2}d_1d_2}
 \int_X\int_{\Sph^{d_1-1}\times\Sph^{d_2-1}}
 \bigl\lvert\sigma(A)_{-m_1,-m_2}(x,\omega_1,\omega_2)\bigr\rvert^p
 \,d\omega_1\,d\omega_2\,dx
 \right]^{\frac{1}{p}}.
\]
Here $\sigma(A)_{-m_1,-m_2}$ is the joint principal symbol of $A$.
\end{corollary}

\begin{proof}
Since $A=AM_\chi$, \eqref{eq:joint-product} gives
\[
 \sigma(A)_{-m_1,-m_2}=\sigma(A)_{-m_1,-m_2}\chi.
\]
Apply \Cref{thm:main} with $f=\chi$.
\end{proof}

 \begin{corollary}
\label{cor:closed-product-weyl}
Let $M_i$ be closed manifolds of dimensions $d_i\geq1$ and let
$p=\frac{d_1}{m_1}=\frac{d_2}{m_2}$. For a scalar bisingular operator $P$ of
bi-order $(-m_1,-m_2)$ with homogeneous principal symbol $\sigma(P)_{-m_1,-m_2}$ in the sense of
\cite[Definition~1.2]{B12}, set
\[
 D(P)=\frac{1}{(2\pi)^{d_1+d_2}d_1d_2}
 \int_{S^*M_1\times S^*M_2}
 \bigl\lvert\sigma(P)_{-m_1,-m_2}\bigr\rvert^p\,d\Sigma_1\,d\Sigma_2,
\]
where $S^*M_i$ and the Liouville cosphere measures $d\Sigma_i$
are defined using fixed Riemannian metrics. We regard $P$ as an
operator on $L_2(M_1\times M_2,d\operatorname{vol}_1\,d\operatorname{vol}_2)$.
Then $P\in\mathcal L_{g_p}$ and
\begin{equation}\label{eq:closed-product-weyl}
 \lim_{j\to\infty}\frac{\mu(j,P)}{g_p(j)}=D(P)^{\frac{1}{p}},
 \qquad
 \lim_{s\downarrow0}\frac{\nu_P(s)}{s^{-p}\log\!\left(\frac{1}{s}\right)}=pD(P).
\end{equation}
\end{corollary}

\begin{proof}
Put $M=M_1\times M_2$ and $b=\sigma(P)_{-m_1,-m_2}$.
The proof of \Cref{lem:lower-order} applies with
$(1+\Delta_{M_i})^{\frac{1}{2}}$ in place of $J_i$, where
$\Delta_{M_i}\geq0$. Indeed, the required mapping property and
one-parameter Weyl's law are given by
\cite[Proposition~1.1]{B12} and
\cite[Theorem~6.1]{P23}. Thus
\begin{equation}\label{eq:closed-lower-orders}
 \Psi^{-m_1-1,-m_2}(M)+\Psi^{-m_1,-m_2-1}(M)
 \subset\mathcal L_{p,\infty}\subset(\mathcal L_{g_p})_0.
\end{equation}
For every smooth product function $\eta=\eta_1\otimes\eta_2$,
the composition formula \cite[Lemma~1.1]{B12} gives
\[
 [P,M_\eta]\in
 \Psi^{-m_1-1,-m_2}(M)+\Psi^{-m_1,-m_2-1}(M).
\]

Let $h\in C_c^\infty(U)$, where $U=U_1\times U_2$ is a product
chart. Choose a product cutoff $\eta\in C_c^\infty(U)$ equal to
one near $\supp h$. Then
\[
 PM_h-M_\eta PM_h=[P,M_\eta]M_h\in(\mathcal L_{g_p})_0.
\]
Write $\kappa:U\to V$ for the coordinates and
$d\operatorname{vol}_M=w(x)\,dx$. The unitary map
\[
 (Wu)(x)=w(x)^{\frac12}u(\kappa^{-1}(x))
\]
transports $M_\eta PM_h$ to $L_2(V)$. Extend the resulting
operator by zero to $L_2(\R^{d_1+d_2})$. Its singular values
are those of $M_\eta PM_h$; see
\cite[Section~6.3 and Proposition~A.2]{P23}.
If $a_h$ is its left symbol and $b_h$ is the coordinate expression
of $hb$, the homogeneous principal symbol conditions
\cite[Definition~1.2]{B12} give
\[
 a_h-\chi_1\chi_2 b_h
 \in S^{-m_1-1,-m_2}+S^{-m_1,-m_2-1}.
\]
Here $\chi_i$ are the frequency cutoffs from
\Cref{def:principal-triple}. With fixed cutoffs on the left and right,
the joint term defines a classical operator with compactly supported
kernel, and the two remainders belong to $(\mathcal L_{g_p})_0$
by \Cref{lem:lower-order}. Hence
\Cref{thm:product,cor:zero-perturbation} give
\begin{equation}\label{eq:closed-local-limit}
 PM_h\in\mathcal L_{g_p},\qquad
 \lim_{j\to\infty}\frac{\mu(j,PM_h)}{g_p(j)}
 =D(PM_h)^{\frac{1}{p}}.
\end{equation}
The Euclidean integral equals the Liouville cosphere integral defining
$D(PM_h)$, since $|hb|^p$ is homogeneous of degree $-d_i$
in each cotangent variable.

A fixed finite partition of unity $(\vartheta_a)$ in product
charts now gives $P\in\mathcal L_{g_p}$. By
\eqref{eq:closed-local-limit} and \eqref{eq:q-quasi-triangle},
\begin{equation}\label{eq:closed-quotient-bound}
 q_{g_p}(PM_e)
 \leq C\sum_a D(PM_{\vartheta_a e})^{\frac{1}{p}}
 \leq C_P\norm e_{L_p(M)},\qquad e\in C^\infty(M).
\end{equation}
The constant is independent of $e$, since $b$ is bounded on the
product cosphere bundle.

Choose a sufficiently fine smooth triangulation of each $M_i$
subordinate to a finite coordinate cover, and choose cutoffs in the
simplex interiors as in the proof of \Cref{lem:partition}.
Taking products, we obtain smooth product cutoffs $0\leq h_{n,k}\leq1$
with pairwise disjoint supports, each contained in a product chart,
such that
\[
 F_n:=\sum_k h_{n,k}^2,\qquad
 0\leq F_n\leq1,\qquad \norm{1-F_n}_{L_p(M)}\longrightarrow0.
\]
Put $A_{n,k}=M_{h_{n,k}}PM_{h_{n,k}}$. The commutator estimate gives
\[
 PM_{h_{n,k}^2}-A_{n,k}
 =[P,M_{h_{n,k}}]M_{h_{n,k}}\in(\mathcal L_{g_p})_0.
\]
The sum of the $A_{n,k}$ acts as a direct sum on the mutually
orthogonal spaces $L_2(\supp h_{n,k})$. Therefore
\eqref{eq:closed-local-limit} and
\Cref{lem:direct-sum,cor:zero-perturbation} imply
\[
 \lim_{j\to\infty}\frac{\mu(j,PM_{F_n})}{g_p(j)}
 =\biggl(\sum_kD(PM_{h_{n,k}^2})\biggr)^{\frac{1}{p}}
 =D(PM_{F_n})^{\frac{1}{p}}.
\]
Here $\sum_k|h_{n,k}|^{2p}=F_n^p$, since the supports are disjoint.
Moreover,
\[
 D(PM_{F_n})\longrightarrow D(P),\qquad
 q_{g_p}(P-PM_{F_n})
 \leq C_P\norm{1-F_n}_{L_p(M)}\longrightarrow0.
\]
The convergence $D(PM_{F_n})\to D(P)$ follows from
$F_nb\to b$ in
$L_p(S^*M_1\times S^*M_2,d\Sigma_1\,d\Sigma_2)$.
Thus \Cref{thm:tail-stability} proves the singular value formula.

For $\lambda>0$, regular variation gives
\[
 \frac{\mu(\lfloor\lambda s^{-p}\log(\frac{1}{s})\rfloor,P)}{s}
 \longrightarrow\left(\frac{pD(P)}{\lambda}\right)^{\frac{1}{p}}.
\]
Comparison with $1$, using \eqref{eq:generalised-inverse}, proves
the counting formula, also when $D(P)=0$.
\end{proof}

\begin{remark}
    Let $B$ be a strictly positive self-adjoint bisingular operator on
$M_1\times M_2$ of bi-order $(m_1,m_2)$ satisfying Assumptions~1 of
\cite{B12}, with $p=\frac{d_1}{m_1}=\frac{d_2}{m_2}$.
By \cite[Theorem~2.2]{B12}, $B^{-1}$ has bi-order
$(-m_1,-m_2)$ and joint principal symbol
$\sigma(B^{-1})_{-m_1,-m_2}=\sigma(B)_{m_1,m_2}^{-1}$.
Let $N_B(\Lambda)$ count the eigenvalues
of $B$ less than or equal to $\Lambda$, with multiplicity. For $\varepsilon>0$,
\[
 \nu_{B^{-1}}(\Lambda^{-1})\le N_B(\Lambda)
 \le \nu_{B^{-1}}\bigl(((1+\varepsilon)\Lambda)^{-1}\bigr).
\]
Applying \eqref{eq:closed-product-weyl} to $B^{-1}$ and letting
$\varepsilon\downarrow0$ gives
\begin{equation}\label{eq:battisti-leading}
 N_B(\Lambda)\sim pD(B^{-1})\,\Lambda^p\log\Lambda,
 \qquad \Lambda\to\infty .
\end{equation}
Since $\frac{p}{d_1d_2}=\frac{1}{d_1m_2}$, the coefficient in
\eqref{eq:battisti-leading} agrees with the leading coefficient in
\cite[Theorem~3.2, formulas~(29)--(30)]{B12}.
\end{remark}

\section{Logarithmic Weyl's Laws and singular traces}
\label{sec:trace-consequences}

In this section we show that $|AM_f|^p$ is spectrally measurable, compute
its normalised trace and give the corresponding zeta and heat
trace asymptotics. For
operators of bi-order $(-d_1,-d_2)$, we obtain a bi-parameter form
of Connes' trace theorem and an integration formula.

\subsection{Measurability and trace formulas for positive operators}
\label{sec:strong-measurability}

We use the weight $g$ for the logarithmic asymptotics on $X$ and
the weight $h$ for each factor in the tensor-product formula:
\[
 g(t)=\frac{\log(t+2)}{t+1},\qquad h(t)=\frac{1}{t+1},
 \qquad t\geq0.
\]
For $v\in\{g,h\}$ and a separable infinite-dimensional Hilbert
space $K$, let $\mathcal L_v(K)$ be the ideal of compact operators
with finite quasi-norm
\[
 \norm{T}_v=\sup_{j\geq0}\frac{\mu(j,T)}{v(j)}.
\]
In particular, $\mathcal L_{h}(K)=\mathcal L_{1,\infty}(K)$.
Fix an orthonormal basis $(e_j)_{j\geq0}$ of $K$ and set
\begin{equation}\label{eq:trace-normalizing-model}
 D_v e_j=v(j)e_j,\qquad j\geq0.
\end{equation}
A continuous trace on $\mathcal L_v(K)$ is a complex-linear
functional $\varphi$, continuous for $\norm{\cdot}_v$, such that
$\varphi(TB)=\varphi(BT)$ for $T\in\mathcal L_v(K)$ and
$B\in\mathcal B(K)$. It is $v$-normalised if $\varphi(D_v)=1$.

If $U$ is unitary, then
\[
 \varphi(UD_vU^*)=\varphi(D_vU^*U)=\varphi(D_v).
\]
Thus the normalisation is independent of the chosen basis.

An operator $T\in\mathcal L_v(K)$ is \emph{$\mathcal{PT}$-measurable}
if all $v$-normalised continuous traces agree on $T$. For $v=h$ this is the $\mathcal{PT}$-measurability of
\cite[Definition~7.1]{SSUZ15}.
The term strong measurability is used in
\cite[Definition~4.1]{P23} and
\cite[Definition~5.1]{PT26a}.
Positive traces are continuous, and every continuous trace is a
linear combination of positive normalised traces
\cite[Lemma 2.4.12 and Theorem 4.1.10]{LSZ21},
\cite[Proposition~5.3]{PT26a}.
Thus one may also use positive normalised traces in the definition.

For a compact self-adjoint operator $S$, write
\[
 S_\pm=\frac{1}{2}(|S|\pm S),\qquad
 \lambda_j^\pm(S)=\mu(j,S_\pm),\qquad j\geq0.
\]
A self-adjoint $S\in\mathcal L_v(K)$ is \emph{spectrally measurable}
if both limits
\[
 \Lambda_v^\pm(S)=\lim_{j\to\infty}\frac{\lambda_j^\pm(S)}{v(j)}
\]
exist \cite[Definitions~4.6 and~5.10]{PT26a}. A general
$T\in\mathcal L_v(K)$ is spectrally measurable if its real part
$\frac{T+T^*}{2}$ and imaginary part $\frac{T-T^*}{2i}$ both satisfy
this condition. Spectral measurability implies strong measurability.
The converse fails even for positive operators in $\mathcal L_g$
\cite[Proposition~4.22]{PT26b}.
By \cite[Theorem~5.8]{PT26a}, every
$v$-normalised continuous trace $\varphi$ satisfies
\begin{equation}\label{eq:spectral-normalised-trace}
 \varphi(S)=\Lambda_v^+(S)-\Lambda_v^-(S)
\end{equation}
when $S$ is self-adjoint and spectrally measurable. For general
spectrally measurable $T$, apply \eqref{eq:spectral-normalised-trace}
to its real and imaginary parts.

Both $g$ and $h$ are continuous, regularly varying with index
$-1$, and have divergent integrals on $[0,\infty)$. The vanishing assertion below follows from
\cite[Lemma~15]{SZ14} and the decomposition of
continuous traces into positive traces. The trace formula follows
from \eqref{eq:spectral-normalised-trace} and linearity.

\begin{lemma}\label{lem:strong-measurability}
Let $v\in\{g,h\}$. Every continuous trace on $\mathcal L_v(K)$
vanishes on $(\mathcal L_v(K))_0$, the closure of the finite-rank
operators for $\norm{\cdot}_v$. If $P\geq0$ is compact and
\[
 \mu(j,P)=Cv(j)+o(v(j)),\qquad j\to\infty,\qquad C\geq0,
\]
then $P\in\mathcal L_v(K)$ and $\varphi(P)=C\varphi(D_v)$ for
every continuous trace $\varphi$ on $\mathcal L_v(K)$.
In particular, $P$ is spectrally measurable with normalised
trace value $C$.
\end{lemma}

We now consider Dixmier traces on the Marcinkiewicz ideals
$\mathcal M_{\psi_{1,\beta}}$ of Section~\ref{sec:ideal-preliminaries}.

Let $\psi$ satisfy the hypotheses of Section~\ref{sec:ideal-preliminaries}
and assume in addition that
\begin{equation}\label{eq:psi-power-limit}
 A_\psi(\alpha):=\lim_{t\to\infty}\frac{\psi(t^\alpha)}{\psi(t)}
 \quad\text{exists and is finite for every }\alpha>1.
\end{equation}
By \cite[Lemma~1.3 and Definition~1.4]{GS14},
$A_\psi(\alpha)=\alpha^{k_\psi}$, where $k_\psi=\log A_\psi(e)\geq0$.

For the logarithmic weights $\psi_{1,\beta}$,
\[
 A_{\psi_{1,\beta}}(\alpha)
 =\lim_{t\to\infty}
   \left(\frac{\log(1+t^{\frac{\alpha}{\beta}})}
               {\log(1+t^{\frac{1}{\beta}})}\right)^\beta
 =\alpha^\beta,
 \qquad k_{\psi_{1,\beta}}=\beta.
\]

A singular state at infinity on $L_\infty(\mathbb R_+^*)$ is a
positive linear functional $\omega$ with $\omega(1)=1$ such that
$\omega(F)$ equals the essential limit of $F$ at infinity
whenever that limit exists. It is \emph{exponentiation invariant} if
$\omega(t\mapsto F(t^\alpha))=\omega(F)$ for every
$F\in L_\infty(\mathbb R_+^*)$ and $\alpha>0$.
For such a state and $0\leq P\in\mathcal M_\psi$, define
\begin{equation}\label{eq:generalised-Dixmier-trace}
 \Tr_{\psi,\omega}(P)=\omega\left(t\longmapsto\frac{F_P(t)}{\psi(t)}\right).
\end{equation}
By \cite[Corollary~1.13]{GS14}, under
\eqref{eq:psi-power-limit} this formula extends to a continuous
positive trace on $\mathcal M_\psi$, the Dixmier trace
associated with $\psi$ and $\omega$. For Dixmier's original construction of singular traces on
Marcinkiewicz ideals and for further developments, see
\cite{D66,LSZ13,LSZ21}.

For $\beta=1$, Carey, Rennie, Sedaev, and Sukochev gave a
zeta-function characterisation of $\mathcal M_{1,\infty}$ and a
zeta formula for Dixmier traces on this ideal
\cite[Theorems~4.5(ii) and~4.11]{CRSS07}.

Recall that $F_P(t)=\int_0^t\mu(s,P)\,ds$. For $\psi=\psi_{1,\beta}$
and $1\leq N\leq t<N+1$,
\[
 \frac{F_P(N)}{\psi(N+1)}
 \leq\frac{F_P(t)}{\psi(t)}
 \leq\frac{F_P(N+1)}{\psi(N)},
 \qquad \frac{\psi(N+1)}{\psi(N)}\longrightarrow1.
\]
Thus $\lim_{N\to\infty}\frac{F_P(N)}{\psi(N)}=L$ implies
$\lim_{t\to\infty}\frac{F_P(t)}{\psi(t)}=L$. For further results on Dixmier measurability in Marcinkiewicz ideals,
see \cite{SS13}.

For $0\leq P\in\mathcal M_{\psi_{1,\beta}}$, the extrapolation
identity in \cite[Corollary~2.22]{GS14} shows that
\cite[Theorem~3.3]{GS14} applies. Its zeta formula reads
\[
 \Tr_{\psi_{1,\beta},\omega}(P)
 =\frac{\beta^\beta}{\Gamma(1+\beta)}
 \omega\left(t\longmapsto
 \frac{\Tr(P^{1+\frac{1}{\log t}})}{(\log t)^\beta}\right);
\]
see also the example after \cite[Theorem~3.4]{GS14}.
The function inside $\omega$ can be extended arbitrarily as a
bounded function on $0<t\leq e$. For $\beta=2$, the factor
$\frac{\beta^\beta}{\Gamma(1+\beta)}$ is $2$. The next lemma gives
ordinary limits under a pointwise singular value hypothesis.

\begin{lemma}\label{lem:log-critical-consequences}
Let $P\geq0$ be compact and suppose that, for some $C\geq0$,
\begin{equation}\label{eq:log-critical-sequence}
 \lim_{j\to\infty}\frac{j+1}{\log(j+2)}\,\mu(j,P)=C.
\end{equation}
Then
\begin{equation}\label{eq:log-critical-partial-sums}
 \sum_{j=0}^{N-1}\mu(j,P)
 =\frac{C}{2}(\log N)^2+o\bigl((\log N)^2\bigr)
\end{equation}
and
\begin{equation}\label{eq:psi12-measurable-limit}
 \lim_{N\to\infty}
 \frac{1}{\psi_{1,2}(N)}\sum_{j=0}^{N-1}\mu(j,P)=2C.
\end{equation}
Moreover,
\begin{equation}\label{eq:real-zeta-double}
 \lim_{\varepsilon\downarrow0}\varepsilon^2\Tr(P^{1+\varepsilon})=C.
\end{equation}
With $P^{-1}$ defined on $\overline{\operatorname{ran}P}$ and
$e^{-tP^{-1}}$ set to zero on $\ker P$, one has
\[
 \Tr\bigl(e^{-tP^{-1}}\bigr)
 = C\,t^{-1}\log\!\left(\frac{1}{t}\right)+o\bigl(t^{-1}\log\!\left(\frac{1}{t}\right)\bigr),
 \qquad t\downarrow0.
\]
\end{lemma}

\begin{proof}
Since $g(j)\sim\frac{\log j}{j}$, for any $\delta>0$ and all
sufficiently large $j$ we have
\[
 \max\{C-\delta,0\}\frac{\log j}{j}
 \leq \mu(j,P)\leq(C+\delta)\frac{\log j}{j}.
\]

Choose $J_\delta\geq2$ so that these inequalities hold for
$j\geq J_\delta$, and put $C_\delta^-=(C-\delta)_+$ and
$C_\delta^+=C+\delta$. The integral test gives
\[
 \sum_{j=J_\delta}^{N-1}\frac{\log j}{j}
 =\int_{J_\delta}^{N}\frac{\log x}{x}\,dx+O_\delta(1)
 =\frac{1}{2}(\log N)^2+O_\delta(1).
\]
It follows that
\[
 \frac{C_\delta^-}{2}
 \leq\liminf_{N\to\infty}
       \frac{\sum_{j<N}\mu(j,P)}{(\log N)^2}
 \leq\limsup_{N\to\infty}
       \frac{\sum_{j<N}\mu(j,P)}{(\log N)^2}
 \leq\frac{C_\delta^+}{2}.
\]
Let $\delta\downarrow0$. Since
$\frac{\psi_{1,2}(N)}{(\log N)^2}\to\frac{1}{4}$, we obtain
\[
 \frac{\sum_{j<N}\mu(j,P)}{\psi_{1,2}(N)}
 =\frac{\sum_{j<N}\mu(j,P)}{(\log N)^2}
   \frac{(\log N)^2}{\psi_{1,2}(N)}
 \longrightarrow\frac{C}{2}\cdot4=2C.
\]
This proves \eqref{eq:log-critical-partial-sums} and
\eqref{eq:psi12-measurable-limit}.

For $0<\varepsilon\leq1$, put
$F_\varepsilon(x)=(\frac{\log x}{x})^{1+\varepsilon}$, $x\geq2$.
Since
\[
 F_\varepsilon'(x)
 =(1+\varepsilon)x^{-2-\varepsilon}(\log x)^\varepsilon
   (1-\log x),
\]
the function increases up to $e$ and decreases thereafter. Hence
\[
 \left|\sum_{j=2}^\infty F_\varepsilon(j)
       -\int_2^\infty F_\varepsilon(x)\,dx\right|
 \leq\int_2^\infty|F_\varepsilon'(x)|\,dx\leq2.
\]
The substitution $u=\varepsilon\log x$ now gives
\[
 \begin{aligned}
 \varepsilon^2\sum_{j=2}^{\infty}
       \left(\frac{\log j}{j}\right)^{1+\varepsilon}
 &=\varepsilon^2\int_2^\infty
       (\log x)^{1+\varepsilon}x^{-1-\varepsilon}\,dx
       +O(\varepsilon^2)\\
 &=\varepsilon^{-\varepsilon}
       \int_{\varepsilon\log2}^{\infty}
         u^{1+\varepsilon}e^{-u}\,du+O(\varepsilon^2)
 \longrightarrow\Gamma(2)=1.
 \end{aligned}
\]
Here $\varepsilon^{-\varepsilon}\to1$ and
$u^{1+\varepsilon}e^{-u}\leq(u+u^2)e^{-u}$.
For the fixed integer $J_\delta$ chosen above,
\[
 (C_\delta^-)^{1+\varepsilon}
    \sum_{j=J_\delta}^\infty F_\varepsilon(j)
 \leq\Tr(P^{1+\varepsilon})
 \leq
    \sum_{j<J_\delta}\mu(j,P)^{1+\varepsilon}
    +(C_\delta^+)^{1+\varepsilon}
       \sum_{j=J_\delta}^\infty F_\varepsilon(j).
\]
The finite sum, multiplied by $\varepsilon^2$, tends to zero.
Therefore
\[
 C_\delta^-
 \leq\liminf_{\varepsilon\downarrow0}
         \varepsilon^2\Tr(P^{1+\varepsilon})
 \leq\limsup_{\varepsilon\downarrow0}
         \varepsilon^2\Tr(P^{1+\varepsilon})
 \leq C_\delta^+.
\]
Letting $\delta\downarrow0$ proves \eqref{eq:real-zeta-double}.

By \cite[Example~B.7]{PT26a}, with $p=q=1$,
\[
 \nu_P(s):=\#\{j\geq0:\mu(j,P)>s\}
 =Cs^{-1}\log\!\left(\frac{1}{s}\right)+o\bigl(s^{-1}\log\!\left(\frac{1}{s}\right)\bigr),
 \qquad s\downarrow0 .
\]
Suppose first that $C>0$. With the inverse restricted to
$\overline{\operatorname{ran}P}$, put
\[
 N_{P^{-1}}(\lambda)
 =\#\{j:\mu(j,P)>0,\ \mu(j,P)^{-1}\leq\lambda\}.
\]
For every $a>1$,
\[
 \nu_P(\lambda^{-1})
 \leq N_{P^{-1}}(\lambda)
 \leq\nu_P((a\lambda)^{-1}).
\]
Dividing by $\lambda\log\lambda$, taking the lower and upper
limits, and then letting $a\downarrow1$, we obtain
$N_{P^{-1}}(\lambda)\sim C\lambda\log\lambda$.
Karamata's theorem \cite[Theorem~1.7.1]{BGT87}
therefore gives
\[
 \Tr(e^{-tP^{-1}})
 =\sum_{j:\mu(j,P)>0}e^{-\frac{t}{\mu(j,P)}}
   =\int_0^\infty e^{-t\lambda}\,dN_{P^{-1}}(\lambda)
 \sim C\Gamma(2)t^{-1}\log\left(\frac{1}{t}\right)
   =Ct^{-1}\log\left(\frac{1}{t}\right).
\]
If $C=0$, fix $\delta>0$ and choose $J_\delta$ so that
$\mu(j,P)\leq\delta g(j)$ for $j\geq J_\delta$. Then
\[
 0\leq\Tr(e^{-tP^{-1}})
 \leq J_\delta+
       \sum_{j\geq J_\delta}\exp\left(-\frac{t}{\delta g(j)}\right)
 \leq J_\delta+\Tr(e^{-t(\delta D_g)^{-1}}).
\]
The positive-coefficient case, applied to $\delta D_g$, gives
\[
 0\leq\limsup_{t\downarrow0}
       \frac{\Tr(e^{-tP^{-1}})}{t^{-1}\log\left(\frac{1}{t}\right)}\leq\delta.
\]
Letting $\delta\downarrow0$ completes the proof.
\end{proof}

By \eqref{eq:log-marcinkiewicz-embedding}, each continuous trace on
$\mathcal M_{\psi_{1,2}}$ restricts to a continuous trace on
$\mathcal L_g$. Applying
\Cref{lem:log-critical-consequences} to $D_{g}$ gives
\begin{equation}\label{eq:dixmier-normalised-restriction}
 \Tr_{\psi_{1,2},\omega}(D_{g})=2,\qquad
 \varphi_\omega:=
 \frac{1}{\Gamma(3)}
 \Tr_{\psi_{1,2},\omega}\big|_{\mathcal L_{g}}.
\end{equation}
Since $\Gamma(3)=2$, each $\varphi_\omega$ is a
$g$-normalised continuous positive trace.

\begin{corollary}
\label{cor:psi12-trace}
Let $A,f$ be as in \Cref{thm:main}. Then
$\lvert AM_f\rvert^p\in\mathcal L_g\subset\mathcal M_{\psi_{1,2}}$ is
spectrally measurable in $\mathcal L_{g}$, and
\[
 \varphi(\lvert AM_f\rvert^p)=\mathcal C(A,f)
\]
for every $g$-normalised continuous trace $\varphi$. Moreover,
\[
 \lim_{N\to\infty}\frac{1}{\psi_{1,2}(N)}
 \sum_{j=0}^{N-1}\mu(j,\lvert AM_f\rvert^p)=2\mathcal C(A,f).
\]
Consequently, $\Tr_{\psi_{1,2},\omega}(\lvert AM_f\rvert^p)=2\mathcal C(A,f)$
for every state $\omega$ in \eqref{eq:generalised-Dixmier-trace}.
If $\mathcal C(A,f)>0$, then $\lvert AM_f\rvert^p\notin\mathcal M_{\psi_{1,1}}$.
\end{corollary}

\begin{proof}
By \Cref{thm:main},
\[
 \frac{\mu(j,\lvert AM_f\rvert^p)}{g(j)}
 =\left(\frac{\mu(j,AM_f)}{g_p(j)}\right)^p
 \longrightarrow\mathcal C(A,f).
\]
Apply \Cref{lem:strong-measurability,lem:log-critical-consequences}.

If $\mathcal C(A,f)>0$, then
\[
 \frac{\sum_{j<N}\mu(j,\lvert AM_f\rvert^p)}{\psi_{1,1}(N)}
 =\left(\frac{\mathcal C(A,f)}{2}+o(1)\right)\log N
 \longrightarrow\infty.
\]
Hence $\lvert AM_f\rvert^p\notin\mathcal M_{\psi_{1,1}}$.
\end{proof}

The continuous traces in \Cref{cor:psi12-trace} include the restrictions
$\varphi_\omega$ in \eqref{eq:dixmier-normalised-restriction}.

The coefficient in \Cref{thm:main} also determines the normalised
zeta limit along the real axis and the small-time asymptotics of the
heat trace of $|AM_f|^{-p}$ on $\ker(AM_f)^\perp$.

\begin{corollary}
\label{cor:zeta-heat}
Let $AM_f$ be as in \Cref{thm:main}. Then
\[
 \lim_{\varepsilon\downarrow0}
 \varepsilon^2\Tr\bigl(|AM_f|^{p(1+\varepsilon)}\bigr)
 =\mathcal C(A,f).
\]
If $\mathcal C(A,f)>0$, then
\[
 \Tr\bigl(e^{-t|AM_f|^{-p}}\bigr)
 \sim\mathcal C(A,f)t^{-1}\log\!\left(\frac{1}{t}\right),\qquad t\downarrow0.
\]
The exponential is defined to be zero on $\ker(AM_f)$. If
$\mathcal C(A,f)=0$, the heat trace is
$o\bigl(t^{-1}\log\!\left(\frac{1}{t}\right)\bigr)$.
\end{corollary}

\begin{proof}

Put $T=AM_f$ and $P=|T|^p$. By \Cref{thm:main},
\[
 \frac{\mu(j,P)}{g(j)}
 =\left(\frac{\mu(j,T)}{g_p(j)}\right)^p
 \longrightarrow\mathcal C(A,f).
\]
Moreover,
\[
 P^{1+\varepsilon}=|T|^{p(1+\varepsilon)},\qquad
 P^{-1}=|T|^{-p}\quad\text{on }\ker(T)^\perp.
\]
The assertions follow from \Cref{lem:log-critical-consequences}.
\end{proof}

\begin{remark}\label{rem:zeta-caution}
Put $\zeta(z)=\Tr(|AM_f|^{pz})$ for $\operatorname{Re}z>1$.
Suppose that $\zeta$ extends meromorphically to a neighbourhood of
$1$, and write
\[
 \zeta(z)=\sum_{k=-M}^\infty a_k(z-1)^k.
\]
By \Cref{cor:zeta-heat},
\[
 \lim_{\varepsilon\downarrow0}\varepsilon^2\zeta(1+\varepsilon)
 =\mathcal C(A,f).
\]
It follows that $a_k=0$ for $k<-2$ and
$a_{-2}=\mathcal C(A,f)$. Hence
\[
 \zeta(z)=\frac{\mathcal C(A,f)}{(z-1)^2}
          +\frac{a_{-1}}{z-1}+H(z),
\]
where $H$ is holomorphic near $1$.
The pole has order two if $\mathcal C(A,f)>0$, and order at most
one if $\mathcal C(A,f)=0$. The real-axis limit does not by itself
imply meromorphic continuation.
\end{remark}

Tian and Usachev obtained tensor-product formulas for Dixmier
traces and extended zeta-function residues
\cite[Corollary~6.2 and Proposition~6.3]{TU27}.
Under the stronger assumption of singular value
asymptotics for the factors, \Cref{thm:tensor-weyl} determines
the logarithmic singular value asymptotics of their tensor product.
The trace formula below then holds for all normalised continuous
traces.

Recall that $h(t)=(t+1)^{-1}$.

\begin{corollary}
\label{cor:tensor-fubini}
Let $p>0$, and let $S_i$ be compact operators on $H_i$ satisfying
\[
 \lim_{j\to\infty}(j+1)^{\frac{1}{p}}\mu(j,S_i)=a_i\geq0,
 \qquad i=1,2.
\]
Then $|S_i|^p$ is spectrally measurable in
$\mathcal L_{1,\infty}(H_i)$, and $|S_1\otimes S_2|^p$ is
spectrally measurable in $\mathcal L_g(H_1\otimes H_2)$.
For any $g$-normalised continuous trace $\varphi$ on
$\mathcal L_g(H_1\otimes H_2)$ and any $h$-normalised continuous
traces $\varphi_i$ on $\mathcal L_{1,\infty}(H_i)$, one has
\[
 \varphi(|S_1\otimes S_2|^p)
 =\varphi_1(|S_1|^p)\varphi_2(|S_2|^p)=(a_1a_2)^p.
\]
In particular, for any exponentiation-invariant singular states
$\omega,\omega_1,\omega_2$,
\[
 \frac{1}{\Gamma(3)}\Tr_{\psi_{1,2},\omega}(|S_1\otimes S_2|^p)
 =\prod_{i=1}^2\frac{1}{\Gamma(2)}\Tr_{\psi_{1,1},\omega_i}(|S_i|^p)
 =(a_1a_2)^p.
\]
\end{corollary}

\begin{proof}
For $i=1,2$, the hypothesis gives
\[
 (j+1)\mu(j,|S_i|^p)
 =\bigl((j+1)^{\frac{1}{p}}\mu(j,S_i)\bigr)^p
 \longrightarrow a_i^p.
\]
By \Cref{thm:tensor-weyl},
\[
 \frac{\mu(j,|S_1\otimes S_2|^p)}{g(j)}
 =\left(\frac{\mu(j,S_1\otimes S_2)}{g_p(j)}\right)^p
 \longrightarrow (a_1a_2)^p.
\]
Applying \Cref{lem:strong-measurability} to these limits gives
spectral measurability and the trace values
\[
 \varphi_i(|S_i|^p)=a_i^p,\qquad
 \varphi(|S_1\otimes S_2|^p)
 =\varphi_1(|S_1|^p)\varphi_2(|S_2|^p)
 =(a_1a_2)^p.
\]

For the two factors, we have
\[
 \frac{\mu(N,|S_i|^p)}{\log(N+2)-\log(N+1)}
 =\frac{(N+1)\mu(N,|S_i|^p)}
        {(N+1)\log\bigl(1+(N+1)^{-1}\bigr)}
 \longrightarrow a_i^p.
\]
Since $\psi_{1,1}(N)=\log(N+1)$, the Stolz--Ces\`aro theorem gives
\[
 \lim_{N\to\infty}\frac{1}{\psi_{1,1}(N)}
 \sum_{j=0}^{N-1}\mu(j,|S_i|^p)=a_i^p.
\]
For the tensor product, \Cref{lem:log-critical-consequences} gives
\[
 \lim_{N\to\infty}\frac{1}{\psi_{1,2}(N)}
 \sum_{j=0}^{N-1}\mu(j,|S_1\otimes S_2|^p)=2(a_1a_2)^p.
\]
The states in \eqref{eq:generalised-Dixmier-trace} agree with these ordinary limits. Hence
\[
 \Tr_{\psi_{1,1},\omega_i}(|S_i|^p)=a_i^p,\qquad
 \Tr_{\psi_{1,2},\omega}(|S_1\otimes S_2|^p)=2(a_1a_2)^p.
\]
Together with $\Gamma(2)=1$ and $\Gamma(3)=2$, we complete the proof.
\end{proof}

\begin{remark}\label{rem:two-fubini-geometries}
In \Cref{cor:tensor-fubini}, the logarithmic factor comes from rearranging
products of singular values of the two factors. The Fubini theorem of
Sukochev and Zanin \cite[Theorem~1.5]{SZ17} concerns the product
spectral triple with Dirac operator
\[
 (D_1^2\otimes1+1\otimes D_2^2)^{\frac{1}{2}}.
\]
Their theorem assumes the heat-trace asymptotics in Condition~1.4 for
both factors. Universal measurability of the factors alone does not
suffice for that formula \cite[Theorem~1.12]{SZ17}.
\end{remark}

\subsection{A bi-parameter form of Connes' trace theorem}
\label{sec:bi-parameter-connes-trace}

Here $m_i=d_i$ and $p=1$.
We first treat the positive and negative eigenvalues of
self-adjoint operators with compactly supported kernels.
The corresponding one-parameter result is Connes' trace theorem
\cite{C88,C94,W87}. 
For extensions of Connes' trace formula to Laplacian modulated
operators, see \cite[Theorem~6.32]{KLPS13} and
\cite[Theorem~1.3]{GU20}. For classical anisotropic $\Psi$DOs on $\R^n$, Boggiatto and Nicola
\cite{BN03} used Weyl's law to express the Dixmier trace at the
critical order in terms of a noncommutative residue. Nicola proved a logarithmic
residue formula in the $SG$ calculus
\cite[Theorem~4.7]{N03b}, and Nicola and Rodino constructed joint
and face residues in the bisingular calculus \cite{NR06}.
For related residue and ideal membership results, see
\cite{N03a,NR08,BN04}.

\begin{lemma}\label{lem:critical-signed-weyl}
Let $P=P^*\in\Psi_{\mathrm{cl}}^{-d_1,-d_2}(X)$ have compactly
supported kernel, and let $b=\sigma(P)_{-d_1,-d_2}$ on
$Z_1\times Z_2$. Then
\[
 \lim_{j\to\infty}\frac{\lambda_j^\pm(P)}{g(j)}
 =(2\pi)^{-(d_1+d_2)}(d_1d_2)^{-1}
   \int_{Z_1\times Z_2} b_\pm\,dz_1\,dz_2 ,
 \qquad b_\pm=\max\{\pm b,0\}.
\]
\end{lemma}

\begin{proof}
Put $c=(2\pi)^{-(d_1+d_2)}(d_1d_2)^{-1}$.
By \Cref{lem:adjoint-rules}, $b$ is real. Choose a real
$\chi\in C_c^\infty(X)$ equal to one near the spatial support of $b$.
For $\varepsilon>0$, set
\[
 b_{\varepsilon,\pm}
 =\chi\Bigg(\frac{\sqrt{b^2+\varepsilon^2}\pm b}{2}\Bigg)^{\frac12}.
\]
The functions $b_{\varepsilon,\pm}$ are smooth and compactly
supported. Since $\chi^2 b=b$, they satisfy
\[
 b_{\varepsilon,+}^2-b_{\varepsilon,-}^2=b,\qquad
 0\leq b_{\varepsilon,\pm}^2-b_\pm\leq\frac{\varepsilon}{2}\chi^2 .
\]
In particular, $b_{\varepsilon,\pm}^2\to b_\pm$ in $L_1(Z_1\times Z_2)$.
Let $B_{\varepsilon,\pm}$ be the quantisations of
$b_{\varepsilon,\pm}$ given by \eqref{eq:joint-canonical-quantization}
with $m_i=\frac{d_i}{2}$. The operators
$P_{\varepsilon,\pm}=B_{\varepsilon,\pm}^*B_{\varepsilon,\pm}$
are positive, have compactly supported kernels and have joint
principal symbols $b_{\varepsilon,\pm}^2$. Thus
\[
 E_\varepsilon=P-P_{\varepsilon,+}+P_{\varepsilon,-}
 \in(\mathcal L_g)_0
\]
by \Cref{thm:product}, since $E_\varepsilon$ has compactly
supported kernel and zero joint principal symbol.
Applying \Cref{thm:product} to $P_{\varepsilon,\pm}$ and using
\cite[Corollary~4.9]{PT26a} for the perturbation gives
\[
 \lim_{j\to\infty}
   \frac{\lambda_j^+(P_{\varepsilon,\pm}\pm E_\varepsilon)}{g(j)}
 =c\int_{Z_1\times Z_2} b_{\varepsilon,\pm}^2\,dz_1\,dz_2.
\]
Since $\pm P\leq P_{\varepsilon,\pm}\pm E_\varepsilon$, the
min--max principle and then $\varepsilon\downarrow0$ give
\[
 \limsup_{j\to\infty}\frac{\lambda_j^\pm(P)}{g(j)}
 \leq c\int_{Z_1\times Z_2} b_\pm\,dz_1\,dz_2.
\]

For $s>0$, write $N_\pm(s)=\#\{j:\lambda_j^\pm(P)>s\}$.
By \cite[Lemma~B.5 and Example~B.7]{PT26a}, these are
also upper bounds for the limit superior of
$\frac{N_\pm(s)}{s^{-1}\log(\frac{1}{s})}$ as $s\downarrow0$.
The sum $N_+(s)+N_-(s)$ counts the singular values of $P$
above $s$. The singular-value limit in \Cref{thm:product} therefore
gives
\[
 \lim_{s\downarrow0}\frac{N_+(s)+N_-(s)}{s^{-1}\log(\frac{1}{s})}
 =c\int_{Z_1\times Z_2}|b|\,dz_1\,dz_2 .
\]
Subtracting the upper bound for the opposite sign from the limit
of the sum gives
\[
 \liminf_{s\downarrow0}\frac{N_\pm(s)}{s^{-1}\log(\frac{1}{s})}
 \geq c\int_{Z_1\times Z_2} (|b|-b_\mp)\,dz_1\,dz_2
 =c\int_{Z_1\times Z_2} b_\pm\,dz_1\,dz_2 .
\]
The two counting limits give the eigenvalue limits by the same
counting equivalence.
\end{proof}

\begin{theorem}
\label{thm:bi-parameter-connes-trace}
Let $A\in\Psi_{\mathrm{cl}}^{-d_1,-d_2}(X)$ and let
$f:X\to\mathbb C$ be continuous and rapidly decreasing. Then
$AM_f\in\mathcal L_g\subset\mathcal M_{\psi_{1,2}}$ and
$AM_f$ is spectrally measurable in $\mathcal L_g$.
Put $b=f\,\sigma(A)_{-d_1,-d_2}$ on
$Z_1\times Z_2$. For $\theta=\operatorname{Re},\operatorname{Im}$,
\begin{equation}\label{eq:critical-signed-localised}
 \lim_{j\to\infty}\frac{\lambda_j^\pm(\theta(AM_f))}{g(j)}
 =(2\pi)^{-(d_1+d_2)}(d_1d_2)^{-1}
   \int_{Z_1\times Z_2}(\theta b)_\pm\,dz_1\,dz_2.
\end{equation}
For every $g$-normalised continuous trace $\varphi$ on
$\mathcal L_g$,
\begin{equation}\label{eq:rapidly-decreasing-trace}
 \varphi(AM_f)
 =\frac{1}{(2\pi)^{d_1+d_2}d_1d_2}
 \int_X\int_{\Sph^{d_1-1}\times\Sph^{d_2-1}}
 \sigma(A)_{-d_1,-d_2}(x,\omega_1,\omega_2)f(x)
 \,d\omega_1\,d\omega_2\,dx.
\end{equation}

In particular, let $T\in\Psi_{\mathrm{cl}}^{-d_1,-d_2}(X)$ be
compactly supported from the right. Then $T$ is
spectrally measurable in $\mathcal L_g$ and
\begin{equation}\label{eq:bi-parameter-connes-continuous}
 \varphi(T)=\frac{1}{d_1d_2}\operatorname{Res}_{1,2}(T),
\end{equation}
where
\begin{equation}\label{eq:euclidean-joint-residue}
 \operatorname{Res}_{1,2}(T)
 =\frac{1}{(2\pi)^{d_1+d_2}}
 \int_X\int_{\Sph^{d_1-1}\times\Sph^{d_2-1}}
 \sigma(T)_{-d_1,-d_2}(x,\omega_1,\omega_2)
 \,d\omega_1\,d\omega_2\,dx.
\end{equation}
In both formulas one may take
$\varphi=\Gamma(3)^{-1}\Tr_{\psi_{1,2},\omega}|_{\mathcal L_g}$,
with $\omega$ as in \eqref{eq:generalised-Dixmier-trace}.
\end{theorem}

\begin{proof}
By \Cref{thm:main} at $p=1$, $AM_f\in\mathcal L_g$.
Suppose first that $f\in C_c^\infty(X)$, and take the real
cutoff $\eta$ from \Cref{lem:left-tail}. The operator $M_\eta AM_f$
has compactly supported kernel and joint principal symbol $b$.
By \Cref{lem:adjoint-rules}, its real and imaginary parts have
joint principal symbols $\operatorname{Re}b$ and
$\operatorname{Im}b$, respectively. Since
$AM_f-M_\eta AM_f\in(\mathcal L_g)_0$,
\Cref{lem:critical-signed-weyl} and
\cite[Corollary~4.9]{PT26a} give
\eqref{eq:critical-signed-localised}.

For general $f$, cut off $f$ and then mollify. By
\Cref{lem:uniform-localization} and
\eqref{eq:continuous-multiplier-approximation}, we can choose
$f_n\in C_c^\infty(X)$ such that
\[
 \norm{AM_{f_n}-AM_f}_g+\norm{f_n-f}_{L_1(X)}\longrightarrow0.
\]
The cutoffs converge in $L_1(X)$ by dominated convergence, and
each cutoff can be mollified in $L_1(X)$. Since the joint principal
symbol of $A$ is bounded, replacing $f$ by $f_n$ in each integral
in \eqref{eq:critical-signed-localised} changes its value by at most
$C\|f_n-f\|_{L_1(X)}$. By \cite[Theorem~4.7]{PT26a},
\eqref{eq:critical-signed-localised} follows for $f$.

Equation \eqref{eq:spectral-normalised-trace}, applied to the real
and imaginary parts of $AM_f$, gives
\eqref{eq:rapidly-decreasing-trace}. If $T=TM_\chi$ with
$\chi\in C_c^\infty(X)$, then
$\sigma(T)_{-d_1,-d_2}\chi=\sigma(T)_{-d_1,-d_2}$
by \eqref{eq:joint-product}. Taking $A=T$ and $f=\chi$
gives \eqref{eq:bi-parameter-connes-continuous}. The assertion
about Dixmier traces follows from
\eqref{eq:dixmier-normalised-restriction}.
\end{proof}

The formula uses the joint principal symbol of $A$ and applies to
continuous multipliers $f$, for which $AM_f$ need not be a classical
$\Psi$DO.

\subsection{A weighted form of Connes' integration formula}
\label{sec:constructive-connes}

For $h\geq0$, we recover a weighted integral of $h$ from the eigenvalues
of $R^*M_hR$. The joint principal symbol of $R$ determines the weight.
For the one-parameter integration formula, see \cite{SZ23}.
For $R\in\Psi_{\mathrm{cl}}^{-\frac{d_1}{2},-\frac{d_2}{2}}(X)$, define
the nonnegative, smooth, bounded density
\begin{equation}\label{eq:rho-R}
 \rho_R(x):=
 \frac{1}{(2\pi)^{d_1+d_2}d_1d_2}
 \int_{\Sph^{d_1-1}\times\Sph^{d_2-1}}
 \bigl\lvert
 \sigma(R)_{-\frac{d_1}{2},-\frac{d_2}{2}}(x,\omega_1,\omega_2)
 \bigr\rvert^2
 \,d\omega_1\,d\omega_2 .
\end{equation}

\begin{theorem}\label{thm:general-critical-sandwich}
Let $R\in\Psi_{\mathrm{cl}}^{-\frac{d_1}{2},-\frac{d_2}{2}}(X)$ and let
$h:X\to\mathbb C$ be continuous and rapidly decreasing.
Set $Q_{R,h}=R^*M_hR$. Then
$Q_{R,h}\in\mathcal L_g\subset\mathcal M_{\psi_{1,2}}$ and
$Q_{R,h}$ is spectrally measurable in $\mathcal L_g$.
If $h$ is real-valued, then
\begin{equation}\label{eq:critical-sandwich-signed}
 \lim_{j\to\infty}\frac{\lambda_j^\pm(Q_{R,h})}{g(j)}
 =\int_X h_\pm(x)\rho_R(x)\,dx .
\end{equation}
For complex $h$, this formula applies to the real and imaginary
parts of $Q_{R,h}$, which are $Q_{R,\operatorname{Re}h}$ and
$Q_{R,\operatorname{Im}h}$, respectively.
For every $g$-normalised continuous trace $\varphi$ and every state
$\omega$ in \eqref{eq:generalised-Dixmier-trace},
\begin{equation}\label{eq:general-sandwich-continuous-trace}
 \varphi(Q_{R,h})
 =\frac{1}{\Gamma(3)}\Tr_{\psi_{1,2},\omega}(Q_{R,h})
 =\int_X h(x)\rho_R(x)\,dx.
\end{equation}
If $h\geq0$, then $Q_{R,h}$ is positive and compact, and
\begin{equation}\label{eq:general-sandwich-eigenvalue}
 \lim_{j\to\infty}\frac{\mu(j,Q_{R,h})}{g(j)}
 =2\lim_{N\to\infty}\frac{1}{(\log N)^2}
     \sum_{j=0}^{N-1}\mu(j,Q_{R,h})
 =\int_X h(x)\rho_R(x)\,dx.
\end{equation}
\end{theorem}

\begin{proof}
Let $h\geq0$. Then $\sqrt h$ is continuous and rapidly decreasing.
By \Cref{lem:adjoint-rules}, $R^*$ is classical of the same bi-order
as $R$, and its joint principal symbol is the complex conjugate of
that of $R$. By \Cref{thm:main} with $p=2$,
$R^*M_{\sqrt h}\in\mathcal L_{g_2}$ and
\[
 \lim_{j\to\infty}\frac{\mu(j,R^*M_{\sqrt h})^2}{g(j)}
 =\mathcal C(R^*,\sqrt h)
 =\int_X h(x)\rho_R(x)\,dx,
\]
where the last equality follows from \eqref{eq:weyl-coefficient} and
\eqref{eq:rho-R}. Since
\[
 Q_{R,h}=(R^*M_{\sqrt h})(R^*M_{\sqrt h})^*\geq0,
 \qquad
 \mu(j,Q_{R,h})=\mu(j,R^*M_{\sqrt h})^2,
\]
we obtain $Q_{R,h}\in\mathcal L_g$ and the eigenvalue limit.
The partial-sum limit follows from \Cref{lem:log-critical-consequences}.

For real $h$, write $Q_{R,h}=Q_{R,h_+}-Q_{R,h_-}$.
Both terms lie in $\mathcal L_g$ by the nonnegative case.

Suppose first that $h\in C_c^\infty(X)$ is real. Choose a real
$\chi\in C_c^\infty(X)$ equal to one near $\supp h$ and put
$B=R^*M_\chi$. By \Cref{thm:main} with $p=2$,
$B\in\mathcal L_{g_2}$. Apply \Cref{lem:left-tail} to
$R^*M_\chi$, take the resulting real cutoff $\eta$ and set
$B_\eta=M_\eta B$.
Then $B-B_\eta\in(\mathcal L_{g_2})_0$ and
\[
 Q_{R,h}-M_\eta Q_{R,h}M_\eta
 =(B-B_\eta)M_hB^*+B_\eta M_h(B-B_\eta)^*
 \in(\mathcal L_g)_0.
\]
The inclusion follows from $\mu(2j,UV)\leq\mu(j,U)\mu(j,V)$,
$g_2(j)^2=g(j)$ and $\frac{g(j)}{g(2j)}\to2$.
The operator $M_\eta Q_{R,h}M_\eta$ is self-adjoint and
classical with compactly supported kernel. Its joint principal symbol
is $h\,|\sigma(R)_{-\frac{d_1}{2},-\frac{d_2}{2}}|^2$ by \eqref{eq:joint-product}
and \Cref{lem:adjoint-rules}, since $\eta=1$ near $\supp h$.
Thus \Cref{lem:critical-signed-weyl} and
\cite[Corollary~4.9]{PT26a} give
\eqref{eq:critical-sandwich-signed}.

To pass to general real $h$, let $u$ be real, continuous and
rapidly decreasing. Since $-Q_{R,|u|}\leq Q_{R,u}\leq Q_{R,|u|}$,
the min--max principle gives
$\lambda_j^\pm(Q_{R,u})\leq\mu(j,Q_{R,|u|})$. Combining the two
eigenvalue sequences gives $\mu(2j,Q_{R,u})\leq\mu(j,Q_{R,|u|})$.
Using the positive case and $\frac{g(j)}{g(2j)}\to2$, we obtain
\[
 q_g(Q_{R,u})\leq2\int_X |u(x)|\rho_R(x)\,dx .
\]
Choose real $h_n\in C_c^\infty(X)$ converging to $h$ in $L_1(X)$.
The bound above and $\rho_R\in L_\infty(X)$ give
$q_g(Q_{R,h_n}-Q_{R,h})\to0$. Also
$\|(h_n)_\pm-h_\pm\|_{L_1(X)}\leq\|h_n-h\|_{L_1(X)}$, so the
integrals on the right of \eqref{eq:critical-sandwich-signed}
converge. We conclude by \cite[Theorem~4.7]{PT26a}.

For complex $h$, apply the real case to $\operatorname{Re}h$
and $\operatorname{Im}h$. Equation
\eqref{eq:spectral-normalised-trace} gives the continuous trace
formula.
The Dixmier trace identity follows from
\eqref{eq:dixmier-normalised-restriction}.
\end{proof}

Let $Q_i\in\Psi_{\mathrm{cl}}^{-\frac{d_i}{2}}(\R^{d_i})$ for $i=1,2$.
The joint principal symbol of $Q_1\otimes Q_2$ is
$\sigma(Q_1)_{-\frac{d_1}{2}}\otimes\sigma(Q_2)_{-\frac{d_2}{2}}$.
By \eqref{eq:rho-R} and Fubini's theorem,
\[
 \rho_{Q_1\otimes Q_2}(x_1,x_2)
 =\prod_{i=1}^2\left(
 (2\pi)^{-d_i}d_i^{-1}
 \int_{\Sph^{d_i-1}}
 \bigl|\sigma(Q_i)_{-\frac{d_i}{2}}(x_i,\omega_i)\bigr|^2\,d\omega_i
 \right).
\]

\begin{corollary}\label{cor:product-connes-models}
Let $d_i\geq1$, $\Delta_{x_i}=\sum_{k=1}^{d_i}\partial_{x_{i,k}}^2$
and $D_{x_{i,1}}=-i\partial_{x_{i,1}}$. Put
\[
 G_i=(1-\Delta_{x_i})^{-\frac{d_i}{4}},\qquad
 Q_i=\sqrt{d_i}\,D_{x_{i,1}}(1-\Delta_{x_i})^{-\frac{d_i+2}{4}},
 \qquad i=1,2.
\]
Each $Q_i$ is nonelliptic if and only if $d_i\geq2$.
Let $R=G_1\otimes G_2$ or $R=Q_1\otimes Q_2$. For every
continuous rapidly decreasing $h:X\to\mathbb C$, the operator
$RM_hR$ is spectrally measurable in $\mathcal L_g$, and
\[
 \varphi(RM_hR)
 =\frac{1}{\Gamma(3)}\Tr_{\psi_{1,2},\omega}(RM_hR)
 =(2\pi)^{-(d_1+d_2)}(d_1d_2)^{-1}
   |\Sph^{d_1-1}|\,|\Sph^{d_2-1}|\int_X h(x)\,dx
\]
for every $g$-normalised continuous trace $\varphi$ and every state
$\omega$ in \eqref{eq:generalised-Dixmier-trace}.
If $h\geq0$, then $RM_hR$ is positive and compact, and
\[
 \lim_{j\to\infty}\frac{\mu(j,RM_hR)}{g(j)}
 =2\lim_{N\to\infty}\frac{1}{(\log N)^2}
     \sum_{j=0}^{N-1}\mu(j,RM_hR)
 =\varphi(RM_hR).
\]
\end{corollary}

\begin{proof}
The operators $G_i$ and $Q_i$ are self-adjoint Fourier multipliers
with classical symbols of order $-\frac{d_i}{2}$. On $\Sph^{d_i-1}$,
their principal symbols are $1$ and $\sqrt{d_i}\,\omega_{i,1}$,
respectively. The latter vanishes somewhere on the sphere exactly
when $d_i\geq2$. By symmetry,
\[
 d_i\int_{\Sph^{d_i-1}}\omega_{i,1}^2\,d\omega_i
 =\int_{\Sph^{d_i-1}}\sum_{k=1}^{d_i}\omega_{i,k}^2\,d\omega_i
 =|\Sph^{d_i-1}|.
\]
The product formula for $\rho_R$ gives the constant in the statement
for both choices of $R$. Since $R=R^*$, the assertions follow from
\Cref{thm:general-critical-sandwich}.
\end{proof}

\subsection*{Acknowledgements}
The authors would like to thank Fedor Sukochev for many helpful suggestions on an earlier version of this paper. The authors are supported by the National Natural Science Foundation
of China (Nos. 12371138 and W2441002).

\begin{citedbibliography}{99}
\raggedbottom
\footnotesize

\bibitem{A42}
T.~Aoki,
\newblock Locally bounded linear topological spaces,
\newblock \emph{Proc. Imp. Acad. Tokyo} 18 (1942), no.~10,
588--594.

\bibitem{B12}
U.~Battisti,
\newblock Weyl asymptotics of bisingular operators and Dirichlet divisor
problem,
\newblock \emph{Math. Z.} 272 (2012), no.~3--4, 1365--1381.

\bibitem{BBC16}
U.~Battisti, M.~Borsero, and S.~Coriasco,
\newblock Sharp Weyl estimates for tensor products of pseudodifferential operators,
\newblock \emph{Ann. Mat. Pura Appl. (4)} 195 (2016), no.~3,
795--820.

\bibitem{BGRP13}
U.~Battisti, T.~Gramchev, L.~Rodino, and S.~Pilipovi\'c,
\newblock Globally bisingular elliptic operators,
\newblock in \emph{Operator Theory, Pseudo-Differential Equations, and
Mathematical Physics},
Oper. Theory Adv. Appl., vol.~228, Birkh\"auser/Springer Basel, 2013,
pp.~21--38.

\bibitem{BGT87}
N.~H.~Bingham, C.~M.~Goldie, and J.~L.~Teugels,
\newblock \emph{Regular Variation},
\newblock Encyclopedia of Mathematics and its Applications, vol.~27,
Cambridge University Press, Cambridge, 1987.

\bibitem{BS77}
M.~Sh.~Birman and M.~Z.~Solomyak,
\newblock Asymptotic behavior of the spectrum of pseudodifferential
operators with anisotropically homogeneous symbols,
\newblock \emph{Vestnik Leningrad. Univ.} (1977), no.~13,
Mat. Mekh. Astronom. vyp.~3, 13--21 (Russian).

\bibitem{BS79}
M.~Sh.~Birman and M.~Z.~Solomyak,
\newblock Asymptotic behavior of the spectrum of pseudodifferential
operators with anisotropically homogeneous symbols. II,
\newblock \emph{Vestnik Leningrad. Univ.} (1979), no.~13,
Mat. Mekh. Astronom. vyp.~3, 5--10 (Russian).

\bibitem{BN03}
P.~Boggiatto and F.~Nicola,
\newblock Non-commutative residues for anisotropic pseudo-differential
operators in $\mathbb R^n$,
\newblock \emph{J. Funct. Anal.} 203 (2003), no.~2, 305--320.

\bibitem{B15}
K.~Bohlen,
\newblock The $K$-theory of bisingular pseudodifferential algebras,
\newblock \emph{J. Pseudo-Differ. Oper. Appl.} 6 (2015), no.~3,
361--382.

\bibitem{B17}
K.~Bohlen,
\newblock On the $\eta$-function for bisingular pseudodifferential operators,
\newblock \emph{Math. Nachr.} 290 (2017), no.~2--3, 169--186.

\bibitem{BS14}
M.~Borsero and R.~Schulz,
\newblock Microlocal properties of bisingular operators,
\newblock \emph{J. Pseudo-Differ. Oper. Appl.} 5 (2014), no.~1,
43--67.

\bibitem{BS16}
M.~Borsero and J.~Seiler,
\newblock On the Fredholm property of bisingular pseudodifferential operators,
\newblock \emph{Integral Equations Operator Theory} 84 (2016),
no.~3,
301--321.

\bibitem{BN04}
E.~Buzano and F.~Nicola,
\newblock Pseudo-differential operators and Schatten--von Neumann classes,
\newblock in \emph{Advances in Pseudo-Differential Operators},
Oper. Theory Adv. Appl., vol.~155, Birkh\"auser, Basel, 2004,
pp.~117--130.

\bibitem{CV71}
A.~P.~Calder\'on and R.~Vaillancourt,
\newblock On the boundedness of pseudo-differential operators,
\newblock \emph{J. Math. Soc. Japan} 23 (1971), no.~2, 374--378.

\bibitem{CRSS07}
A.~L.~Carey, A.~Rennie, A.~Sedaev, and F.~A.~Sukochev,
\newblock The Dixmier trace and asymptotics of zeta functions,
\newblock \emph{J. Funct. Anal.} 249 (2007), no.~2, 253--283.

\bibitem{CRS07}
M.~J.~Carro, J.~A.~Raposo, and J.~Soria,
\newblock Recent developments in the theory of Lorentz spaces and weighted
inequalities,
\newblock \emph{Mem. Amer. Math. Soc.} 187 (2007), no.~877.

\bibitem{CDL20}
J.~Chen, W.~Ding, and G.~Lu,
\newblock Boundedness of multi-parameter pseudo-differential operators on
multi-parameter local Hardy spaces,
\newblock \emph{Forum Math.} 32 (2020), no.~4, 919--936.

\bibitem{C24}
J.~Cheng,
\newblock $L^p$-boundedness of a class of bi-parameter
pseudo-differential operators,
\newblock \emph{Mathematics} 12 (2024), no.~11, Article~1653.

\bibitem{C88}
A.~Connes,
\newblock The action functional in non-commutative geometry,
\newblock \emph{Comm. Math. Phys.} 117 (1988), no.~4, 673--683.

\bibitem{C94}
A.~Connes,
\newblock \emph{Noncommutative Geometry},
\newblock Academic Press, Inc., San Diego, CA, 1994.

\bibitem{DL15}
W.~Dai and G.~Lu,
\newblock $L^p$ estimates for multi-linear and multi-parameter
pseudo-differential operators,
\newblock \emph{Bull. Soc. Math. France} 143 (2015), no.~3,
567--597.

\bibitem{DR87}
M.~Dauge and D.~Robert,
\newblock Weyl's formula for a class of pseudodifferential operators
with negative order on $L^2(\mathbb R^n)$,
\newblock in \emph{Pseudodifferential Operators
(Oberwolfach, 1986)},
Lecture Notes in Math., vol.~1256,
Springer-Verlag, Berlin, 1987, pp.~91--122.

\bibitem{DL22}
W.~Ding and G.~Lu,
\newblock Fefferman type criterion on weighted bi-parameter local
Hardy spaces and boundedness of bi-parameter pseudodifferential
operators,
\newblock \emph{Forum Math.} 34 (2022), no.~6, 1679--1705.

\bibitem{DFWW04}
K.~Dykema, T.~Figiel, G.~Weiss, and M.~Wodzicki,
\newblock Commutator structure of operator ideals,
\newblock \emph{Adv. Math.} 185 (2004), no.~1, 1--79.

\bibitem{D66}
J.~Dixmier,
\newblock Existence de traces non normales,
\newblock \emph{C. R. Acad. Sci. Paris S\'er. A--B} 262 (1966),
A1107--A1108.

\bibitem{FGHS26}
K.~Fang, Y.~Gao, J.~Huang, and F.~Sukochev,
\newblock Extreme points of the unit balls and isometries of
noncommutative quasi-Banach Marcinkiewicz spaces,
\newblock preprint, arXiv:2610.01043v2, 2026.

\bibitem{F87}
R.~Fefferman,
\newblock Harmonic analysis on product spaces,
\newblock \emph{Ann. of Math. (2)} 126 (1987), no.~1, 109--130.

\bibitem{FS82}
R.~Fefferman and E.~M.~Stein,
\newblock Singular integrals on product spaces,
\newblock \emph{Adv. Math.} 45 (1982), no.~2, 117--143.

\bibitem{FSZ23}
R.~L.~Frank, F.~Sukochev, and D.~Zanin,
\newblock Asymptotics of singular values for quantum derivatives,
\newblock \emph{Trans. Amer. Math. Soc.} 376 (2023), no.~3, 2047--2088.

\bibitem{FSZ24}
R.~L.~Frank, F.~Sukochev, and D.~Zanin,
\newblock Endpoint Schatten class properties of commutators,
\newblock \emph{Adv. Math.} 450 (2024), 109738.

\bibitem{GS14}
V.~Gayral and F.~Sukochev,
\newblock Dixmier traces and extrapolation description of noncommutative
Lorentz spaces,
\newblock \emph{J. Funct. Anal.} 266 (2014), no.~10, 6256--6317.

\bibitem{GU20}
M.~Goffeng and A.~Usachev,
\newblock Dixmier traces and residues on weak operator ideals,
\newblock \emph{J. Math. Anal. Appl.} 488 (2020), no.~2,
Paper No.~124045, 52 pp.

\bibitem{GPRV15}
T.~Gramchev, S.~Pilipovi\'c, L.~Rodino, and J.~Vindas,
\newblock Weyl asymptotics for tensor products of operators and Dirichlet
divisors,
\newblock \emph{Ann. Mat. Pura Appl. (4)} 194 (2015), no.~3,
823--841.

\bibitem{G52}
A.~Grothendieck,
\newblock R\'esum\'e des r\'esultats essentiels dans la th\'eorie des
produits tensoriels topologiques et des espaces nucl\'eaires,
\newblock \emph{Ann. Inst. Fourier (Grenoble)} 4 (1952), 73--112.

\bibitem{HL14}
Q.~Hong and G.~Lu,
\newblock Symbolic calculus and boundedness of multi-parameter and
multi-linear pseudo-differential operators,
\newblock \emph{Adv. Nonlinear Stud.} 14 (2014), no.~4,
1055--1082.

\bibitem{H65} L.~H\"{o}rmander.
\newblock Pseudo-differential operators.
\newblock {\it Comm. Pure Appl. Math.}, 18 (3) (1965) 501--517.

\bibitem{H85}
L.~H\"ormander,
\newblock \emph{The Analysis of Linear Partial Differential Operators III:
Pseudo-Differential Operators},
\newblock Grundlehren der mathematischen Wissenschaften, vol.~274,
Springer-Verlag, Berlin, 1985.

\bibitem{JSWZ23}
Y.~Jiao, F.~Sukochev, L.~Wu, and D.~Zanin,
\newblock Distributional inequalities for noncommutative martingales,
\newblock \emph{J. Funct. Anal.} 284 (2023), no.~5,
Paper No.~109798.

\bibitem{J85}
J.-L.~Journ\'e,
\newblock Calder\'on--Zygmund operators on product spaces,
\newblock \emph{Rev. Mat. Iberoam.} 1 (1985), no.~3, 55--91.

\bibitem{KLPS13}
N.~J.~Kalton, S.~Lord, D.~Potapov, and F.~Sukochev,
\newblock Traces of compact operators and the noncommutative residue,
\newblock \emph{Adv. Math.} 235 (2013), 1--55.

\bibitem{KN65} J.J.~Kohn and L.~Nirenberg.
\newblock An algebra of pseudo-differential operators.
\newblock {\it Commun. Pure Appl. Math.}, 18 (1965) 269-305.

\bibitem{LSZ13}
S.~Lord, F.~Sukochev, and D.~Zanin,
\newblock \emph{Singular Traces: Theory and Applications},
\newblock De Gruyter Studies in Mathematics, vol.~46, De Gruyter, Berlin,
2013.

\bibitem{LSZ21}
S.~Lord, F.~Sukochev, and D.~Zanin,
\newblock \emph{Singular Traces. Volume~1: Theory},
\newblock 2nd ed.,
De Gruyter Studies in Mathematics, vol.~46/1,
De Gruyter, Berlin--Boston, 2021.

\bibitem{LZ16}
G.~Lu and L.~Zhang,
\newblock Bi-parameter and bilinear Calder\'on--Vaillancourt theorem with
subcritical order,
\newblock \emph{Forum Math.} 28 (2016), no.~6, 1087--1094.

\bibitem{MSZ19}
E.~McDonald, F.~Sukochev, and D.~Zanin,
\newblock A $C^*$-algebraic approach to the principal symbol II,
\newblock \emph{Math. Ann.} 374 (2019), no.~1--2, 273--322.

\bibitem{M08}
S.~Moroianu,
\newblock Weyl laws on open manifolds,
\newblock \emph{Math. Ann.}
340 (2008), no.~1, 1--21.

\bibitem{MPTT04}
C.~Muscalu, J.~Pipher, T.~Tao, and C.~Thiele,
\newblock Bi-parameter paraproducts,
\newblock \emph{Acta Math.} 193 (2004), no.~2, 269--296.

\bibitem{MPTT06}
C.~Muscalu, J.~Pipher, T.~Tao, and C.~Thiele,
\newblock Multi-parameter paraproducts,
\newblock \emph{Rev. Mat. Iberoam.} 22 (2006), no.~3, 963--976.

\bibitem{MSZ22}
E.~McDonald, F.~Sukochev, and D.~Zanin,
\newblock A noncommutative Tauberian theorem and Weyl asymptotics in
noncommutative geometry,
\newblock \emph{Lett. Math. Phys.} 112 (2022), no.~4, Paper No.~77.

\bibitem{N11}
T.~Nguyen,
\newblock \emph{The Seiberg--Witten Equations on Manifolds with Boundary},
\newblock Ph.D. thesis, Massachusetts Institute of Technology, 2011.

\bibitem{N12}
T.~Nguyen,
\newblock Anisotropic function spaces and elliptic boundary value problems,
\newblock \emph{Math. Nachr.} 285 (2012), no.~5--6, 687--706.

\bibitem{N03a}
F.~Nicola,
\newblock Residue traces for a pseudodifferential operator algebra on
foliated manifolds,
\newblock \emph{Integral Equations Operator Theory} 46 (2003),
no.~4, 473--487.

\bibitem{N03b}
F.~Nicola,
\newblock Trace functionals for a class of pseudo-differential operators in
$\mathbb R^n$,
\newblock \emph{Math. Phys. Anal. Geom.} 6 (2003), no.~1, 89--105.

\bibitem{NR06}
F.~Nicola and L.~Rodino,
\newblock Residues and index for bisingular operators,
\newblock in \emph{$C^*$-Algebras and Elliptic Theory}
(B.~Bojarski, A.~S.~Mishchenko, E.~V.~Troitsky, and A.~Weber, eds.),
Trends in Mathematics, Birkh\"auser, Basel, 2006, pp.~187--202.

\bibitem{NR08}
F.~Nicola and L.~Rodino,
\newblock Dixmier traceability for general pseudo-differential operators,
\newblock in \emph{$C^*$-Algebras and Elliptic Theory II}
(D.~Burghelea, R.~Melrose, A.~S.~Mishchenko, and E.~V.~Troitsky, eds.),
Trends in Mathematics, Birkh\"auser, Basel, 2008, pp.~227--237.

\bibitem{NR10}
F.~Nicola and L.~Rodino,
\newblock \emph{Global Pseudo-Differential Calculus on Euclidean Spaces},
\newblock Pseudo-Differential Operators, vol.~4, Birkh\"auser, Basel, 2010.

\bibitem{P18}
A.~Pietsch,
\newblock Tensor products of regularly varying sequences,
\newblock \emph{Math. Nachr.} 291 (2018), no.~1, 109--127.

\bibitem{P71}
V.~S.~Pilidi,
\newblock On multidimensional bisingular operators,
\newblock \emph{Dokl. Akad. Nauk SSSR} 201 (1971), no.~4,
787--789;
English transl., \emph{Soviet Math. Dokl.} 12 (1971), no.~6,
1723--1726.

\bibitem{P23}
R.~Ponge,
\newblock Connes' integration and Weyl's laws,
\newblock \emph{J. Noncommut. Geom.} 17 (2023), no.~2, 719--767.

\bibitem{PT26a}
R.~Ponge and Y.~Tian,
\newblock Nonclassical Weyl laws and Connes' integration for weak Lorentz
ideals, I,
\newblock \emph{J. Noncommut. Geom.}, to appear;
arXiv:\allowbreak2605.25591v2, 2026.

\bibitem{PT26b}
R.~Ponge and Y.~Tian,
\newblock Nonclassical Weyl laws and Connes' integration for weak Lorentz
ideals, II,
\newblock Preprint, arXiv:\allowbreak2609.09568v1, 2026.

\bibitem{R75}
L.~Rodino,
\newblock A class of pseudo differential operators on the product of two
manifolds and applications,
\newblock \emph{Ann. Scuola Norm. Sup. Pisa Cl. Sci. (4)}
2 (1975), no.~2, 287--302.

\bibitem{R57}
S.~Rolewicz,
\newblock On a certain class of linear metric spaces,
\newblock \emph{Bull. Acad. Polon. Sci. Cl. III} 5 (1957),
471--473.

\bibitem{SS13}
A.~Sedaev and F.~Sukochev,
\newblock Dixmier measurability in Marcinkiewicz spaces and applications,
\newblock \emph{J. Funct. Anal.} 265 (2013), no.~12, 3053--3066.

\bibitem{SSUZ15}
E.~Semenov, F.~Sukochev, A.~Usachev, and D.~Zanin,
\newblock Banach limits and traces on $\mathcal L_{1,\infty}$,
\newblock \emph{Adv. Math.} 285 (2015), 568--628.

\bibitem{S83}
B.~Simon,
\newblock Nonclassical eigenvalue asymptotics,
\newblock \emph{J. Funct. Anal.}
53 (1983), no.~1, 84--98.

\bibitem{S71}
I.~B.~Simonenko,
\newblock On the question of the solvability of bisingular and polysingular
equations,
\newblock \emph{Funct. Anal. Appl.} 5 (1971), no.~1, 81--83.

\bibitem{S14}
F.~Sukochev,
\newblock Completeness of quasi-normed symmetric operator spaces,
\newblock \emph{Indag. Math. (N.S.)} 25 (2014), no.~2, 376--388.

\bibitem{SYZ26}
F.~Sukochev, F.~Yang, and D.~Zanin,
\newblock Singular value asymptotics on compact smooth Riemannian manifolds,
\newblock \emph{J. Noncommut. Geom.} (2026), published online,
\href{https://doi.org/10.4171/JNCG/683}{doi:10.4171/JNCG/683}.

\bibitem{SZ14}
F.~Sukochev and D.~Zanin,
\newblock Which traces are spectral?
\newblock \emph{Adv. Math.} 252 (2014), 406--428.

\bibitem{SZ17}
F.~Sukochev and D.~Zanin,
\newblock Fubini theorem in noncommutative geometry,
\newblock \emph{J. Funct. Anal.} 272 (2017), no.~3, 1230--1264.

\bibitem{SZ21}
F.~Sukochev and D.~Zanin,
\newblock Optimal constants in non-commutative H\"older inequality for
quasi-norms,
\newblock \emph{Proc. Amer. Math. Soc.} 149 (2021), no.~9,
3813--3817.

\bibitem{SZ23}
F.~Sukochev and D.~Zanin,
\newblock Connes integration formula: a constructive approach,
\newblock \emph{Funct. Anal. Appl.} 57 (2023), no.~1, 40--59.

\bibitem{TU27}
Y.~Tian and A.~Usachev,
\newblock Extended zeta-function residues and singular traces,
\newblock J. Math. Anal. Appl. 565 (2027), 130988.

\bibitem{T67}
F.~Tr\`eves,
\newblock \emph{Topological Vector Spaces, Distributions and Kernels},
\newblock Academic Press, New York, 1967.

\bibitem{W11}
H.~Weyl,
\newblock Ueber die asymptotische Verteilung der Eigenwerte,
\newblock \emph{Nachr. Ges. Wiss. G\"ottingen, Math.-Phys. Kl.}
(1911), 110--117.

\bibitem{W12}
H.~Weyl,
\newblock Das asymptotische Verteilungsgesetz der Eigenwerte linearer
partieller Differentialgleichungen (mit einer Anwendung auf die Theorie
der Hohlraumstrahlung),
\newblock \emph{Math. Ann.} 71 (1912), no.~4, 441--479.

\bibitem{W87}
M.~Wodzicki,
\newblock Noncommutative residue. I. Fundamentals,
\newblock in \emph{K-Theory, Arithmetic and Geometry (Moscow, 1984--1986)},
Lecture Notes in Math., vol.~1289, Springer, Berlin, 1987, pp.~320--399.

\bibitem{XH19}
C.~Xu and L.~Huang,
\newblock Boundedness of bi-parameter pseudo-differential operators on
bi-parameter $\alpha$-modulation spaces,
\newblock \emph{Nonlinear Anal.} 180 (2019), 20--40.

\bibitem{Y86}
M.~Yamazaki,
\newblock The $L^p$-boundedness of pseudodifferential operators with
estimates of parabolic type and product type,
\newblock \emph{J. Math. Soc. Japan} 38 (1986), no.~2, 199--225.
\end{citedbibliography}

\end{document}